\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry,booktabs,array,longtable,enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\Bstar}{\frac{196567331}{402653184}}
\newcommand{\Qform}{\mathcal Q}

\hypersetup{pdftitle={An explicit bound below one half for a quartic Liouville correlation},pdfauthor={Brice Pouly},pdfsubject={Logarithmic correlations, real profiles, exact certificates and Liouville sign patterns},pdfkeywords={Liouville function, Chowla conjecture, sign patterns, ergodic theory, computer-assisted proof}}

\title{An explicit bound below one half\\for a quartic Liouville correlation}
\author{Brice Pouly\thanks{Research and writing with substantial assistance from OpenAI language models. The scope of this assistance and of the computational checks is described at the end of the article.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\lambda$ be the Liouville function. We prove that every limit point of the
normalized harmonic averages of
$\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)$ has absolute value at most
$196567331/402653184<1/2$. The estimate holds on every sequence of windows
whose harmonic mass tends to infinity, and on each fixed arithmetic progression.
The same bound applies to four equally spaced Liouville values with any fixed
step and origin class. The proof retains the prescribed arithmetic law in a strongly
stationary construction, reduces its four-term averages to real centred profiles,
and combines a Fourier estimate for the vertical contribution with an exact
integer certificate for the horizontal form. We deduce that each extracted
harmonic law contains at least twenty-six sign words of length five and
forty-four of length six. For sixteen specified five-letter words, we give
explicit quantitative refinements of positivity obtainable from earlier
correlation results. We also obtain an explicit entropy deficit forced by a
nonzero quartic bias. A separate transfer gives the same numerical bound for
ordinary averages outside a set of cutoffs of logarithmic density zero.
For the displayed quartic, the dyadic identity and an ordinary two-point
estimate give a bound strictly below $2/3$ on all ordinary prefixes.
A complementary argument bounds the signed additive-parallelogram energy
of the M\"obius pair $\mu(n)\mu(n+1)$ by $5/9$ of its unsigned energy.
No existence or vanishing of the quartic limit is assumed.
\end{abstract}


\clearpage
\tableofcontents
\clearpage

\section{Introduction}

The Liouville function $\lambda(n)=(-1)^{\Omega(n)}$ records the parity of the
number of prime factors of $n$, counted with multiplicity. Its values are
conjectured to behave, in each fixed additive configuration, like independent
fair signs. For four signs, the first question beyond the known logarithmic binary and
odd-order cancellations is whether their product has mean zero. This article
proves an explicit restriction on that mean without determining it.

Our principal arithmetic observable is
\begin{equation}\label{eq:def-C}
 C(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2).
\end{equation}
Complete multiplicativity gives
\[
 C(n)=\lambda(3n)\lambda(3n+1)\lambda(3n+2)\lambda(3n+3).
\]
Thus $C$ is a consecutive four-point product whose origin is constrained to be
a multiple of three. This origin condition matters. A bound for the average
over all origins does not by itself give the same bound on a prescribed
residue class.

For $I=(U,V]$, $1\le U<V$, and a fixed class $a\pmod q$, define
\begin{equation}\label{eq:conditional-harmonic}
 H_{I;a,q}=\sum_{\substack{U<n\le V\\n\equiv a\ (q)}}\frac1n,
 \qquad
 \E^{\log}_{I;a,q}f
 =\frac1{H_{I;a,q}}
    \sum_{\substack{U<n\le V\\n\equiv a\ (q)}}\frac{f(n)}n.
\end{equation}
The denominator is positive for all sufficiently large windows in the regimes
below, and $H_{I;a,q}=q^{-1}\log(V/U)+O_q(1)$. We omit the residue subscripts
when $q=1$. All limits over windows are sequential: the assertions hold along
every sequence $I_j=(U_j,V_j]$ with $U_j\ge1$ and
$\log(V_j/U_j)\to\infty$. Residues, moduli, shifts and finite collections of
observables are fixed before this limit.

\begin{theorem}[The quartic bound]\label{thm:main}
Set
\begin{equation}\label{eq:B}
 B=\Bstar=0.4881802474459012\ldots<\frac12.
\end{equation}
For every fixed $q\ge1$ and $a\in\Z$, and every sequence of windows of
diverging harmonic mass,
\begin{equation}\label{eq:main-C}
 \limsup_{j\to\infty}
       \left|\E^{\log}_{I_j;a,q}C\right|\le B.
\end{equation}
More generally, for every fixed $h\ge1$,
\begin{equation}\label{eq:main-AP}
 \limsup_{j\to\infty}
 \left|\E^{\log}_{I_j;a,q}
      \prod_{i=0}^3\lambda(n+ih)\right|\le B.
\end{equation}
\end{theorem}

The theorem bounds all subsequential limits. It does not assert that the
averages converge. The constant is independent of the fixed parameters, but
the proof supplies no rate uniform when these parameters grow with the
window. The more general statement in \eqref{eq:main-AP} is proved by the same
four-profile estimate; it is not inferred by identifying a conditioned average
with an unconditioned one.

\begin{corollary}[Both signs and four-letter words]\label{cor:sign-masses}
For $\varepsilon\in\{-1,1\}$,
\[
 \liminf_j\E^{\log}_{I_j;a,q}\one_{\{C=\varepsilon\}}
       \ge\frac{1-B}{2}>0.2559098762.
\]
For every fixed $h\ge1$ and each $s\in\{-1,1\}^4$,
\[
 \liminf_j\E^{\log}_{I_j;a,q}
   \one_{\{\lambda(n+ih)=s_i,\ 0\le i\le3\}}
       \ge\frac{1-B}{16}>0.0319887345.
\]
The latter conclusion also holds for the canonical four values in
\eqref{eq:def-C}, with their prescribed ordering.
\end{corollary}

\begin{proof}
For a sign-valued random variable, the mass of sign $\varepsilon$ is
$(1+\varepsilon\E C)/2$. For the four-letter assertion, expand the indicator
as $2^{-4}\prod_i(1+s_i\lambda(n+ih))$. All proper nonempty moments vanish:
the binary moments by Tao's theorem \cite{tao_two}, and the odd moments by
Tao--Ter\"av\"ainen \cite[Corollary 1.8 and Appendix A]{tt_structure}.
These inputs apply after the fixed progression substitution. The only
remaining nonconstant moment is the quartic, bounded by Theorem~\ref{thm:main}.
The four affine forms in \eqref{eq:def-C} are pairwise nonproportional, so the
same proper-moment argument applies to their signs.
\end{proof}

\subsection{Consequences for words and entropy}

A \emph{harmonic law of Liouville} is a subsequential limit of all finite
blocks $(\lambda(n+j))_{j\in\Z}$ under $\E^{\log}_{n\in I}$ on such windows.
It is a shift-invariant probability measure on $\{-1,1\}^{\Z}$. For a word
$w\in\{-1,1\}^k$, let $\nu[w]$ be its cylinder probability. At a fixed
step $d$, replace the coordinates by $\lambda(n+dj)$. Denote the $m$th
largest word probability, counting individual words rather than symmetry
classes, by $p_{k,d,(m)}$.

\begin{theorem}[Short sign words]\label{thm:patterns-intro}
Every harmonic law of Liouville satisfies the following bounds:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Configuration & Number of words & Lower bound for each selected word\\
\midrule
Five consecutive signs & $26$ & $\displaystyle\frac{4759261}{6442450944}$\\[5pt]
Six consecutive signs & $44$ & $\displaystyle\frac{8707}{2064851523584}$\\[5pt]
Five signs at step five & $28$ & $\displaystyle\frac1{891000}$\\[3pt]
\bottomrule
\end{tabular}
\end{center}
Equivalently, these are lower bounds for $p_{5,1,(26)}$,
$p_{6,1,(44)}$ and $p_{5,5,(28)}$. The selected words may depend on the
law. Consequently at least that many words have positive upper natural
density in the corresponding configurations.

For the sixteen specified five-letter words with $w_0\ne w_4$, the following
quantitative refinement holds. Each word has positive lower natural density. On every harmonic law, its probability
is at least $1/96$ if also $w_1\ne w_3$, and at least
$2167/1246272$ otherwise.
\end{theorem}

The distinction between selected and specified words is essential. The
theorem does not provide one fixed list of twenty-six or forty-four words
with a common lower logarithmic density. The sixteen-word assertion
identifies its words independently of the extraction. Its qualitative
positivity follows from earlier correlation results; the explicit harmonic
minorants are quantified below. The twenty-six-word count is analytic. The
forty-four-word and step-five counts use finite rational witnesses. The
step-five witnesses already force twenty-eight words with the earlier
quartic bound $1/2$; the new $B$ improves their explicit minorant. The
validation criteria and these dependencies are given in the corresponding
sections.

For entropy, retain a single extraction on which the required joint laws and
the quartic means exist. Let $\nu$ denote the unconditioned sign process on
the tripled windows $3I_j$, and let
\[
 h_{\mathrm{bit}}(\nu)
   =\lim_{k\to\infty}\frac1k
      H_{\mathrm{bit}}(X_0,\ldots,X_{k-1})\in[0,1]
\]
be its entropy rate, in bits per sign. The limit exists by subadditivity.

\begin{theorem}[Entropy required by a quartic bias]\label{thm:entropy-intro}
For every fixed residue class on the same extraction, its quartic limit
$c_{a,q}$ satisfies
\begin{equation}\label{eq:entropy-intro}
       \frac{439}{250}|c_{a,q}|\le1-h_{\mathrm{bit}}(\nu).
\end{equation}
In particular, $h_{\mathrm{bit}}(\nu)>311/750$ implies
$|c_{a,q}|<1/3$ for every fixed class retained in that extraction.
\end{theorem}

This is a necessary entropy deficit for a nonzero bias. It does not establish
a positive entropy lower bound for Liouville. Section~\ref{sec:ordinary}
also transfers Theorem~\ref{thm:main} to ordinary averages outside a set of
cutoffs of logarithmic density zero. The argument gives no bound of this
strength on the exceptional scales. For the special quartic $C(n)$ on all
positive integers $n$, the dyadic identity and the ordinary binary theorem
give a strict saving below $2/3$ at all cutoffs
(Theorem~\ref{thm:all-prefixes}). For four equally spaced signs with
unrestricted origins, Proposition~\ref{prop:ordinary-free-origin} gives
the bound $1/2$ at all cutoffs.

\subsection{Earlier results and the contribution here}

Tao and Ter\"av\"ainen proved the bound $1/2$ for the unconditioned
consecutive logarithmic four-point correlation
\cite[Proposition 7.1]{tt_structure}.
They credit the translate--product argument to Will Sawin and independently
Kaisa Matom\"aki.  A related argument appears in
Klurman--Mangerel \cite[Lemma~5.3]{klurman_mangerel_multilinear}, where the
relevant threshold for a unimodular multiplicative function is
$1/\sqrt2$. Tao and Ter\"av\"ainen's
Corollary 7.2 \cite{tt_structure} already gives positive lower natural density for all sixteen
words of length four. We therefore use the numerical improvement in
Corollary~\ref{cor:sign-masses}, not the existence of these words, as the
new conclusion at length four.

At length five, Tao--Ter\"av\"ainen
\cite[Theorem~1.14 and its proof, pp.~51--53]{tt_patterns} obtain
twenty-four words with positive upper natural density and twelve specified
words with positive lower natural density.  The other four words with
opposite endpoints also follow from the earlier moment identities, the
bound $1/2$, and the run-exit mechanism of
\cite[Corollary~2.8]{mrt_sign_patterns}; the deduction is included in
Proposition~\ref{prop:sixteen-words}.  Thus the assertion for those sixteen
words is a quantitative refinement of positivity obtainable from earlier
results.  Its contribution here is the explicit harmonic minorants,
including the weighted run estimate.  The twenty-six-word conclusion has
a different dependency: the boundary value $1/2$ in the earlier constraints
is ruled out by the new quartic estimate.  The selected twenty-six words
may depend on the extracted law.

Qualitative cancellation for the exact polynomial
$n(n+1)(3n+1)(3n+2)$ predates the present estimate. Ter\"av\"ainen proves
that both signs occur with positive lower natural density for a polynomial
with positive leading coefficient that splits over $\mathbb Q$ and is not
a constant times a square
\cite[Corollary 2.1]{teravainen_polynomial}. His Theorem 2.6 gives a positive
configuration-dependent saving in ordinary averages, also after a fixed
progression substitution. This is a conclusion at every ordinary cutoff;
the explicit constant here has a different strength and is proved first for
harmonic windows. Its transfer to almost all ordinary scales uses the
isotopy theorem of \cite[Theorem 1.19(i)]{tt_scales}.

Ter\"av\"ainen--Walker \cite[Theorem~1.8]{teravainen_walker_bohr} also give
a qualitative saving from the trivial bound for correlations of real
$1$-bounded multiplicative functions, with at least one nonpretentious
factor, along pairwise nonproportional affine forms on convex Bohr sets.
Taking the Bohr set to be all integers covers the four forms in
\eqref{eq:def-C}.  Their statement concerns logarithmic averages up to a
cutoff and gives a configuration-dependent saving; it does not supply the
explicit constant below $1/2$ or, by its statement alone, the terminal-window
assertion used here.

Recent developments in the binary problem include logarithmic power
savings of Pilatte \cite{pilatte_two_point} and quantitative correlation
results of Tao--Ter\"av\"ainen \cite{tt_quantitative}.
Klurman--Mangerel--Ter\"av\"ainen \cite{kmt_elliott} prove ordinary binary
cancellation along a set of cutoffs of full upper logarithmic density;
this is distinct from the exceptional-set formulation used in
Section~\ref{sec:ordinary}. The ordinary two-point estimate of
\cite[Theorem~1.1]{openai_two_point} supplies the binary input for the
all-cutoff results in that section. The proof of the harmonic bound
$B$ uses Tao's logarithmic two-point theorem \cite{tao_two}.

The elementary bound in Section~\ref{sec:dyadic} concerns the same
arithmetic observable $C$ as Theorem~\ref{thm:main}. Multiplying its
values at $n,2n,2n+1$ leaves just two Liouville factors. Binary
cancellation then gives $|c|\le 2/3$ for each unconditioned harmonic
limit $c$ of $C$. The sign laws at equality explain where this argument
loses information. They also give a way to read the stronger bound:
on every fixed origin class, both possible majorities in the dyadic
triple have positive mass bounded explicitly in terms of $B$. The
published $1/2$ comparison above concerns unrestricted origins.
Theorem~\ref{thm:main} gives $B$ for both unrestricted and prescribed
origins and for every fixed common difference. Its proof uses the
geometry of four real centred profiles, their arithmetic transfer and
the certificate described below.

The relation to the author's public manuscript on arithmetic clusters is
through its deterministic interface \cite[Section 10]{pouly_clusters}.
There, indicator expansions identify signed packets which must be estimated
for a deterministic sequence. The present article controls one fixed
even-order observable. The Poisson results for random completely
multiplicative sources do not supply this deterministic estimate, and the
quartic estimate alone does not provide the growing families of packet
bounds required for a Poisson law.

Word complexity provides a separate comparison.  If $s(k)$ denotes the
number of length-$k$ words attained by Liouville, Frantzikinakis--Host
\cite{frantz_host_log} proved superlinear growth, McNamara
\cite{mcnamara_word_growth} obtained a quadratic lower bound, and
Matom\"aki--Radziwi\l\l--Tao--Ter\"av\"ainen--Ziegler
\cite[Theorem~1.9]{mrttz_higher_uniformity} proved
$s(k)\gg_A k^A$ for every $A\ge1$.  These occurrence counts do not give
a positive entropy lower bound for each harmonic limit law, or the
entropy hypothesis in Theorem~\ref{thm:entropy-intro}.

\subsection{How the estimate is obtained}

There are two distinct reductions. First, the arithmetic law on a fixed
progression is realized on every affine line of a strongly stationary sign
process. Pairwise cancellation centres the four observables on almost every
ergodic component. The components are totally ergodic, so the characteristic
factor of the four-term average is an inverse limit of two-step nilsystems.

Second, on a connected nilsystem the zero vertical frequency gives the
horizontal form
\[
 \Qform(f_0,f_1,f_2,f_3)
   =\int_{\T^2} f_0(2u-v)f_1(u)f_2(v)f_3(2v-u)\,du\,dv,
 \qquad P=\prod_i\|f_i\|_2,
\]
with four real centred functions bounded by one. The nonzero vertical
frequencies contribute at most $(1-\sqrt P)^2/3$. The coefficient $1/3$
comes from a fourth Fourier moment estimate based on the connected-group
Riesz--Sobolev inequality of Christ and Iliopoulou
\cite{christ_iliopoulou}.

Two related sharp comparisons concern more restricted problems. For one
centred real observable $F$ bounded by one in a totally ergodic system,
$\|F\|_{U^3}^{8}\le 1/3$. For four semicircle signs pulled back by
nontrivial characters of a compact connected abelian group, the
horizontal four-term form has absolute value at most $1/3$
\cite[Theorems~2.1 and~3.1]{pouly_profiles}. Here the four profiles can
be distinct real functions, and the vertical contribution must also be
controlled.

The finite computation proves the single inequality
\begin{equation}\label{eq:key-assembly}
 \left|\Qform(f_0,f_1,f_2,f_3)\right|
        +\frac13(1-\sqrt P)^2\le B.
\end{equation}
It alternately projects two profiles onto their Fourier frequencies
divisible by three. Their losses of norm, the signed patterns on nine
translations, and the norms of the other pair constrain the whole sequence
of projections. Centring forces the remaining norms to tend to zero.
The integer recurrence covers every allowed sequence with outward bounds;
it does not sample profiles or infer a universal inequality from a numerical
search. Equation~\eqref{eq:key-assembly}, integrated over the ergodic
components, is the step that turns the finite certificate into
Theorem~\ref{thm:main}.

The proofs are arranged in that order. The twenty-six- and forty-four-word
conclusions use the strict improvement below $1/2$. The quantitative
sixteen-word argument uses earlier moment identities, and the step-five
witnesses are presented first with the earlier bound and then with $B$.
Entropy uses additional estimates for the same horizontal profiles. The final
application to M\"obius pairs uses a connected-fibre energy estimate of its
own, which is distinguished from a numerical substitution into
\eqref{eq:key-assembly}.

The appendices give the computational record and the local inequalities,
complete the fixed-side parallelogram estimate, and classify the
three-copy affine identities underlying the dyadic reduction.
Appendix~\ref{app:cocycle-models} examines two classes of multiplicative
examples to determine which features of an endpoint law survive under
additional arithmetic assumptions.

\section{An elementary identity and the information it loses}
\label{sec:dyadic}

Put $Q(T)=T(T+1)(3T+1)(3T+2)$, so that $C(n)=\lambda(Q(n))$.
Direct multiplication gives
\begin{equation}\label{eq:dyadic-polynomial}
 \begin{split}
 Q(n)Q(2n)Q(2n+1)
  ={}&16\bigl[n(n+1)(2n+1)(3n+1)(3n+2)\bigr]^2\\
     &\hspace{18mm}\cdot(6n+1)(6n+5).
 \end{split}
\end{equation}
The square has Liouville value one. Hence
\begin{equation}\label{eq:dyadic-cocycle}
 C(n)C(2n)C(2n+1)=\lambda(6n+1)\lambda(6n+5)=:R(n).
\end{equation}
The mean of the right-hand side is zero on every admissible harmonic window
by the logarithmic two-point theorem \cite{tao_two}.

For three signs $x,y,z$, the elementary identity
\begin{equation}\label{eq:majority}
 x+y+z=2+xyz-4\one_{\{\text{at least two of }x,y,z\text{ are negative}\}}
\end{equation}
identifies the slack in $x+y+z\le2+xyz$, one of the parity
inequalities on the sign vectors $(x,y,z,xyz)$; see
\citet{jeroslow_parity} for the general hypercube setting.
For every bounded sequence $f$ and every such window,
\[
 \E^{\log}_{n\in I}\{f(2n)+f(2n+1)\}
       =2\E^{\log}_{n\in I}f(n)+o(1).
\]
Indeed, separate the even and odd integers in $2I$; replacing the odd
weight $1/(2n+1)$ by $1/(2n)$ has bounded total error. The symmetric
difference of $I$ and $2I$ has bounded harmonic mass. Both errors vanish
after division by $\log(V/U)$.

Let $D_-(n)$ indicate that at least two of
$C(n),C(2n),C(2n+1)$ are negative. Averaging
\eqref{eq:majority} and using \eqref{eq:dyadic-cocycle} yields
\begin{equation}\label{eq:dyadic-defect}
 \E^{\log}_I C
   =\frac23+\frac13\E^{\log}_I R
                -\frac43\E^{\log}_I D_-+o(1).
\end{equation}
Writing $D_+=1-D_-$ gives the lower-endpoint identity
\[
 \E^{\log}_I C=-\frac23+\frac13\E^{\log}_I R
                  +\frac43\E^{\log}_I D_++o(1).
\]
Thus $|\E^{\log}_I C|\le2/3+o(1)$ and either sign of $C$ has harmonic
mass at least $1/6-o(1)$. An earlier three-copy argument for a different
quartic appears in \citet[Lemma~7.3]{tt_patterns}, where the copies are
translates. A dyadic argument yielding $1/6$ for adjacent Liouville sign
patterns appears in \citet[Theorem~2.7]{mrt_sign_patterns}.

\begin{proposition}[Oriented laws at the two endpoints]
\label{prop:dyadic-faces}
Let $(X_0,X_L,X_R)$ be three signs satisfying
\[
 \E(X_0X_LX_R)=0,\qquad \E(X_L+X_R)=2\E X_0.
\]
Write $m=\E X_0$. For $\sigma=\pm1$, the probability that at least two
coordinates equal $-\sigma$ is $(2-3\sigma m)/4$. Consequently
$|m|\le2/3$, and $m=2\sigma/3$ precisely when the law of
$(\sigma X_0,\sigma X_L,\sigma X_R)$ assigns the following masses:
\[
\begin{array}{c|cccc}
\text{state}&+++&-++&+-+&++-\\ \hline
\text{mass}&1/2&1/6&\theta&1/3-\theta
\end{array}
\qquad 0\leq\theta\leq 1/3.
\]
All other states then have mass zero.
\end{proposition}

\begin{proof}
Apply \eqref{eq:majority} to $(\sigma X_0,\sigma X_L,\sigma X_R)$.
At equality only $+++$ and the three single-minus states occur. Write
their masses as $p,q_0,q_L,q_R$ in the order shown. The product condition
gives $p=q_0+q_L+q_R=1/2$, and the marginal condition gives
$q_L+q_R=2q_0$. Conversely every row of the table satisfies both
conditions and has the indicated root mean.
\end{proof}

Every subsequential harmonic law of $(C(n),C(2n),C(2n+1))$ on unrestricted
windows satisfies the two hypotheses. They determine only the sum of the
child means. Averaging a law with its image under exchange of the children
selects $\theta=1/6$ at equality.

The symmetrized endpoint law extends to a process on the entire binary tree.
Use a bifurcating Markov chain in the sense of \citet{guyon_bifurcating},
with negative root probability $1/6$. A positive
parent has children $++,-+,+-$ with probabilities $3/5,1/5,1/5$;
a negative parent has children $++$. Child pairs are generated independently
at distinct vertices conditional on the parents. Each child has negative
probability $1/6$, so every descendant subtree has the same law. Its local
triple law is
\[
 \frac12\delta_{+++}
       +\frac16(\delta_{-++}+\delta_{+-+}+\delta_{++-}).
\]
Its triple product is centred and each coordinate has mean $2/3$.
Reversing every sign gives the lower endpoint. Hence the bound is sharp
among descendant-stationary tree processes with centred triple product.
Appendix~\ref{app:cocycle-models} also realizes the upper endpoint by
mixing two completely multiplicative sources, and computes the residual
mean for sources supported on a fixed finite set of sign changes at primes.
For Liouville itself, the arithmetic structure used in
Theorem~\ref{thm:main} imposes a positive majority defect on both sides.

There is also a useful seven-coordinate formulation. For signs
$Z_0,\ldots,Z_6$, define
\[
 T_0=Z_0Z_2Z_4Z_6,\qquad
 T_1=Z_0Z_1Z_2Z_3,\qquad
 T_2=Z_3Z_4Z_5Z_6.
\]
Their product is $Z_1Z_5$. Whenever the pair has zero mean and all three
quartics have mean at most $B$, \eqref{eq:majority} gives
\begin{equation}\label{eq:diagonal-defect}
 \PP\{\text{at least two of }T_0,T_1,T_2\text{ are negative}\}
    \ge\frac{2-3B}{4}
    =\frac{71868125}{536870912}.
\end{equation}
The corresponding lower-majority event has the same bound if each mean is
at least $-B$. In the affine-line lift of Lemma~\ref{lem:stationary-lift} for the
seven offsets $0,\ldots,6$, the three quartics are covered separately
by the geometric estimate below: their offsets are arithmetic progressions
with steps one or two. The preservation of the arithmetic laws on all
affine lines is part of this assertion. Formula
\eqref{eq:diagonal-defect} is the resulting bound for the diagonal defect
in that class. It is obtained from the three quartic estimates, rather than
by inverting the earlier inequality involving that defect.

\begin{corollary}[Majority defect on a fixed origin class]
\label{cor:dyadic-class-defect}
For each fixed $q\ge1$, $a\in\Z$, and either choice of sign,
\[
 \liminf_{\log(V/U)\to\infty}\E^{\log}_{I;a,q}D_\pm
 \ \ge\ \frac{2-3B}{4},
 \qquad I=(U,V].
\]
\end{corollary}

\begin{proof}
Under $n\equiv a\pmod q$, each of the three means of
$C(n),C(2n),C(2n+1)$ is bounded in absolute value by $B+o(1)$.
For a child $j=0,1$, set $m=2n+j$. The image has
$m\equiv2a+j\pmod{2q}$ on $(2U+j,2V+j]$. Replacing $1/n$ by $2/m$
changes the numerator and denominator by $O(1)$, since the difference
of the weights is $O(n^{-2})$. The harmonic mass on the fixed class
diverges, so Theorem~\ref{thm:main} applies to the reindexed mean.
The residual $R$ has mean $o(1)$ by the two-point theorem on this
class: after writing $n=qk+a$ with $0\le a<q$, the two forms are
$6qk+6a+1$ and $6qk+6a+5$, with determinant $24q$.
The possible term $k=0$ and the change from $1/(qk+a)$ to $1/(qk)$
for $k\ge1$ contribute $O_q(1)$ before normalization.
Now average \eqref{eq:majority} for the triple and for its negative.
The argument uses a bound on each of the three means separately.
\end{proof}

\section{Keeping the arithmetic progression in the ergodic reduction}
\label{sec:arithmetic-transfer}

The geometric estimate used below is uniform in four real functions, but its
application to Liouville requires more than global mean zero. The functions must
remain centred on the ergodic components on which the estimate is applied. We
give a construction which retains the prescribed residue class throughout and
obtains this centring from the two-point theorem.

For an interval $I=(U,V]$ write
\[
 \mathbb E^{\log}_{n\in I}a(n)
 =\frac{\sum_{U<n\le V}a(n)/n}{\sum_{U<n\le V}1/n}.
\]
All intervals in this section have $U\ge1$ and $\log(V/U)\to\infty$.
A fixed translation of the summation variable changes a bounded logarithmic
average by $o(1)$. Replacing $1/n$ by $Q/(Qn+r)$ has the same effect when $Q,r$
are fixed and positive arguments are retained. These assertions follow by
summing the difference of the weights and discarding finitely many initial
terms. Consequently a logarithmic law restricted to $m\equiv r\pmod Q$ can
be written as a law of the values $\lambda(Qn+r+i)$ with the usual weight $1/n$.

\begin{lemma}[An arithmetic law on every affine line]
\label{lem:stationary-lift}
Fix $Q\ge1$, $r\in\mathbb Z$, and a finite set $U\subset\mathbb Z$ of
distinct offsets. Let $\rho$ be an extracted logarithmic law of
$(\lambda(Qn+r+i))_{i\in U}$. There is a probability law of signs
\[
                 (X_i(t))_{i\in U,\ t\in\mathbb Z}
\]
with the following properties:
\begin{enumerate}
\item its cylinder laws are invariant under
$(i,t)\mapsto(i,dt+bi+c)$ for every $d\ge1$ and $b,c\in\mathbb Z$;
\item for all $s,j\in\mathbb Z$, the vector
$(X_i(si+j))_{i\in U}$ has law $\rho$;
\item distinct coordinates are orthogonal:
$\mathbb E X_i(t)X_{i'}(t')=0$ whenever $(i,t)\ne(i',t')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Pass to a common subsequence on which every fixed translated correlation used
below exists. This is possible because the collection is countable. For
$S\subset U$, put
\[
 f_S(D)=\lim_j\mathbb E^{\log}_{n\in I_j}
                    \prod_{i\in S}\lambda(Qn+D(r+i)),\qquad D\ge1.
\]
Tao--Ter\"av\"ainen's structural theorem with affine coefficients
\cite[Theorem A.1(i)]{tt_structure} says that each $f_S$ is a uniform limit
of periodic functions. Hence, for every $\varepsilon>0$, there is a common
period $T$, divisible by $Q$ and larger than the diameter of $U$, such that
\begin{equation}\label{eq:periodic-transfer}
 |f_S(D)-f_S(1)|\le2\varepsilon
 \quad(D\ge1,\ D\equiv1\pmod T,\ S\subset U).
\end{equation}
Only uniform periodic approximation is used here; no uniformity in a growing
modulus is asserted.

For fixed positive integers $v,w$, extract the logarithmic law of
\begin{equation}\label{eq:lift-array}
 X_i^{v,w}(t)=\lambda\bigl(Qn+r+i+T(wi+vt)\bigr).
\end{equation}
It is stationary in $t$, because $Tv$ is divisible by $Q$. Any two distinct
coordinates in \eqref{eq:lift-array} are evaluations at distinct affine
forms: different colours remain distinct modulo $T$, and for the same colour
the coefficient $Tv$ is nonzero. Their correlation vanishes by the
logarithmic two-point theorem \cite[Theorem 1.3]{tao_two}.

Let $p_1,p_2,\ldots$ be the primes and define
\[
 V_N=\left\{\prod_{k\le N}p_k^{e_k}:0\le e_k<N\right\},
 \qquad H_N=N^2\max V_N.
\]
Average the laws \eqref{eq:lift-array} uniformly over $v\in V_N$ and
$H_N<w\le2H_N$. For fixed $d\ge1$, the uniform distributions on $V_N$ and
$dV_N$ differ in total variation by $o_d(1)$: after all prime factors of $d$
have appeared, only a fixed number of boundary layers of the exponent boxes
are lost. The shear $t\mapsto t+bi$ replaces $w$ by $w+bv$ and changes its
uniform distribution by at most $|b|\max V_N/H_N=|b|/N^2$. Time translation
already preserves each law. A subsequential limit as $N\to\infty$ therefore
has all the invariances in (i).

On a fixed line $t=si+j$, the argument in \eqref{eq:lift-array} is
\[
 Qn+r+Di+Tvj,\qquad D=1+T(w+sv).
\]
For large $N$, $D>0$ and $D\equiv1\pmod T$. The difference
$Tvj-(D-1)r$ is divisible by $Q$. A fixed translation of $n$ therefore
identifies each moment on this line with $f_S(D)$, up to an error which
vanishes in the arithmetic limit. Equation \eqref{eq:periodic-transfer}
places it within $2\varepsilon$ of the corresponding moment of $\rho$.
Here the arithmetic limits were taken first, with $v,w$ fixed.
Finally let $\varepsilon\downarrow0$ and take another limit of cylinder
laws. Moments determine laws on a finite sign alphabet, so (ii) follows.
Orthogonality and all the invariances are closed cylinder conditions and
survive both limiting operations.
\end{proof}

The marginal process $t\mapsto(X_i(t))_{i\in U}$ is strongly stationary in
the usual sense: all its finite-dimensional laws are unchanged when every
time is multiplied by the same positive integer. The additional shear
invariance in Lemma~\ref{lem:stationary-lift} records why the required
arithmetic law is retained.

\begin{proposition}[Reduction to totally ergodic systems]
\label{prop:total-ergodic-transfer}
Let $h\ge1$ and let $a$ be any extracted logarithmic mean of
\[
                    \prod_{i=0}^3\lambda(Qn+r+ih),
\]
where $Q,r,h$ are fixed. Suppose that a constant $B$ bounds
\begin{equation}\label{eq:ergodic-four-term}
 \left|\lim_{N\to\infty}\frac1N\sum_{k=1}^N
          \int F_0\,(F_1\circ S^k)\,(F_2\circ S^{2k})
                         (F_3\circ S^{3k})\,d\mu\right|
 \le B
\end{equation}
for every totally ergodic probability-preserving system and every four real
$F_i$ satisfying $|F_i|\le1$ and $\int F_i\,d\mu=0$. Then $|a|\le B$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:stationary-lift} with offsets $0,h,2h,3h$.
Write $S$ for the time shift and $F_i=X_{ih}(0)$. Property (ii) gives
$\int\prod_i F_i\circ S^{ihk}\,d\mu=a$ for every positive integer $k$.
By \cite[Theorem 6.6]{frantz_stationary}, almost every ergodic component of
a strongly stationary system is totally ergodic. The global pair
orthogonality yields
\[
 \left\|\frac1N\sum_{k=1}^N F_i\circ S^k\right\|_2^2=\frac1N.
\]
The mean ergodic theorem implies
$\mathbb E(F_i\mid\mathcal I_S)=0$. Thus $F_i$ has mean zero on almost
every ergodic component, simultaneously for the four colours. This is the
componentwise centring needed in \eqref{eq:ergodic-four-term}.
On each such component $S^h$ is totally ergodic. The multiple averages
converge there by the Host--Kra theorem. Integrating their limits, using
bounded convergence and the identity before the decomposition, gives $a$ as
an average of quantities bounded in modulus by $B$.
\end{proof}

In particular this proposition applies both to an unrestricted origin and to
any fixed residue class of that origin. The original quartic is included
because complete multiplicativity gives the exact identity
\begin{equation}\label{eq:quartic-class-identity}
 \lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)
                =\prod_{i=0}^3\lambda(3n+i).
\end{equation}
If $n\equiv a\pmod q$, the origin on the right lies in
$3a\pmod{3q}$. This identity does not equate its mean with the mean over all
origins. Proposition~\ref{prop:total-ergodic-transfer} supplies the same
bound for both means separately.

\section{The horizontal form and its vertical error}
\label{sec:vertical-transfer}

The four-term average in \eqref{eq:ergodic-four-term} is controlled by the
factor $Z_2$. We use the characteristic-factor theorems of Host--Kra and
Ziegler \cite{host_kra,ziegler} and Ziegler's nilsystem progression formula
\cite{ziegler_nilsystem}; the exact forms needed are also stated as Theorems 6.2 and
6.3 in \cite{frantz_stationary}. We make the ensuing real-variable estimate
explicit, since its dependence on the horizontal norms is part of the
computer certificate.

\begin{lemma}[A fourth Fourier moment on a connected group]
\label{lem:fourth-fourier}
Let $K$ be a compact connected abelian group with normalized Haar measure.
For a real measurable $f:K\to[-1,1]$ of mean $m$,
\begin{equation}\label{eq:fourth-fourier}
 \sum_{\chi\ne0}|\widehat f(\chi)|^4
 \le (1-|m|)^3\left(\frac13+|m|\right)
 \le\frac13(1-m^2)^2.
\end{equation}
\end{lemma}

\begin{proof}
The assertion is immediate for the trivial group. Otherwise Haar measure is
atomless. On the weak-star compact convex set of real $[-1,1]$-valued
functions of mean $m$, the sum on the left is convex and weak-star lower
semicontinuous: its finite subsums have these properties. The extreme
points are sign functions. Indeed, a function which stays a positive
distance from both endpoints on a set of positive measure admits two
opposite nonzero mean-zero perturbations on that set. The closed convex
sublevel set of any proposed bound contains the whole set once it contains
these extreme points, by Krein--Milman.

For a sign function, change its overall sign if necessary and write
$f=2\mathbf1_A-1$ with $\alpha=|A|=(1-|m|)/2\le1/2$. Let
$g=\mathbf1_A*\mathbf1_{-A}$. The Riesz--Sobolev inequality on compact
connected abelian groups \cite[Theorem 1.1]{christ_iliopoulou} bounds
$\int_Cg$ for every prescribed $|C|$ by the corresponding quantity for
centred arcs on the circle. Since
\[
 \int(g-u)_+=\sup_C\left(\int_Cg-u|C|\right),
\]
integration in $u\ge0$ also bounds $\int g^2$ by the value for arcs.
Their autocorrelation is the triangular function
$(\alpha-\|t\|)_+$, whose squared integral is $2\alpha^3/3$.
Parseval consequently gives
\[
 \sum_{\chi\ne0}|\widehat f(\chi)|^4
 =16\bigl(\|g\|_2^2-\alpha^4\bigr)
 \le16(2\alpha^3/3-\alpha^4).
\]
This is the first expression in \eqref{eq:fourth-fourier}. For
$r=|m|$, the second inequality follows from
$(1+r)^2/3-(1-r)(1/3+r)=4r^2/3$.
\end{proof}

For four real centred functions on $K$, define
\begin{equation}\label{eq:horizontal-form}
 \begin{split}
 \mathcal Q_K(f_0,f_1,f_2,f_3)
   &=\int_{K^2} f_0(2u-v)f_1(u)f_2(v)f_3(2v-u)\,du\,dv,\\
 P&=\prod_{i=0}^3\|f_i\|_2.
 \end{split}
\end{equation}

\begin{proposition}[Reduction with the norm-dependent error]
\label{prop:vertical-error}
Suppose that, for every compact connected abelian $K$ and every real
centred $f_i:K\to[-1,1]$,
\begin{equation}\label{eq:geometric-bound}
       |\mathcal Q_K(f_0,f_1,f_2,f_3)|
              +\frac13(1-\sqrt P)^2\le B.
\end{equation}
Then \eqref{eq:ergodic-four-term} holds with the same $B$.
\end{proposition}

\begin{proof}
Project the four observables to $Z_2$, then approximate by their conditional
expectations on finite two-step nilsystem factors. Conditional expectation
preserves reality, the bound by one, and mean zero. A telescoping expansion
of the four factors bounds the error in the integral by the sum of the four
$L^1$ approximation errors. The nilsystem factors of a totally ergodic
system remain totally ergodic.

Consider one such nilsystem $Y=N/\Gamma$, with translation by $a$, in the
standard presentation $N=\langle N^0,a\rangle$. The compact vertical group
$V$ induced by the commutators is connected. In step two it is generated by
the connected images $[N^0,N^0]$ and $[a,N^0]$ containing the identity;
their closure is connected as well. The horizontal quotient is a compact
connected abelian rotation: a nontrivial finite component quotient would
contradict total ergodicity.

Let $\nu$ be the integrated four-term progression measure. It is the
corresponding coordinate marginal of Haar measure on the Hall--Petresco
nilmanifold \cite[Proposition 4.7]{frantz_host_log}. Its polynomial
description \cite[Appendix B.1, equation (45)]{frantz_host_log} makes it
invariant under all vertical quadratic jets
\[
 (v_0,v_0v_1,v_0v_1^2v_2,v_0v_1^3v_2^3),\qquad v_0,v_1,v_2\in V.
\]
To justify the Fourier expansion for measurable observables, choose a
positive real trigonometric approximate identity $K_\ell$ on $V$ and set
\[
 F_{i,\ell}(y)=\int_V K_\ell(v)F_i(vy)\,dv.
\]
These functions have finite vertical Fourier support, remain real and
bounded by one, and have the same vertical means $f_i$ as $F_i$. They
converge to $F_i$ in $L^1(Y)$. Since every coordinate marginal of $\nu$
is Haar measure on $Y$, telescoping gives
\begin{equation}\label{eq:vertical-smoothing-error}
 \left|\int\prod_{i=0}^3 F_i(y_i)\,d\nu
       -\int\prod_{i=0}^3 F_{i,\ell}(y_i)\,d\nu\right|
 \le\sum_{i=0}^3\|F_i-F_{i,\ell}\|_{L^1(Y)}\longrightarrow0.
\end{equation}
For the smoothed functions, the jet invariances show that the only
possible vertical frequency tuples are
\[
                      (-\chi,3\chi,-3\chi,\chi).
\]
This follows by solving the three character equations for the powers of
$v_0,v_1,v_2$. The dual of $V$ is torsion-free, so multiplication by three
is injective. The zero tuple contributes the horizontal expression
\eqref{eq:horizontal-form}, where $f_i$ is the vertical mean of $F_i$.
The change of variables is $u=x+y$, $v=x+2y$ in the horizontal progression
$(x,x+y,x+2y,x+3y)$.

For each fixed horizontal progression, apply H\"older to the finite sum
of the nonzero vertical modes and then use
Lemma~\ref{lem:fourth-fourier} in each fibre. Choices of fibre sections
introduce phases of modulus one and do
not affect the bound. The resulting error is at most
\[
             \frac13\prod_{i=0}^3(1-f_i(x_i)^2)^{1/2}.
\]
The horizontal progression measure has product Haar marginals on every
pair of distinct sites. Indeed, multiplication by a nonzero integer is
surjective on a connected compact abelian group. Cauchy--Schwarz, with
the sites grouped into two pairs, therefore bounds the integrated error
by
\[
             \frac13\prod_{i=0}^3(1-\|f_i\|_2^2)^{1/2}.
\]
For $v_i=\|f_i\|_2^2$, H\"older on a two-point space gives
\[
       \left(\prod_i v_i\right)^{1/4}
       +\left(\prod_i(1-v_i)\right)^{1/4}\le1.
\]
Since $(\prod_i v_i)^{1/4}=\sqrt P$, the error is at most
$(1-\sqrt P)^2/3$. This bound is independent of $\ell$, because positive
vertical smoothing leaves every $f_i$ unchanged. Passing to the limit
in \eqref{eq:vertical-smoothing-error} proves
\eqref{eq:ergodic-four-term} at every finite nilsystem stage by
\eqref{eq:geometric-bound}, and then at the inverse limit by the initial
$L^1$ approximation.
\end{proof}

\begin{lemma}[It suffices to use the circle]
\label{lem:circle-reduction}
If \eqref{eq:geometric-bound} holds for $K=\mathbb T$, it holds for every
compact connected abelian group.
\end{lemma}

\begin{proof}
Approximate the four profiles in $L^2$ by real centred trigonometric
polynomials, still bounded by one, using positive approximate identities.
Their finitely many characters generate a finitely generated torsion-free
abelian group, so the four polynomials factor through a torus
$\mathbb T^d$. Choose $v\in\mathbb Z^d$ outside the finitely many
hyperplanes arising from nonzero frequencies in the means, in the squared
norms, and in the four-term expansion. Substitution $z=vt$ then preserves
all four means, all four norms, and the four-term integral exactly. It
also preserves the pointwise bound by one. Apply the circle inequality
and let the approximation errors tend to zero. Continuity follows from
Cauchy--Schwarz and the product Haar marginals of the two pairs of sites.
\end{proof}

The remaining task is thus the single concrete inequality
\eqref{eq:geometric-bound} on $\mathbb T$. Its right-hand side is established
by the finite certificate in the next section. Combining that inequality
with Propositions~\ref{prop:vertical-error} and
\ref{prop:total-ergodic-transfer} proves the logarithmic bound, without
assuming that the original correlation has a limit.

\section{A finite certificate for the circle inequality}
\label{sec:certificate}

We now prove the circle estimate required by
Proposition~\ref{prop:vertical-error}. The exact constant is
\[
                  B_* = \frac{196567331}{402653184}.
\]
The proof combines analytic bounds for a single ternary projection with a
finite interval calculation. The intervals cover all real parameters;
sampling a collection of test functions is not used. The accompanying
source package contains the integer tables and the programs which verify
them. Appendix~\ref{app:local-certificate} gives the analytic derivations
and the exact mathematical specification of every local input. We describe
the mathematical objects checked by those programs and the invariant of
the final recurrence.

\subsection{Ternary projection and successive losses}

It is convenient in this section to write
\[
 Q=\int_{\mathbb T^2}A(u)B(v)E(2u-v)O(2v-u)\,du\,dv.
\]
The four profiles are real, centred and bounded by one. Define
\[
 T_3F(t)=\frac13\sum_{a=0}^2F(t+a/3),\qquad
 v_F=\|F\|_2^2,\qquad q_F=\frac{\|T_3F\|_2^2}{v_F}.
\]
A zero norm makes $Q=0$ and can be handled separately. At a given step the
two active profiles are $A,B$. Put
\[
 a=\|A\|_2\|B\|_2,\quad b=\|E\|_2\|O\|_2,\quad
 P=ab,\quad t=\sqrt{q_Aq_B},\quad
 x=\sqrt{(1-q_A)(1-q_B)}.
\]
Then $t+x\le1$. Replacing the two active profiles by their projections
gives a new form $Q'$. Since $T_3A(u)=A'(3u)$ and similarly for $B$, the
change of variables $(e,o)=(2u-v,2v-u)$ gives
$3u=2e+o$, $3v=e+2o$. After two harmless reflections, $Q'$ has the same
form, with the previous passive pair active, and
\begin{equation}\label{eq:mass-transition}
               (a,b,P)\longmapsto(b,at,Pt).
\end{equation}
Iteration defines $Q_j,a_j,b_j,P_j,t_j,x_j$. Every two steps each original
profile has undergone one more projection to frequencies divisible by
three, followed by division of those indices. For centred trigonometric
polynomials the descent terminates. Approximation and Parseval give
$P_j\to0$ for the original measurable profiles.

The two geometric identities used to retain the losses are
\begin{equation}\label{eq:elementary-ternary-loss}
 |Q_j-Q_{j+1}|
 \le\frac{P_jx_j}{\sqrt2}
          \sqrt{1-t_{j+1}^2-x_{j+1}^2/2},
\end{equation}
and
\begin{equation}\label{eq:energy-constraint}
 v_F(1-3q_F)\le\frac23,\qquad
 U_F:=\int F(s)F(s+1/3)\,ds=\frac{v_F(3q_F-1)}2\ge-\frac13.
\end{equation}
For \eqref{eq:elementary-ternary-loss}, condition on the cosets of
$\mathbb T[3]$. The two active mean-zero triples have three relative
correlations. Their mean is zero and their squared mean is half the
product of their variances, because cyclic shift acts as a rotation
through $2\pi/3$ on the real two-dimensional mean-zero subspace. Centre
the passive product on the same three relative positions and apply
Cauchy--Schwarz. Its exact squared norm is
$b^2-(b')^2-e_Ee_O/2$, where $e_F=v_F-\|T_3F\|_2^2$.
This is \eqref{eq:elementary-ternary-loss}. For
\eqref{eq:energy-constraint}, the sum of the three pairwise products of
numbers in $[-1,1]$ is at least $-1$, as is checked at the vertices of the
cube. Integration and the identity for the squared sum of the triple give
both assertions.

\subsection{Information retained by the local bounds}

There are three nonzero Fourier channels at a projection step. If the two
active residues are $1,1$ modulo three, the passive residue pairs are
$(-1,-1),(1,0),(0,1)$. The conjugate active pair supplies their conjugates.
The passive products are orthogonal in $L^2(\mathbb T^2)$, since the
passive coordinates are independent Haar variables. Subdividing the two
active classes modulo nine records more of this orthogonality.

Let $p=(p_0,p_1,p_2)$ and $r=(r_0,r_1,r_2)$ be their normalized energy
distributions on the three subclasses. For $d\in\mathbb Z/3\mathbb Z$
set $w_d=\sum_i p_i r_{i+d}$ and $m_d=\max_i p_i r_{i+d}$. The channel
coefficients are bounded by
\[
 C_0=\sqrt{w_0},\qquad
 C_d=\begin{cases}
 \sqrt{w_d},&2m_d\le w_d,\\
 (\sqrt{m_d}+\sqrt{w_d-m_d})/\sqrt2,&2m_d>w_d
 \end{cases}\quad(d=\pm1).
\]
To see this, apply Bessel to the three orthogonal active products within
one channel. In a nonzero channel the real centred passive profile gives
the additional individual bound $1/\sqrt2$; the resulting optimization is
the support function of the positive unit ball with each coordinate at
most $1/\sqrt2$. The elementary Fourier lemma producing this additional
bound, including its dyadic frequency partition, is proved in
Appendix~\ref{app:real-factor}.

The normalized projection loss is bounded by the norm of
\[
        M(p,r)=\begin{pmatrix}
           C_0/2&C_1/\sqrt2\\ C_{-1}/\sqrt2&0
        \end{pmatrix}.
\]
The interval proof on the two probability simplexes gives
\begin{equation}\label{eq:homogeneous-59}
 \|M(p,r)\|\le\frac{59}{100},\qquad
 |Q_j-Q_{j+1}|\le\frac{59}{100}(P_j-P_{j+1}),\qquad
 |Q_j|\le\frac{59}{100}P_j.
\end{equation}
For clarity, the matrix inequality has a rational certificate. With
$W_d\ge C_d^2$ and $f=W_0+2(W_1+W_{-1})$, it is enough to check
\[
       f\le8h^2,\qquad 4h^4-h^2f+W_1W_{-1}\ge0,
       \qquad h=59/100.
\]
These conditions place both squared singular values below $h^2$.
Parametrize each simplex by $(s,(1-s)t,(1-s)(1-t))$ and subdivide the
four-dimensional cube. Each $w_d$ is separately affine, so its extrema
on a box occur at vertices. The expression defining $C_d$ as a support
function is increasing in each weight, which gives directed bounds for
the remaining terms. The verified subdivision has $18\,528\,168$
terminal boxes. The associated directional bounds and six further
applications of the one-step recurrence give the table
\texttt{hom59.inc}; the data and their verifiers are supplied.

Fourier bounds are combined with finite identities on nine translates.
For each of four words of length nine, let $m_i\in\{0,1,2,3\}$ count its
nonconstant triples at positions differing by three. Let $I$ be the sum
of the $81$ products in the four-form pattern on
$(\mathbb Z/9\mathbb Z)^2$, and let $I'$ be the analogous sum after
projecting the two active words. The enumerator records the exact maxima
of $|I-kI'/10|$ for $k=0,\ldots,9$ and for every tuple $(m_1,m_2,m_3,m_4)$.
Integer linear majorants in
\[
 1,\quad U_1+U_2,\quad U_3+U_4,\quad U_1U_2,\quad U_3U_4,
                \quad(U_1+U_2)(U_3+U_4)
\]
are checked against these maxima on all $4^4$ tuples. Here the finite
substitution is $U_i=1-4m_i/9$.

For the passage to real profiles, round each value independently to a
sign with that expectation and average over Haar. Multilinearity gives
$\mathbb E I=81Q$, $\mathbb E I'=81Q'$. Moreover
$\mathbb E m_i=9(1-U_i)/4$, and statistics at distinct sites are pairwise
independent under their Haar coordinates. Thus each checked polynomial
majorant $G$ gives the continuous inequality
\[
                  |Q|\le G(U_1,U_2,U_3,U_4)+(k/10)|Q'|.
\]
The maximum of a separately affine $G$ on a box lies at a vertex.
This explains why the discrete identities constrain the original real
profiles rather than only sign-valued test functions.

Two further tables retain the same variances in the sign and Fourier
bounds. They contain $32\,340$ energy bounds and $1\,187$ certified
rectangles in $(a,b,t)$, respectively. A rectangle can improve a grid
cell only when it contains that cell entirely; the latter rectangles
improve $451$ cells of a $40^3$ table. In every transition that meets
several cells, the program uses the largest of their upper bounds.
The detailed inequalities, including the three-valued rounding used when
the passive norms are below one, appear in
Appendix~\ref{app:coupled-tables}.
They preserve the relations
\eqref{eq:energy-constraint} before maximizing. Dropping those relations
would lose the gain below one half.

\subsection{The invariant of the finite recurrence}

The recurrence stores upper bounds for
\[
                         J_j=|Q_j|-\gamma P_j,
                         \qquad\gamma=1/32.
\]
The product $P_j$ is divided into $N$ equal intervals. Each pair norm
$a_j,b_j$ has a separate label among $H$ intervals. A transition retains
the shared passive label and follows the relation
\eqref{eq:mass-transition}. There are also $L$ intervals for the loss
$x_j$, with endpoints $1-(1-i/L)^2$. All upper and lower arithmetic
bounds are rational; square roots and divisions are rounded in the
required direction with integer operations.

The proof of the recurrence is induction on the product interval.
Strictly smaller product intervals have already been bounded.
For a cell $I_q=[q/N,(q+1)/N]$ above the starting index, let $j_0$
be an entry rank and $m$ the last rank in that cell, so that
$P_{m+1}<q/N$. Such a last rank exists since $q>0$ and $P_j\to0$.
If three successive products $P_j,P_{j+1},P_{j+2}$ lie in $I_q$, then
$t_{j+1}\ge q/(q+1)$ and \eqref{eq:elementary-ternary-loss} gives
\[
 |Q_j-Q_{j+1}|\le
 \sqrt{\frac{2q+1}{2(q+1)^2}}\,(P_j-P_{j+1}).
\]
Above the starting index this coefficient is at most $\gamma$, so
$J_j\le J_{j+1}$ for $j_0\le j\le m-2$. This does not cover the
transition from $m-1$ to $m$. The last two transitions must both be paid.
More precisely, if $E_j\ge|Q_j-Q_{j+1}|$ is the certified cost used for
transition $j$, then, whenever $j_0\le m-1$,
\begin{equation}\label{eq:last-two-transitions}
 \begin{split}
 J_{j_0}\le J_{m-1}
 &\le J_{m+1}
       +E_{m-1}-\gamma(P_{m-1}-P_m)\\
 &\hspace{26mm}+E_m-\gamma(P_m-P_{m+1}).
 \end{split}
\end{equation}
For a visit consisting of the single rank $j_0=m$, the corresponding
bound is simply $J_m\le J_{m+1}+E_m-\gamma(P_m-P_{m+1})$.

Both implementations, \texttt{rec\_xyz.cpp} and
\texttt{rec\_disque.cpp}, follow precisely this order. The passes with
\texttt{r<q} first store the exiting candidates, including their exit
costs. The pass with \texttt{r==q} reads those candidates through
\texttt{future} and adds the preceding transition cost. Only then does
the closure using \texttt{last}, \texttt{forward} and \texttt{reverse}
transfer the resulting bound to earlier ranks in the same cell.
Single-rank visits remain covered by the already stored exit candidates.
The starting-index test also ensures that every same-cell transition
has $x_j\le1/(q+1)$ below the first positive loss-grid endpoint, which
justifies performing this closure in loss bin zero.

During the internal steps the two pair norms may exchange roles, but
each physical pair only loses mass. Between two states in $I_q$, the
value of either physical pair is at least its earlier value times
$q/(q+1)$. The closure therefore retains both orientations and every
pair of labels compatible with these inequalities; it does not replace
the two paid transitions by a free exit. Below the starting index the
recurrence uses \eqref{eq:homogeneous-59}.

The threshold used to discard impossible states is also justified by an
inequality on the entire trajectory. The cumulative projection bound is
\[
 |Q_0-Q_j|\le D(a_j,b_j,P_j),\qquad
 D(a,b,P)=\min\{4(1-\sqrt P)^2,
                  (1-b)(3-2a-b),(1-a)^2+(1-b)^2\}.
\]
Its proof expands the cumulative ternary projections and uses the
two-residual cancellations proved in
Appendix~\ref{app:weights-cumulative}. Since
$P_j\le P_0$, a trajectory with
$|Q_0|+(1-\sqrt{P_0})^2/3\ge g$ must satisfy at every step
\[
 |Q_j|\ge g-D(a_j,b_j,P_j)-(1-\sqrt{P_j})^2/3.
\]
Only a state violating this necessary condition can be removed. The
reported upper bound is the maximum of $g$ and the upper bound for all
surviving initial states. Thus $g$ is a computational threshold, not an
assumption on the correlation.

The retained candidates are pruned only by componentwise domination
within a fixed passive-weight label: a candidate is removed when another
has at least its admissible mass, transition coefficient and value.
The Python reference keeps the whole candidate list and uses arbitrary
precision integers. This gives a separate implementation of the same
induction on small grids.

The source also retains an optional earlier stopping bound
$b(P)=5/8-\sqrt{135/512}(1-P)$. It is inactive in the present calculation:
$b(P)-(59/100)P$ is affine and is at least $7/200$ on $[0,1]$.
The directed rounding errors at the stated integer scale are smaller
than this margin. Consequently the proof of the present bound does not
require that earlier numerical certificate.

\begin{proposition}[Certified circle estimate]
\label{prop:certified-circle}
For four real centred $f_i:\mathbb T\to[-1,1]$, with
$P=\prod_i\|f_i\|_2$,
\[
           |\mathcal Q_{\mathbb T}(f_0,f_1,f_2,f_3)|
                +\frac13(1-\sqrt P)^2
                  \le\frac{196567331}{402653184}.
\]
\end{proposition}

\begin{proof}
Use the local bounds and recurrence above with
\[
                 (N,L,H,\gamma)=(3072,1,256,1/32),
                 \qquad g_0=488/1000.
\]
The integer scale is $T=805306368$ and the actual threshold is
$g=\lfloor Tg_0\rfloor/T$. The exact maximum of the surviving initial
states, after restoring $\gamma P_0$ and the vertical term with outward
rounding, is $393134662/T$, reached in product cell $3071$. It exceeds
$g$. The recurrence invariant therefore bounds every admissible
trajectory by $393134662/805306368=196567331/402653184$.
All entries in this calculation are integer comparisons over covering
intervals. Passing from trigonometric polynomials to the measurable
profiles follows by the continuity already used in
Lemma~\ref{lem:circle-reduction}.
\end{proof}

The verifier distinguishes three tasks: enumeration of the finite word
maxima, certification of the continuous local tables, and evaluation of
the final recurrence. Repeating the last task alone presupposes the
checked input tables. Appendix~\ref{app:reproducibility} identifies the
reference outputs and the commands that reproduce each stage.

\section{Five consecutive signs}
\label{sec:five-signs}

The five-letter calculation of Tao--Ter\"av\"ainen
\cite[Section~7]{tt_patterns} is the starting point.  The strict quartic
bound below one half forces at least five of the eight opposite pairs with
equal endpoints to have positive mass, yielding twenty-six words in total.
The qualitative positivity of the other sixteen words already follows
from earlier correlation results and a run-exit argument.  We first make
that deduction and its quantitative refinement explicit.

Fix a logarithmic limit law of $X_j=\lambda(n+j)$ on windows whose harmonic
mass tends to infinity.  All moments below belong to this same law.  Put
\[
 a=\mathbb E X_0X_1X_2X_3,\qquad
 b=\mathbb E X_0X_1X_2X_4,\qquad
 d=\mathbb E X_0X_1X_3X_4.
\]
The number $a$ averages over all origins.  It need not equal the
correlation $c$ conditioned on origins divisible by three.
For $s\in\{-1,1\}^5$, let $P_s=\mathbb P((X_0,\ldots,X_4)=s)$.

\begin{lemma}[The five-letter distribution]\label{lem:five-walsh}
Writing $t=s_0s_1s_2s_3s_4$, one has
\begin{equation}\label{eq:five-walsh}
 32P_s=1+t\bigl((s_0+s_4)a+(s_1+s_3)b+s_2d\bigr),
 \qquad |d|\le\frac23.
\end{equation}
In particular, the law is invariant under global sign reversal and under
reflection of the five sites.  The earlier bound $|a|\le1/2$ also holds.
All these statements remain valid for $(X_{hj})_j$ at any fixed positive
integer common difference $h$, with parameters $a_h,b_h,d_h$.
\end{lemma}

\begin{proof}
The formula \eqref{eq:five-walsh} is \cite[(7.4)]{tt_patterns}, with
its third parameter renamed $d$.  We recall its derivation to specify the
inputs used below.
Expand the cylinder indicator as
$2^{-5}\prod_{i=0}^4(1+s_iX_i)$.  Tao's two-point theorem and
Tao--Ter\"av\"ainen's odd-order theorem annihilate all nonconstant terms
except those of order four.  Stationarity identifies the first and last
consecutive quadruples.  Reflection invariance of the even correlations,
obtained from the isotypy theorem, identifies the two quadruples of type
$b$; see \cite{tao_two,tt_structure} and
\cite[Lemma~7.1]{tt_patterns}.  Vanishing of all odd moments also gives
global sign symmetry of the full process.
This gives \eqref{eq:five-walsh}.
The following estimate makes quantitative the three-translates mechanism
of \cite[Lemma~7.3]{tt_patterns}.
For $Y_j=X_jX_{j+1}X_{j+3}X_{j+4}$ one has
$Y_0Y_1Y_2=X_0X_6$, whose mean is zero.  If $\sigma$ is a preferred
sign of $Y_j$, then
\[
 \frac12=\mathbb P(Y_0Y_1Y_2\ne\sigma)
 \le\sum_{j=0}^2\mathbb P(Y_j\ne\sigma)
 =\frac{3(1-|d|)}2.
\]
Thus $|d|\le2/3$.
Finally, put $Q_j=X_jX_{j+1}X_{j+2}X_{j+3}$.  Since
$Q_0Q_1=X_0X_4$ has mean zero,
\[
 2|a|=|\mathbb E(Q_0+Q_1)|
 \le\mathbb E|Q_0+Q_1|=1+\mathbb E(Q_0Q_1)=1.
\]
This is the earlier one-half bound; compare
\cite[Proposition~7.1]{tt_structure}.  Replacing every shift by its
multiple by $h$ proves the assertions at a fixed common difference.
Throughout, the origins are unrestricted; no reflection identity on a
single prescribed origin class is needed.
\end{proof}

The proof of \cite[Theorem~1.14]{tt_patterns} already gives positive
lower natural density for twelve of the following words: the eight with
$s_0\ne s_4$ and $s_1\ne s_3$, and the four obtained from $++++-$ by
sign reversal and reflection.  The other four are the orbit of $+-+--$
under these symmetries.  Their qualitative positivity follows from the
same earlier inputs, as the elementary run estimate below shows.

\begin{proposition}[Quantitative bounds for sixteen specified words]
\label{prop:sixteen-words}
Every word with $s_0\ne s_4$ has positive mass.  More precisely,
\[
 P_s\ge
 \begin{cases}
  1/96,&s_1\ne s_3,\\[2pt]
  2167/1246272,&s_1=s_3.
 \end{cases}
\]
These bounds hold in every logarithmic limit law on the stated windows.
Each of these sixteen specified words consequently has positive lower
natural density.  The same assertions hold at every fixed positive
integer common difference.
\end{proposition}

\begin{proof}
In the first case $ts_2=s_0s_4s_1s_3=1$, and
\eqref{eq:five-walsh} gives $P_s=(1+d)/32\ge1/96$.
The remaining eight words are the exits from a constant or alternating
four-letter run, together with their reflections and opposites.
It is enough to treat the two words $++++-$ and $+-+--$.

For the alternating case replace $X_j$ by $(-1)^jX_j$.
Global sign symmetry makes the resulting process stationary, and all
distinct pairs remain orthogonal.  We may therefore consider a stationary,
sign-symmetric process $Y$ with orthogonal distinct pairs and write
\[
 p=\mathbb P(Y_0=\cdots=Y_3=1,Y_4=-1),\qquad
 \rho=\mathbb P(Y_0=\cdots=Y_3=1)=\frac{1+a}{16}.
\]
The four-letter product is unchanged by the alternating substitution.

First, the old one-half bound alone gives a useful uniform threshold.
Let $A_L=\{Y_0=\cdots=Y_{L-1}\}$, with both signs counted.
Then $\mathbb P(A_4)=2\rho=(1+a)/8\ge1/16$.
Pair orthogonality gives
$\mathbb E(\sum_{j=0}^{L-1}Y_j)^2=L$, so that
$\mathbb P(A_L)\le1/L$.
If a run of length four exits before position $L$, its first exit is
one of $++++-$ and $----+$ at one of $L-4$ possible starts.
By stationarity and sign symmetry, for every $L>4$,
\[
 \frac1{16}\le\mathbb P(A_4)
 \le\frac1L+2(L-4)p.
\]
Choosing $L=30$ yields
\begin{equation}\label{eq:old-input-exit-bound}
 p\ge\frac{1/16-1/30}{2(30-4)}
   =\frac7{12480}>\frac1{2000}.
\end{equation}
The run-propagation method appears in
\cite[Corollary~2.8]{mrt_sign_patterns};
\eqref{eq:old-input-exit-bound} records the explicit constant obtained
by the present calculation.
Reflection and the alternating substitution cover all eight run exits.
Together with the first case, this proves from the earlier inputs alone
that
\begin{equation}\label{eq:old-sixteen-floor}
 P_s>\frac1{2000}\qquad(s_0\ne s_4).
\end{equation}
The argument applies unchanged to $(X_{hj})_j$ for every fixed $h$.

We now sharpen \eqref{eq:old-input-exit-bound} by weighting the runs.
For the appropriate choice of sign, \eqref{eq:five-walsh} gives
$32p=1-d\pm2b$.  Positivity of the eight equal-endpoint numerators gives
\[
 d\le1-2|a|,\qquad 2|b|\le1+d-2|a|,
 \qquad 32p\ge6|a|-2.
\]
In particular $a\ge-(16p+1)/3$ and
$2\rho\ge1/12-2p/3$.

Take positive weights $w_1,\ldots,w_k$ of sum one and set
\[
 C_w=\sum_iw_i^2,\qquad
 D_w=2\sum_{i,j}|i-j|w_iw_j,\qquad
 S=\sum_iw_iY_i.
\]
Pair orthogonality gives $\mathbb E S^2=C_w$.
Let $\pi_r$ be the intensity of starts of maximal constant runs of length
$r$, with both signs counted.  Infinite runs have zero mass, since
$\mathbb P(|\sum_{j<m}Y_j|=m)\le1/m$.  Counting exits and the possible
starts of a four-letter subword inside a run yields
\[
 \sum_{r\ge4}\pi_r=2p,\qquad
 \sum_{r\ge4}(r-3)\pi_r=2\rho.
\]
For $\phi(u)=(2u-1)_+^2$ define
\[
 G(r)=\sum_{s\in\mathbb Z}
       \phi\left(\sum_{i=s}^{s+r-1}w_i\right),
 \qquad w_i=0\quad(i\notin\{1,\ldots,k\}).
\]
A run carrying weight $u>1/2$ forces $S^2\ge(2u-1)^2$.
There can be at most one such run in a configuration, hence
$C_w\ge\sum_r\pi_rG(r)$.
Convexity of $\phi$ bounds $G(r+1)-G(r)$ by one: the increase obtained
by appending a weight is no larger than the corresponding increase after
all earlier weights have been included, and these latter increases
telescope.  For $r\ge k$, a direct count with
$F_j=\sum_{i\le j}w_i$ gives
\[
 G(r)=r-k+1+\sum_{j=1}^{k-1}(2F_j-1)^2=r-D_w.
\]
Here $D_w=4\sum_{j=1}^{k-1}F_j(1-F_j)$.
The increment bound therefore gives $G(r)\ge r-D_w$ for every $r$.
Keeping only $r\ge4$ and using the preceding identities, we obtain
\[
 C_w\ge2\rho-2p(D_w-3)
       \ge\frac1{12}-2p\left(D_w-\frac83\right).
\]
For $D_w>8/3$ it follows that
\begin{equation}\label{eq:exit-weight-bound}
 p\ge\frac{1-12C_w}{24D_w-64}.
\end{equation}
Use the twenty-five weights
\[
 w_{i+13}=\frac{169-i^2}{2925}\quad(-12\le i\le12).
\]
They satisfy $C_w=677/14625$ and $D_w=64928/4875$.
Substitution into \eqref{eq:exit-weight-bound} gives
$p\ge2167/1246272$.  Sign reversal and reflection cover all eight exits.

For completeness, the implication for lower natural density uses all
admissible windows, rather than only logarithmic prefixes.  If a specified
word had prefix frequencies $\epsilon_j\to0$ at $N_j$, choose
$\omega_j\to\infty$ so slowly that $\omega_j\epsilon_j\to0$ and
$N_j/\omega_j\to\infty$.  Its normalized harmonic mass in
$(N_j/\omega_j,N_j]$ would then be at most
$\omega_j\epsilon_j/(\log\omega_j+o(1))$, contradicting the uniform
positive lower bound in every extracted law.
\end{proof}

\begin{theorem}[Twenty-six five-letter words]\label{thm:twenty-six}
Let $p_{5,(j)}$ denote the $j$-th largest five-letter probability.
For $B=196567331/402653184$,
\begin{equation}\label{eq:twenty-six-threshold}
 p_{5,(26)}\ge\frac{1-2B}{32}
     =\frac{4759261}{6442450944}>0.0007387345.
\end{equation}
Consequently at least twenty-six five-letter words occur with positive
upper natural density.  The additional ten words need not be the same
in different logarithmic limit laws.
\end{theorem}

\begin{proof}
This is where the strict improvement $|a|\le B<1/2$ is used in the
five-letter count.  We insert it into the five-letter law of
\cite{tt_patterns} to extend the earlier count.
Put $v_i=ts_i$.  Opposite words have the same $v$, and
$\prod_iv_i=1$.  For equal endpoints put $x=v_0=v_4$.
For each $x=\pm1$, the four values of $32P_s$ on opposite pairs are
\begin{equation}\label{eq:equal-endpoint-numerators}
 1+d+2ax+2b,\quad 1+d+2ax-2b,\quad
 1-d+2ax,\quad1-d+2ax.
\end{equation}
Let $u=1-2B$.  For the stated $B$, one has $0<u<1/6$, and
$u/32$ is smaller than both bounds in Proposition~\ref{prop:sixteen-words}.
If $4|a|\ge u$, every value in the group $x=\operatorname{sgn}(a)$
exceeds its nonnegative counterpart by $4|a|$, and hence is at least $u$.
The average of the four values in the other group is
$1-2|a|\ge1-2B=u$.  At least one more value is therefore at least $u$.
If $4|a|<u$, in each group the two repeated values and the larger of
the first two are at least $1-|d|-2|a|>1/3-u/2>u$.
Thus at least five opposite pairs with equal endpoints meet the threshold.
Together with the sixteen specified words this proves
\eqref{eq:twenty-six-threshold}.

Choose a convergent subsequence of logarithmic prefix laws and retain the
twenty-six words given by that limit.  Each has upper logarithmic density
at least the stated threshold.  Summation by parts bounds upper
logarithmic density by upper natural density, proving the last assertion.
\end{proof}

\section{Six-letter words and an exact finite certificate}
\label{sec:six-signs}

The five-letter law alone leaves correlations of order six undetermined.
For six-letter words we use stationarity as a flow condition and retain
the exact divisions of Liouville on finite residue classes.  The finite
calculation has rational witnesses and an exhaustive integer verifier.

\begin{theorem}[Forty-four six-letter words]\label{thm:forty-four}
Let $p_{6,(44)}$ be the forty-fourth largest six-letter probability and put
$u=(1+2a)/4$.  Every logarithmic Liouville limit law satisfies
\begin{equation}\label{eq:forty-four-general}
 p_{6,(44)}\ge
 \min\left\{\frac{8707}{2064851523584},\frac{u^2}{4096}\right\}.
\end{equation}
In particular the bound $|a|\le B$ in this paper gives
\[
 p_{6,(44)}\ge\frac{8707}{2064851523584}
       >\frac1{237148447}.
\]
At least forty-four words therefore have positive upper natural density.
\end{theorem}

\begin{proof}
Write $Q_i=X_iX_{i+1}X_{i+2}X_{i+3}$.
Since $Q_0Q_1=X_0X_4$ has mean zero,
$u=\mathbb P(Q_0=Q_1=1)=(1+2a)/4$ and $0\le u\le1/2$.
Let $\eta=p_{6,(44)}$.
Global sign reversal and reflection partition the sixty-four words into
orbits of size two or four.  The words with mass greater than $\eta$
are at most forty-two in number.  Complete their union of orbits, if
necessary, to a mask $M$ containing forty or forty-two words.
Its complementary mass is at most $32\eta$.

Regard a six-letter word as an edge from its five-letter prefix to its
five-letter suffix.  Stationarity makes its probability a circulation on
this thirty-two-vertex graph.  Decompose the circulation into simple
directed cycles, each of length at most thirty-two.
Every cycle using an edge outside the recurrent part of $M$ must also
use an edge outside $M$.  The mass outside that recurrent part is at
most $1024\eta$.

The earlier inputs already give at least twenty-four vertices of mass
at least $1/2000$, including all sixteen specified opposite-endpoint
vertices by \eqref{eq:old-sixteen-floor}.  To see the other eight without
using $B$, put $\theta=32/2000$ in
\eqref{eq:equal-endpoint-numerators}.  If $4|a|\ge\theta$, the four
entries in the group $x=\operatorname{sgn}(a)$ are at least $\theta$,
because their counterparts are nonnegative.  If $4|a|<\theta$, at
least three entries in each group are at least
$1-|d|-2|a|>1/3-\theta/2>\theta$.
In either case four opposite pairs with equal endpoints meet the required
threshold.  If the recurrent part omits a specified
vertex or has fewer than twenty-four vertices, then
$\eta\ge1/(2000\cdot1024)$, which is stronger than the stated result.
Otherwise it lies inside a maximal admissible recurrent mask $F$.
Write $e$ for its complementary mass; still $e\le1024\eta$.

The exact enumeration and its witnesses have the following counts:
\[
\begin{array}{lr}
 \text{unions of forty or forty-two words}&110880\\
 \text{distinct admissible recurrent masks}&20257\\
 \text{maximal admissible masks}&9247\\
 \text{excluded by stationary scores}&8973\\
 \text{excluded by division scores}&272\\
 \text{remaining masks}&2.
\end{array}
\]
We describe the two kinds of witness so that the logical content of the
computation is explicit.

A stationary score on an odd-length block of $N$ signs is an integer
linear combination of reflected pair products, differences between
prefix and suffix cylinder indicators, the mean of the two end
quartic products, and indicators of the specified five-letter orbits at the
centre.  Its expectation has a rational lower bound
\[
 L=-\frac{|c_4|}{2}+\sum_o c_o|o|\rho_o,
 \qquad c_o\ge0,\quad \rho_o\in\{1/96,1/2000\}.
\]
Here the quartic contribution uses only $|a|\le1/2$, and the cylinder
contributions use the bounds established from the earlier inputs above.
The verifier enumerates every path permitted by $F$ and obtains an
integer maximum $h<L$.  If $A$ is a bound for the absolute value of
the score on any word, a forbidden six-letter subword occurs with
probability at most $(N-5)e$.  Thus
\begin{equation}\label{eq:stationary-witness}
 \eta\ge\frac{L-h}{1024(N-5)(A-h)}.
\end{equation}
The stationary witnesses use $N=7,9,11,13$, with respectively
$7074,1218,192,489$ masks.

For a division witness put $D=\lfloor(N-1)/5\rfloor$ and
$q=\operatorname{lcm}(1,\ldots,D)$, and condition the origin on one
class $r\pmod q$.  Whenever $1\le d\le D$, $j+5d<N$ and
$r+j\equiv0\pmod d$, exact multiplicativity identifies the six signs
at $j,j+d,\ldots,j+5d$ with $\lambda(d)$ times a consecutive word
on a class modulo $q/d$.  Since $F$ is sign-symmetric, the probability
of failure of that reading is at most $(q/d)e$.
Fixed dilation or translation of a window changes its unnormalized
harmonic mass by $O_{d,j}(1)$, so this comparison holds in the same
extracted law.  Let
\[
 K=\sum_{\substack{1\le d\le D,\ 0\le j<N-5d\\d\mid r+j}}\frac qd.
\]
The joint failure probability is at most $Ke$.
A score $f=\sum_{i<j}c_{ij}X_iX_j$ has conditional expectation zero
by the two-point theorem on distinct affine forms.
The verifier checks $f\le h<0$ on every accepted word and uses
$A=\sum|c_{ij}|$ on the rest.  This gives
\begin{equation}\label{eq:division-witness}
 \eta\ge\frac{-h}{1024K(A-h)}.
\end{equation}
If there are no accepted words, the bound is $1/(1024K)$.
The 272 division witnesses use block lengths at most thirty-one.
Taking the exact minimum in \eqref{eq:stationary-witness} and
\eqref{eq:division-witness}, including the elementary vertex bound,
gives $8707/2064851523584$.

It remains to treat the two masks not excluded by these witnesses.
Let $D_5$ be the eight five-letter words for which both adjacent
quartics are positive.  In binary notation, with a minus sign coded
by one, these words have codes
\[
 0,6,10,12,19,21,25,31.
\]
Let $F_0$ be the forty six-letter words whose prefix and suffix both
avoid $D_5$.  The two remaining masks are precisely
\[
 F_{\mathrm c}=F_0\cup\{000000,111111\},\qquad
 F_{\mathrm a}=F_0\cup\{010101,101010\}.
\]
In the first case, a prefix in $D_5$ must be constant if the first
edge is allowed, and its only allowed continuation stays constant.
In the second case the same assertion holds with alternating signs.
For either mask, pair orthogonality bounds the probability of a run
of the prescribed type and length $N$ by $1/N$.
A first departure is detected by one of the consecutive six-letter
windows.  Hence, for $N\ge6$,
\[
 u\le\frac1N+(N-4)e.
\]
Choose $N=\max(6,\lceil2/u\rceil)$ when $u>0$.
Since $u\le1/2$, one has $1/N\le u/2$ and $N-4\le2/u$.
Therefore $e\ge u^2/4$ and $\eta\ge u^2/4096$.
This proves \eqref{eq:forty-four-general}.
The new quartic bound is needed to exclude $a=-1/2$ in the two remaining
masks and to make the resulting minimum uniformly positive.
Indeed $u\ge(1-2B)/4$, and direct rational comparison gives
\[
 \frac{(1-2B)^2}{65536}
 =\frac{22650565266121}{2656331146614175432704}
 >\frac{8707}{2064851523584}.
\]
The passage to upper natural density is the same as in
Theorem~\ref{thm:twenty-six}.
\end{proof}

\paragraph{Reproducibility of the finite step.}
The data consist of the two integer witness files
\texttt{cert13.jsonl} and \texttt{dilate.jsonl} in the six-letter
certificate directory.  Running \texttt{python3 verifier.py 42}
re-enumerates all orbit masks, computes their strongly connected
components, checks every score on every admissible word, and
reconstructs the two exceptional masks.  The verification uses only
Python's standard library and exact integer or rational arithmetic.
The discovery of the witness coefficients is not a step of the proof.

\section{Twenty-eight words at common difference five}
\label{sec:step-five}

The comparison between two fixed common differences supplies a further
consequence.  It uses exact divisions by two, three and five, rather
than an identification of the correlation at all common differences.
The finite witnesses already give twenty-eight words using the earlier
quartic bound $1/2$.  We separate this consequence from the improvement
of its probability threshold obtained with $B$.

For $h\ge1$ put
\[
 a_h=\mathbb E(X_0X_hX_{2h}X_{3h}),\qquad
 \eta_h=p_{5,h,(28)},
\]
where the latter is the twenty-eighth largest probability at common
difference $h$.  Each $h$ is fixed before taking the logarithmic limit.

\begin{theorem}[Twenty-eight words from the earlier quartic bound]
\label{thm:step-five}
For every fixed positive integer $d$ coprime to six,
\[
 \eta_{5d}\ge\frac1{2800000}.
\]
In particular at least twenty-eight five-letter words at common
difference five have positive upper natural density.  For any five
prescribed words at that common difference, the union of their
occurrence sets has positive lower natural density.
\end{theorem}

\begin{proof}
We first state precisely the finite inequalities used in the argument.
For $\sigma,\tau\in\{-1,1\}$ define a sign-symmetric family of six
five-letter words by
\[
 F_{\sigma,\tau}=
 \left\{s:\ 12+(s_0s_1s_2s_3s_4)
       \bigl(5\sigma(s_0+s_4)+2\tau(s_1+s_3)+2s_2\bigr)=0\right\}.
\]
For $\sigma=-1$, representatives with initial sign $+$ are
\[
 F_{-,+}:\ +--++,\ +-+-+,\ ++--+;
 \qquad
 F_{-,-}:\ +++++,\ +--++,\ ++--+.
\]
The positive families have representatives
$+-+++,++-++,+++-+$ and $+-+++,+++-+,+---+$, respectively.

If $\eta_h<k_0=1/2000$, at least one of these families satisfies
\begin{equation}\label{eq:small-family}
 \mathbb P_h(F_{\sigma,\tau})\le6\eta_h.
\end{equation}
Indeed all sixteen opposite-endpoint words have mass greater than
$k_0$ by \eqref{eq:old-sixteen-floor}, whose proof at every fixed
common difference uses only the earlier correlation results.
If $\eta_h<k_0$, at least three of the eight remaining
opposite pairs are small.  Use the numerators
\eqref{eq:equal-endpoint-numerators} for the process $(X_{hj})_j$.
If $4|a_h|\le32\eta_h$, at least three numerators in each group
are $\ge1/3-16\eta_h>32\eta_h$, a contradiction.
Otherwise every small pair lies in the group with $a_hx=-|a_h|$.
Three small entries must include the repeated entry and one of the
two others, which gives one of the four displayed families.

The integer certificates supply, for either negative family,
\begin{align}
 a_{5h}-a_h&\ge L_\Delta-T_\Delta\mathbb P_h(F)/6,
 \label{eq:step-comparison}\\
 -a_h&\ge L_a-T_a\mathbb P_h(F)/6.
 \label{eq:step-negative}
\end{align}
Their exact coefficients are
\[
\begin{array}{c|cc}
 &F_{-,+}&F_{-,-}\\\hline
 L_\Delta&876965201/12000000000&1102289587/12000000000\\
 T_\Delta&1534424290237/600000000&21879529009333/6000000000\\
 L_a&864219901/2000000000&1313720921/3000000000\\
 T_a&1081358738797/800000000&7137984547037/2400000000.
\end{array}
\]
For the two positive families the certificates give
$0\ge L_+-T_+\mathbb P_h(F)/6$, with
\[
 (L_+,T_+)=
 \left(\frac{27982891}{4000000000},\frac{686068371347}{3000000000}\right),
 \quad
 \left(\frac{32040557}{12000000000},\frac{2814334371461}{12000000000}\right).
\]
Both ratios $L_+/T_+$ exceed $1/90000$.

Here is the common verification of these inequalities.  On $N$ sites
($N=17$ or $19$), use the variables
$x_{r,[w]}=\mathbb P(J=r\pmod6,(X_0,\ldots,X_{N-1})\in\{w,-w\})$.
The equalities are normalization, stationarity, vanishing conditional
pair correlations, and the exact divisions
\begin{equation}\label{eq:finite-division-law}
 \begin{aligned}
 &\mathbb P\bigl(J=er\pmod6,(X_0,X_e,\ldots,X_{(l-1)e})\in[v]\bigr)\\
 &\qquad=\frac1e\sum_{u\equiv r\ (6/e)}
 \mathbb P\bigl(J=u\pmod6,(X_0,\ldots,X_{l-1})\in[v]\bigr),
 \end{aligned}
\end{equation}
where $e=2,3$ and $l=1+\lfloor(N-1)/e\rfloor$.
Reflection may be imposed by symmetrizing the joint law of the signs
and the origin; the targets and the families $F$ are preserved.
In a column $(r,w)$, let $k(r,w)$ count the occurrences of $F$ at
common differences $e=1,2,3$ and starts $i$ such that $e\mid r+i$.
Its mean is
\[
 \sum_{r,w}k(r,w)x_{r,w}
   =\mathbb P_h(F)\sum_{e=1}^3\frac{N-4e}{e}.
\]
For integer multipliers $Y$, integer scale $S$, constraint matrix $A$
and target $c$, the verifier computes
$z(r,w)=6S c(r,w)-(6A_{r,w})^\mathsf{T}Y$.
Let $\bar z$ be the average with the reflected column,
$\delta=\min_{k=0}\bar z$, and
\[
 H=\max\left(0,\max_{k>0}\frac{\delta-\bar z}{6Sk}\right).
\]
The inequality $\bar z\ge\delta-6SHk$, integrated against $x$,
gives the stated bound $L-T\mathbb P_h(F)/6$, with
$L=(Y_{\rm mass}+\delta/6)/S$ and
$T=6H\sum_{e=1}^3(N-4e)/e$.
Every column, including those containing forbidden words, is tested.

These laws and calculations apply at a fixed $h$ coprime to six.
One uses the process $X_{hj}$ and recodes the finite origin as
$J'=h^{-1}J\pmod6$.  Under a shift by $h$, this origin advances by
one, and division by two or three gives
\eqref{eq:finite-division-law} for the recoded process.  Pair
orthogonality on each class follows from Tao's theorem on affine
forms, while the odd moments and reflection identities follow from
the structure theorem.  The elementary proof in
Lemma~\ref{lem:five-walsh} supplies $|a_h|\le1/2$ at each such fixed
common difference.  The new four-profile bound is not used in these
finite inequalities or their applicability.

Apply \eqref{eq:small-family} at $h=5d$.  If the family is positive,
the preceding ratios already give $\eta_{5d}>1/90000$.
For a negative family, exact division on origins divisible by five
gives
\[
 \mathbb P_d(F)\le5\mathbb P_{5d}(F)\le30\eta_{5d}.
\]
Adding \eqref{eq:step-comparison} at $d$ to
\eqref{eq:step-negative} at $5d$ yields
\[
 -a_d\ge L_\Delta+L_a-(5T_\Delta+T_a)\eta_{5d}.
\]
Consequently any upper bound $-a_d\le M$ gives, in this branch,
\begin{equation}\label{eq:step-five-parametric}
 \eta_{5d}\ge\frac{L_\Delta+L_a-M}{5T_\Delta+T_a}.
\end{equation}
For the two negative families, respectively,
\[
 L_\Delta+L_a=\frac{6062284607}{12000000000},\qquad
 L_\Delta+L_a=\frac{2119057757}{4000000000}.
\]
Both exceed $1/2$.  With the earlier bound $M=1/2$, the two
right-hand sides of \eqref{eq:step-five-parametric} are
\[
 \frac{62284607}{169662810105655},\qquad
 \frac{357173271}{254485212828515},
\]
both exceeding $1/2800000$.
The positive-family branch and the alternative $\eta_{5d}\ge k_0$
give stronger bounds.  This proves the displayed threshold without $B$.

Upper natural density follows from a logarithmic prefix extraction.
Any set of five prescribed words meets the twenty-eight words
provided by every limit law.  Its union therefore has mass at least
$1/2800000$ in every such law.  The terminal-window argument in
Proposition~\ref{prop:sixteen-words} proves the asserted positive
lower natural density of the union.  It does not select the same
twenty-eight words in all limit laws.
\end{proof}

\begin{corollary}[Improved threshold]
\label{cor:step-five-sharp}
With $B=196567331/402653184$, for every fixed positive integer $d$
coprime to six one has
\[
 \eta_{5d}\ge\frac1{891000}.
\]
\end{corollary}

\begin{proof}
The four-profile estimate of this paper gives $-a_d\le B$.
Taking $M=B$ in \eqref{eq:step-five-parametric} gives, for the two
negative families,
\[
 \frac{13377315644977}{11119021923084206080},\qquad
 \frac{32703139128881}{16677942907929559040},
\]
both greater than $1/891000$.  The positive-family bound $1/90000$
and the alternative $\eta_{5d}\ge1/2000$ are stronger as well.
\end{proof}

\paragraph{Files for the common-difference calculation.}
The six witnesses are the files beginning
\texttt{pas\_bornee\_17}, \texttt{pas\_bornee\_19}, and
\texttt{pas\_farkas\_positive\_bornee\_19} in the step-five
certificate directory.  The command
\texttt{python3 certifier\_pas\_fixe.py --stabilite}
checks the column inequalities and their penalties; explicit filenames
may be supplied to restrict the run to these six witnesses.

\section{The entropy cost of a quartic bias}
\label{sec:entropy-cost}

The entropy in this section belongs to the same extracted law as the
correlation.  It is a Shannon entropy rate in bits per symbol, not the
logarithm of the number of allowed finite words.
Let $F=X_0$ in the joint system with the profinite origin and let
$H=\mathbb E(F\mid Z_2)$, where $Z_2$ is the
Host--Kra factor of order two.
Write $h_{\mathrm{bit}}(\mu)$ for the entropy rate of the sign process.
The profinite extension has entropy zero and does not change this rate.

\begin{theorem}\label{thm:entropy-cost}
For the same logarithmic extraction and every fixed progression in
the four-profile transfer,
\[
 \frac{439}{250}|c_{a,q}|\le1-h_{\mathrm{bit}}(\mu),\qquad
 |c_{a,q}|\le\frac{131}{250}\int|H|^2\,d\mu.
\]
Thus $h_{\mathrm{bit}}(\mu)>311/750$ implies $|c_{a,q}|<1/3$.
No positive lower bound for the actual entropy rate is asserted here.
\end{theorem}

\paragraph{The scalar functions.}
Let
\[
 h_{\rm b}(p)=-p\log_2p-(1-p)\log_2(1-p),\qquad
 d(t)=1-h_{\rm b}((1+t)/2),\qquad D(v)=d(\sqrt v).
\]
The convergent positive-coefficient series
\begin{equation}\label{eq:deficit-series}
 D(v)=\frac1{\log2}\sum_{k\ge1}\frac{v^k}{2k(2k-1)}
 \quad(0\le v\le1)
\end{equation}
shows that $D$ is increasing, convex, and superadditive where the
sum of its arguments is at most one.

\paragraph{A horizontal fibre.}
For the four real centred horizontal profiles $f_i$, bounded by one,
put $P=\prod_i\|f_i\|_2$ and
$e=\frac14\sum_i\|f_i\|_2^2$.  Thus $P\le e^2$.
Let $\Lambda$ be the horizontal four-linear form, and let $\nu$ be
the average of the four distributions of $|f_i|$.
The homogeneous certificate gives $|\Lambda|\le KP$, where
$K=294643/500000$.  The absolute certificate gives
\[
 |\Lambda|+\frac{(1-\sqrt P)^2}{3}\le B.
\]
In addition, the intermediate maxima $G_j/s$ of the recurrence bound
the same left-hand side whenever the initial rank is at most $j$.
For $e\le b$, define the upper bound
\begin{equation}\label{eq:entropy-envelope}
 M(b)=\min\left\{
 Kb^2,\ B-\frac{(1-b)^2}{3},\
 \frac{G_{\lfloor Nb^2\rfloor}}s-\frac{(1-b)^2}{3}\right\},
\end{equation}
using the last entry only when that rank is in the computed prefix.
The rank convention includes profiles on a cell boundary.

We now explain how the certificate bounds entropy, including the
truncation needed between the low-energy and high-energy ranges.
For $0<r<1$, truncate a centred $f$ to $[-r,r]$ and restore its zero
mean by reducing the values of the sign in excess.  This gives a
centred $g$, $|g|\le r$, such that
\[
 \|f-g\|_1\le2\int(|f|-r)_+.
\]
Replace the four profiles successively and average over the twenty-four
orders.  If $j$ earlier profiles have been replaced, the other factors
give at most $r^j$ in the variation of the form.  Multilinearity yields
\begin{equation}\label{eq:centred-truncation}
 |\Lambda|\le Br^4+C_r\int(t-r)_+\,d\nu(t),\qquad
 C_r=2(1+r+r^2+r^3).
\end{equation}
Use the rational constants
\[
 r=\frac{1549}{1600},\quad L=\frac{249}{1600},\quad
 m=\frac{10239}{8000},\quad d_0=-\frac{325852}{10^6},
 \quad\beta=\frac{439}{250},\quad\alpha=\frac{131}{250}.
\]
The scalar verification proves
\begin{equation}\label{eq:scalar-tangent}
 d(t)\ge d_0+mt^2+LC_r(t-r)_+\qquad(0\le t\le1).
\end{equation}
On $[0,r]$ it uses a tangent to the convex function $D$ at
$(928504027/10^9)^2$.  On $[r,1]$, the function
$d(t)-mt^2$ is convex, and a tangent at $988501482/10^9$
supplies the second inequality.
All logarithms in these tests are bounded by the positive series for
$2\operatorname{artanh}(x)$ with an explicit remainder.

For $e\le0.875$, \eqref{eq:deficit-series} shows that
$D(e)/e^2$ decreases and that
$D(0.875)>\beta K(0.875)^2$.
For $e\ge0.925$, it gives $D(e)\ge D(0.925)>\beta B$.
Between these values, the verifier checks on every interval
$[a,b]$ of length $10^{-6}$ that
\begin{equation}\label{eq:entropy-mesh}
 d_0+ma-LBr^4\ge(\beta-L)M(b).
\end{equation}
Integrating \eqref{eq:scalar-tangent} and using
\eqref{eq:centred-truncation} gives
\[
 \int d\,d\nu\ge d_0+me+L(|\Lambda|-Br^4)
                   \ge\beta|\Lambda|.
\]
The same rational mesh, extended to $0.935$, verifies
$M(b)\le\alpha a$.
The inequality $K(0.875)<\alpha$ covers the range below it, and
$B<0.935\alpha$ covers the range above it.
We have proved on every horizontal fibre
\begin{equation}\label{eq:horizontal-entropy-energy}
 \beta|\Lambda|\le\int d\,d\nu,
 \qquad |\Lambda|\le\alpha e.
\end{equation}

\paragraph{The vertical contribution.}
Only an elementary bound is needed for the constants in the theorem.
On a connected central fibre, reality pairs the nonzero Fourier
coefficients at $\chi$ and $-\chi$.  If its variance is $v$, then
\[
 \sum_{\chi\ne0}|\widehat f(\chi)|^4\le\frac{v^2}{2}.
\]
Indeed the paired squared magnitudes have total $v$; concentrating
them in one pair maximizes their sum of squares.
Write $G_i$ for the four functions before vertical projection,
$f_i$ for their fibre means, and
$v_i(x)=\int |G_i|^2-|f_i(x)|^2$ for their fibre variances.
H\"older in the four coupled frequencies and Cauchy--Schwarz on the
pairwise independent base coordinates bound the vertical form by
\[
 \frac12\prod_i\left(\int v_i\right)^{1/2}\le\frac{a^2}{2},
 \qquad a=\frac14\sum_i\int v_i\in[0,1].
\]
Conditional Jensen and superadditivity of $D$ give, on each fibre,
$\int d(G_i)-d(f_i)\ge D(v_i)$.
Jensen once more therefore bounds the average of these four entropy
deficits from below by $D(a)$.
The first three terms of \eqref{eq:deficit-series} suffice:
\[
 \frac{D(a)}{a^2}\ge
 \frac{1/(2a)+1/12+a/30}{\log2}
 \ge\frac{37}{60\log2}>\frac{37}{42}>
 \frac{439}{500}=\frac\beta2.
\]
Here the middle expression decreases for $0<a\le1$, and
$\log2<7/10$.
Thus the entropy cost covers $\beta$ times the vertical form.
Also $a^2/2\le a/2<\alpha a$.
This argument does not need a separate absolute bound of one third
for the vertical part.

\subsection{The original law, its clock, and its structured projection}
\label{subsec:original-entropy-law}

For the entropy assertion we work with the original arithmetic law, not
with the auxiliary law of Lemma~\ref{lem:stationary-lift}.
The profinite coordinate and the division maps belong to the established
arithmetic Furstenberg framework of Tao \cite[Proposition~1]{tao_furstenberg}
and Sawin \cite[Definition~1.1]{sawin_models}.  We give the projection and
conditioning argument required here, including the joint independence
assertion for the sign and its structured projections.

Along the chosen logarithmic extraction, record both $(\lambda(n+j))_{j\in\mathbb Z}$ and
$n\in\widehat{\mathbb Z}$.  Denote the resulting system by
$(\Omega,\mu,T)$, its clock by $z$, and its sign at zero by $F$.
Thus $z\circ T=z+1$, $F\in\{-1,1\}$, and the clock has Haar law.
We take a common extraction whenever an additional countable collection
of correlations is needed.  Put
\[
                       H=\mathbb E_\mu(F\mid Z_2(T)).
\]

\begin{lemma}[Powers, restrictions, and factor maps]
\label{lem:hk-power-module}
For an invertible probability-preserving transformation, possibly
nonergodic, and integers $d\ge1$, $s\ge1$,
\[
                         Z_s(T^d)=Z_s(T).
\]
The conditional expectations onto these factors commute with restriction
to an invariant set of positive measure and with pullback by a factor map.
\end{lemma}

\begin{proof}
Write $\|\cdot\|_{k,T}$ for the Gowers--Host--Kra seminorm of order $k$.
The comparison of seminorms under powers
\cite[Lemma~2.1]{frantz_kuca_seminorms}, applied with all $k$ directions
equal to $T$, gives for $k\ge2$
\[
 \|f\|_{k,T}\le\|f\|_{k,T^d}
       \le d^{k/2^k}\|f\|_{k,T}.
\]
The two seminorms therefore have the same null space.  The characterization
$\mathbb E(f\mid Z_s(T))=0$ if and only if
$\|f\|_{s+1,T}=0$ proves the first assertion.  This argument does not
assert equality of $\mathcal I_T$ and $\mathcal I_{T^d}$.

The cube measures, and hence their null spaces, decompose over invariant
sets; this proves the restriction assertion.  If $\pi$ is a factor map,
the iterative-average formula for the seminorms gives
$\|f\circ\pi\|_k=\|f\|_k$.  Moreover the pullbacks of the cube dual
functions are the cube dual functions of the pullbacks.  Since the dual
functions generate $Z_s$, the pullback of $Z_s$ is contained in the
corresponding factor upstairs.  Decompose $f$ into its $Z_s$ projection
and a function of zero seminorm.  The two preceding observations show
that the pullback of this decomposition is precisely its orthogonal
decomposition upstairs.  This proves the factor-map assertion.
\end{proof}

\begin{lemma}[Division and independence of one site from the clock]
\label{lem:clock-independence}
The joint law of $(F,H)$ is independent of $z$ and invariant under
$(F,H)\mapsto(-F,-H)$.  The same assertion holds with any finite list of
the projections $\mathbb E(F\mid Z_s(T))$, $s\ge1$.
\end{lemma}

\begin{proof}
For $d\ge1$, let $Y_d=\{z\in d\widehat{\mathbb Z}\}$.  The normalized
restriction $\mu_d=d\mathbf1_{Y_d}\mu$ is $T^d$-invariant, and
\[
 \pi_d((x_j)_{j\in\mathbb Z},z)
           =((\lambda(d)x_{dj})_{j\in\mathbb Z},z/d)
\]
is a factor map from $(Y_d,\mu_d,T^d)$ to $(\Omega,\mu,T)$.
Indeed this follows on every arithmetic cylinder from complete
multiplicativity and the substitution $n=dm$.  Replacing the original
window by its dilation by $1/d$ changes a bounded harmonic sum by
$O_d(1)$ before normalization.  The normalized difference thus tends
to zero.  The finitely many nonpositive arguments of any fixed cylinder
also have negligible normalized weight.

Since $F\circ\pi_d=\lambda(d)F$ on $Y_d$,
Lemma~\ref{lem:hk-power-module} gives
\begin{equation}\label{eq:structured-division}
                     H\circ\pi_d=\lambda(d)H\quad\text{on }Y_d.
\end{equation}
It gives the same identity for every higher structured projection.

Here is a direct argument which turns these division identities into
independence.  Let $\varphi$ be a bounded function of the listed one-site
variables, of parity $\sigma\in\{1,-1\}$ under simultaneous sign
reversal, and set
$M(z)=\mathbb E(\varphi\mid z)$.
Disintegration of \eqref{eq:structured-division} implies, for every prime
$p$,
\[
                         M(pu)=\sigma M(u)
\]
for Haar-almost every $u$.  For a real function $g$ modulo an integer $W$,
the functions
\[
       e_p(z)=\frac{p\mathbf1_{p\mid z}-1}{\sqrt{p-1}}
                  \qquad(p\nmid W)
\]
form an orthonormal family.  Bessel's inequality applied to $Mg$ gives
\[
 \sum_{p\nmid W}\frac{
 \left|\sigma\int M(u)g(pu)\,du-\int M(u)g(u)\,du\right|^2}{p-1}
 <\infty.
\]
For each invertible residue class of $p$ modulo $W$, the numerator is
constant.  The divergence of the sum of reciprocals of primes in that
class forces this numerator to vanish.

If $\sigma=-1$, the class $p\equiv1\pmod W$ gives $\int Mg=0$ for
every periodic $g$, hence $M=0$.  If $\sigma=1$, the conditional
expectation of $M$ modulo $W$ is invariant under multiplication by every
unit modulo $W$.  It depends only on $\gcd(z,W)$.  The division identity
for a general $d$, applied to this even $\varphi$, also gives
\[
                 \int_{d\mid z}M(z)\,dz=\frac1d\int M(z)\,dz.
\]
For all $d\mid W$ these equations determine, by inversion on the divisor
lattice, the integral on each class of a fixed greatest common divisor.
They are the Haar masses multiplied by $\int M$.  The conditional
expectation modulo $W$ is therefore constant.  Letting $W$ run through
the factorials proves $M=\int M$.  Decomposing a general $\varphi$ into
its even and odd parts proves both assertions of the lemma.
\end{proof}

\begin{lemma}[Centring on all finite cyclic components]
\label{lem:original-component-centering}
For every $d\ge1$,
\[
       \mathbb E(F\mid\mathcal I_{T^d})
        =\mathbb E(H\mid\mathcal I_{T^d})=0.
\]
Consequently every finite nilsystem approximation of $H$ is centred on
each of its connected components, as are its fixed translates on the
corresponding components.
\end{lemma}

\begin{proof}
The logarithmic two-point theorem gives
$\int F\,(F\circ T^{dj})\,d\mu=0$ for every nonzero $j$.
Thus
\[
       \left\|\frac1N\sum_{j=1}^NF\circ T^{dj}\right\|_2^2=\frac1N.
\]
The mean ergodic theorem proves the first equality.  By
Lemma~\ref{lem:hk-power-module},
$\mathcal I_{T^d}\subset Z_1(T^d)=Z_1(T)\subset Z_2(T)$;
the tower property proves the second.  These equalities hold on almost
every ergodic component, simultaneously for the countably many $d$.
In an ergodic nilsystem with $q$ connected components, each component
is invariant under $T^q$.  Its preimage in the original system therefore
has zero integral of $F$, and hence of every relevant conditional
expectation of $F$.  Translation permutes the components and preserves
this centring.
\end{proof}

\begin{lemma}[Characteristic-factor transfer inside the original law]
\label{lem:original-factor-transfer}
Let $c_{Q,r}$ be the extracted logarithmic correlation of $C(n)$ on
$n\equiv r\pmod Q$, with $0\le r<Q$. Set $b=3Q$ and $s=3r$.  For every $\varepsilon>0$
there is a positive multiple $W$ of $b$ such that
\[
 \left|c_{Q,r}-A_W(H)\right|\le\varepsilon,
\]
where
\[
 A_W(H)=\lim_{M\to\infty}\frac1M\sum_{m=1}^M
 b\int_{z\equiv s\ (b)}\prod_{i=0}^3H\circ T^{i(1+Wm)}\,d\mu.
\]
\end{lemma}

\begin{proof}
The identity $C(n)=\prod_{i=0}^3\lambda(3n+i)$ gives
\[
 f(D)=\lim_j\mathbb E_{n\in I_j}^{\log}
           \prod_{i=0}^3\lambda(bn+D(s+i)),\qquad f(1)=c_{Q,r}.
\]
The affine-coefficient theorem of Tao--Ter\"av\"ainen
\cite[Theorem A.1(i)]{tt_structure} makes $f$ a uniform limit of
periodic functions.  Choose a common approximate period $W$, enlarged
to a multiple of $b$, so that $|f(1+Wm)-f(1)|\le\varepsilon$ for all
$m\ge1$.  A fixed change of the summation variable gives
\[
 f(1+Wm)=b\int_{z\equiv s\ (b)}
                   \prod_{i=0}^3F\circ T^{i(1+Wm)}\,d\mu.
\]
The four-term characteristic-factor theorem applies to these Ces\`aro
averages for $T^W$.  Its factor is $Z_2(T^W)=Z_2(T)$ by
Lemma~\ref{lem:hk-power-module}.  The clock mask belongs to $Z_1$ and
is $T^W$-invariant.  It therefore does not obstruct replacement of the
three moving functions by their $Z_2$ projections.  To replace the
zeroth function too, write the resulting error with the mask times
$F-H$ and translate the whole integral by $T^{-Wm}$.  That function
then occupies the moving position $-m$, orthogonal to $Z_2(T^W)$;
the same characteristic-factor theorem eliminates the error.  Fixed
translations $T^i$ are absorbed in the four observables.  Ces\`aro
averaging now proves the assertion.
\end{proof}

\begin{proposition}[Transfer of the fibre costs]
\label{prop:original-entropy-transfer}
Suppose the horizontal and vertical estimates proved above give, for
four real centred functions $G_i$ on any totally ergodic two-step
nilsystem, with horizontal projections $g_i$,
\begin{align*}
 \beta|b_h|&\le\frac14\sum_i\int d(g_i),&
 \beta|b_v|&\le\frac14\sum_i\int\bigl(d(G_i)-d(g_i)\bigr),\\
 |b_h|&\le\frac\alpha4\sum_i\int g_i^2,&
 |b_v|&\le\frac18\sum_i\int(G_i^2-g_i^2),
\end{align*}
where $d(t)=1-h_{\rm b}((1+t)/2)$ and $\alpha\ge1/2$.
Then, in the original logarithmic law,
\[
 \beta|c_{Q,r}|\le\int d(H)\,d\mu,
       \qquad |c_{Q,r}|\le\alpha\int H^2\,d\mu.
\]
\end{proposition}

\begin{proof}
Adding the two costs and using the triangle inequality gives on every
such connected nilsystem
\begin{equation}\label{eq:nil-total-cost}
 \beta|b_h+b_v|\le\frac14\sum_i\int d(G_i),
 \qquad |b_h+b_v|\le\frac\alpha4\sum_i\int G_i^2.
\end{equation}
We explain carefully why these estimates also bound $A_W(H)$.

First decompose the original system into ergodic components.  On each
component approximate $H$ in $L^1$ by its conditional expectation on a
finite two-step nilsystem factor.  Include the finite clock modulo $b$
in this factor; adjoining a finite cyclic rotation preserves the class
of nilsystem factors.  Denote the approximating observable by $G$.
All errors in a product of four bounded functions are at most the sum
of the four $L^1$ errors, so it is enough to prove an estimate uniform
over these finite factors and then pass to the inverse limit.

Suppose the finite factor has $q$ connected components.  Its translation
cycles them, and its $q$th power is totally ergodic on each component.
Split the Ces\`aro variable $m$ into its classes $u$ modulo $q$ and write
\[
          1+Wm=j_0+Wq\ell,\qquad j_0=1+Wu.
\]
On a chosen connected component take the four functions
$G_i=G\circ T^{ij_0}$ and the transformation $T^{qW}$.
They are centred by Lemma~\ref{lem:original-component-centering}, so
\eqref{eq:nil-total-cost} applies.  This decomposition is performed
separately on every finite factor; it does not require a single $W$
to be divisible by all of their component counts.

Average the bounds over the initial components and over $u$.
Because $W$ is divisible by $b$, translation by $ij_0$ sends the clock
class $s$ to $s+i$.  For the given ergodic component $\omega$ the result is
\[
 \beta|A_W(G;\mu_\omega)|
     \le\frac b4\sum_{i=0}^3
          \int_{z\equiv s+i\ (b)}d(G)\,d\mu_\omega,
\]
and the analogous bound with $\beta,d$ replaced by $1,\alpha t^2$.
Conditional Jensen, using the inclusion of the finite clock in the
factor, bounds this right-hand side by the same expression with $H$.
Pass to the inverse limit on the ergodic component, then integrate
over $\omega$.  The uniform boundedness permits dominated convergence.
Lemma~\ref{lem:clock-independence} finally gives
\[
 \beta|A_W(H)|\le\int d(H)\,d\mu,
          \qquad |A_W(H)|\le\alpha\int H^2\,d\mu.
\]
Use Lemma~\ref{lem:original-factor-transfer} and let $\varepsilon$
tend to zero.
\end{proof}

The factor $Z_2$ has entropy zero, by its inverse-limit nilsystem
description on the ergodic components and the entropy decomposition
formula.  It contains the clock.  The sign partition together with
the clock generates the original system, so entropy addition and the
one-symbol conditional-entropy bound give
\[
 h_{\mathrm{bit}}(\mu)\le\int h_{\rm b}((1+H)/2)\,d\mu
                       =1-\int d(H)\,d\mu.
\]
Adjoining the zero-entropy clock does not change the entropy rate of
the sign process.  Taking $\beta=439/250$ and $\alpha=131/250$ in
Proposition~\ref{prop:original-entropy-transfer} therefore proves the
two entropy and energy assertions for the original arithmetic law.

The numerical threshold in Theorem~\ref{thm:entropy-cost} follows from
$1-(439/250)/3=311/750$.

\paragraph{Reproduction of the scalar inequalities.}
The script \texttt{certifier\_constantes.py} checks the tangents,
series remainders and all $60000$ closed intervals in exact rational
arithmetic.  It accepts either archived rank profile, of size $1536$
or $3072$; both yield the same two coefficients.  The minimum
truncation margin in the latter check is greater than
$38942/10^8$.
This scalar check presupposes the recurrence bounds for its input
profile; regeneration of that profile is part of the geometric
certificate, as specified in the reproducibility appendix.

\section{Ordinary averages}
\label{sec:ordinary}

The harmonic bound $B$ transfers to ordinary prefixes outside an exceptional
set. For the special quartic $C$ a separate dyadic argument gives a bound
strictly below $2/3$ on all prefixes. We give both arguments.

\subsection{The bound $B$ at almost all scales}

An exceptional set $E\subset\mathbb N$ has logarithmic density zero if
$\sum_{n\le X,\,n\in E}n^{-1}=o(\log X)$.

\begin{lemma}[A transfer under fixed-ratio isotopy]\label{lem:abel-isotopy}
Let $a\colon\mathbb N\to\mathbb C$ satisfy $|a(n)|\le1$, and put
\[
 A(x)=\frac1x\sum_{n\le x}a(n)\qquad(x\ge1).
\]
Suppose that $E\subset\mathbb N$ and that, for every fixed
$r\in\mathbb Q_{>0}$,
\begin{equation}\label{eq:ratio-isotopy}
 A(N/r)-A(N)\longrightarrow0
 \quad\text{as }N\to\infty,\ N\notin E.
\end{equation}
Suppose also that $B\ge0$ and that every sequence of windows
$1\le U_j<V_j$ with $\log(V_j/U_j)\to\infty$ satisfies
\begin{equation}\label{eq:all-windows-bound}
 \limsup_{j\to\infty}\left|
 \frac{\sum_{U_j<n\le V_j}a(n)/n}
 {\sum_{U_j<n\le V_j}1/n}\right|\le B.
\end{equation}
Then
\[
 \limsup_{N\to\infty,\,N\notin E}|A(N)|\le B.
\]
In particular, if $E$ has logarithmic density zero, the same bound holds at
almost all ordinary scales in that precise sense.
\end{lemma}

\begin{proof}
For $1\le u\le v$, boundedness of $a$ gives
\[
 |A(v)-A(u)|\le 2\frac{v-u}{v}+\frac1v
 \le 2\log(v/u)+\frac1v.
\]
Consequently, for every fixed $R>1$, a finite rational net in $[1,R]$
and \eqref{eq:ratio-isotopy} imply
\begin{equation}\label{eq:compact-ratio-isotopy}
 \sup_{1\le r\le R}|A(N/r)-A(N)|\longrightarrow0
 \quad(N\to\infty,\ N\notin E).
\end{equation}
Indeed, the displayed bound makes these functions equicontinuous in
$\log r$, up to an error $O_R(N^{-1})$, and the isotopy holds at every
point of the finite net.

If the conclusion fails, choose $\varepsilon>0$ and an increasing
sequence $N_j\notin E$ with $|A(N_j)|\ge B+\varepsilon$.
By \eqref{eq:compact-ratio-isotopy} and a diagonal choice, there are
$R_j\to\infty$, with $R_j\le\sqrt{N_j}$, for which
\[
 \delta_j:=\sup_{1\le r\le R_j}|A(N_j/r)-A(N_j)|\longrightarrow0.
\]
Set $U_j=N_j/R_j$ and $V_j=N_j$.  Partial summation gives the exact identity
\[
 \sum_{U_j<n\le V_j}\frac{a(n)}n
 =A(V_j)-A(U_j)+\int_{U_j}^{V_j}\frac{A(t)}t\,dt.
\]
The integral is $A(N_j)\log R_j+O(\delta_j\log R_j)$; the boundary term
is bounded by $2$.  Since
\[
 \sum_{U_j<n\le V_j}\frac1n=\log R_j+O(U_j^{-1}),
\]
the normalized harmonic average on this window equals
$A(N_j)+o(1)$.  This contradicts \eqref{eq:all-windows-bound}.
\end{proof}

\begin{proposition}[Isotopy for even affine Liouville products]
\label{prop:affine-isotopy}
Fix an even positive integer $k$, positive integers $a_1,\ldots,a_k$,
and integers $b_1,\ldots,b_k$.  Extend the finitely many terms for which
an argument is nonpositive arbitrarily, and let
\[
 a(n)=\prod_{i=1}^k\lambda(a_i n+b_i),\qquad
 A(x)=\frac1x\sum_{n\le x}a(n).
\]
There is a set $E\subset\mathbb N$ of logarithmic density zero such that
\eqref{eq:ratio-isotopy} holds for every fixed $r\in\mathbb Q_{>0}$.
The forms, and hence the exceptional set, are fixed before taking the limit.
\end{proposition}

\begin{proof}
Put
\[
 L=\operatorname{lcm}(a_1,\ldots,a_k),\qquad
 c_i=L/a_i,\qquad H_i=c_i b_i,\qquad
 \kappa=\prod_{i=1}^k\lambda(c_i).
\]
Complete multiplicativity gives
\[
 a(n)=\kappa\prod_{i=1}^k\lambda(Ln+H_i)
\]
apart from the irrelevant initial terms.  For each Dirichlet character
$\chi$ modulo $L$, define
\[
 A_\chi(y)=\frac1y\sum_{m\le y}
       \chi(m+1)\prod_{i=1}^k\lambda(m+H_i).
\]
Character orthogonality gives, including nonunits,
\[
 \mathbf1_{L\mid m}=\frac1{\varphi(L)}\sum_{\chi\bmod L}\chi(m+1).
\]
Thus for real $x\to\infty$,
\begin{equation}\label{eq:affine-character-decomposition}
 A(x)=\frac{\kappa L}{\varphi(L)}
      \sum_{\chi\bmod L}A_\chi(Lx)+O_{\boldsymbol a,\boldsymbol b}(x^{-1}).
\end{equation}
The $k+1$ multiplicative functions in $A_\chi$ are $k$ copies of
$\lambda$ and one copy of $\chi$; their product is exactly $\chi$ because
$k$ is even.  Tao--Ter\"av\"ainen's archimedean isotopy theorem
\cite[Theorem~1.19(i)]{tt_scales} therefore applies with
twist parameter $t=0$.  For every such $\chi$, it supplies a set
$E_\chi\subset\mathbb N$ of logarithmic density zero such that
\[
 A_\chi(M/r)-A_\chi(M)\longrightarrow0
 \quad(M\to\infty,\ M\notin E_\chi)
\]
for every fixed positive rational $r$.  That theorem permits coincident
shifts, so the extra shift $1$ causes no restriction.

Let $E=\{N\in\mathbb N:LN\in\bigcup_\chi E_\chi\}$.
This set has logarithmic density zero, since for each $\chi$
\[
 \sum_{\substack{N\le X\\LN\in E_\chi}}\frac1N
 \le L\sum_{\substack{M\le LX\\M\in E_\chi}}\frac1M=o(\log X).
\]
The finite decomposition \eqref{eq:affine-character-decomposition} now proves
\eqref{eq:ratio-isotopy}.
\end{proof}

\begin{corollary}[Ordinary averages on each fixed progression]
\label{cor:ordinary-progression}
Fix $q\ge1$ and $a\in\mathbb Z$.  Set
\[
 C(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2).
\]
With $B$ as in Theorem~\ref{thm:main}, there is an exceptional set $E_{a,q}\subset\mathbb N$
of logarithmic density zero such that
\[
 \limsup_{N\to\infty,\,N\notin E_{a,q}}
 \left|\frac1N\sum_{n\le N}C(qn+a)\right|\le B.
\]
The same conclusion holds for a fixed even affine Liouville product in
place of $C$, provided its harmonic averages on all such windows satisfy
the analogous bound $B$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:affine-isotopy} to the four forms
$qn+a$, $qn+a+1$, $3qn+3a+1$, and $3qn+3a+2$, and then apply
Lemma~\ref{lem:abel-isotopy}. The harmonic hypothesis is supplied by
Theorem~\ref{thm:main}, with the change of normalization described below.
\end{proof}

\begin{remark}[Conditional progression normalization]
If the harmonic input is stated as a conditional average over
$m\equiv a\pmod q$, the substitution $m=qn+a$ gives the hypothesis of
Corollary~\ref{cor:ordinary-progression}.  For fixed $a,q$, replacing
$(qn+a)^{-1}$ by $(qn)^{-1}$ changes the relevant weighted sums by
$O_{a,q}(1)$, and the same is true of the denominators and fixed endpoint
adjustments.  Division by the diverging harmonic mass makes these errors
vanish.  The ordinary conclusion is equivalently expressible using the
number of terms of that progression up to a physical cutoff; the change
of scale is fixed and affine and preserves logarithmic density-zero
exceptional sets. The parameters are fixed throughout. This argument gives
no bound of this strength on the exceptional scales.
\end{remark}

\subsection{A strict saving below two thirds on all prefixes}

\begin{theorem}\label{thm:all-prefixes}
There is a constant $\kappa>0$ such that the quartic $C$ in \eqref{eq:def-C}
satisfies
\[
 \limsup_{X\to\infty}\left|\frac1X\sum_{n\le X}C(n)\right|
 \le \frac23-\kappa .
\]
The sum runs over all positive integers $n\le X$. The argument gives no
numerical value for $\kappa$.
\end{theorem}

\begin{proof}
Write $S(X)=\sum_{n\le X}C(n)$ and $R(n)=\lambda(6n+1)\lambda(6n+5)$.
The ordinary two-point theorem \cite[Theorem~1.1]{openai_two_point},
applied to the two fixed forms of determinant $24$, gives
\begin{equation}\label{eq:ordinary-binary-input}
 \sum_{n\le x}R(n)=O\bigl(x(\log x)^{-\eta}\bigr)\qquad(x\ge3)
\end{equation}
for some $\eta>0$. Fix a sign $s$. Let $H_s(n)$ indicate that the majority
of $C(n),C(2n),C(2n+1)$ equals $-s$. Take $J_X=(X/4,X/2]$ as the set
of parents. Their children $2n,2n+1$ cover $(X/2,X]$ up to $O(1)$ endpoints.
With $|J_X|$ denoting its integer count, the cocycle \eqref{eq:dyadic-cocycle}
and the majority identity \eqref{eq:majority} give
\begin{equation}\label{eq:quarter-shell}
 s\{S(X)-S(X/4)\}
 =2|J_X|+s\sum_{n\in J_X}R(n)-4\sum_{n\in J_X}H_s(n)+O(1).
\end{equation}
If $L_s=\limsup_{X\to\infty}sS(X)/X$, division by $X$ yields
$L_s\le \tfrac12+\tfrac14 L_s$, hence $L_s\le 2/3$.
In fact, summing \eqref{eq:quarter-shell} at the scales $X/4^k$ gives
$|S(X)|/X\le 2/3+O((\log X)^{-\eta})$. Above $\sqrt X$ the errors from
\eqref{eq:ordinary-binary-input} sum geometrically, and the total length
of the smaller shells is $O(\sqrt X)$.

Suppose $sS(X_j)/X_j\to2/3$. Equality in the limiting upper estimate
in \eqref{eq:quarter-shell} forces both
\[
 \frac{sS(X_j/4)}{X_j/4}\longrightarrow\frac23,\qquad
 \sum_{n\in J_{X_j}}H_s(n)=o(X_j).
\]
Induction gives the same two conclusions with $X_j$ replaced by $X_j/4^k$
for every fixed $k$. Fix such a $k$, put $x=X_j/4^k$, and let $U,V$ be the
normalized harmonic means of $sC$ on $(x/4,x/2]$ and $(x/2,x]$ respectively.
Each interval has harmonic mass $\log 2+o(1)$. Summing the pointwise majority
identity on the first interval with weight $1/n$ gives
\[
 U+2V=2+o(1).
\]
Indeed the weighted defects have mass $o(1)$ since $1/n\le4/x$ there.
The residual term is $o(1)$ by partial summation in
\eqref{eq:ordinary-binary-input}. For each pair of children the parent
weight differs from twice the corresponding child weight by $O(n^{-2})$,
and the endpoint discrepancies have weight $O(x^{-1})$.
Since $V\le1$, the harmonic mean over the two intervals combined is
at least $1/2-o(1)$.

For each fixed positive integer $K$, sum this conclusion over
$k=0,\ldots,K-1$ to obtain the same lower bound on $(X_j/4^K,X_j]$ as
$j\to\infty$. Choose $j=j(K)$ so far along the sequence that the mean is
at least $1/2-1/K$ and $X_j/4^K\ge K$. These windows have harmonic mass
tending to infinity, whereas Theorem~\ref{thm:main} bounds the limiting
upper mean of $sC$ by $B<1/2$. This contradiction excludes $L_s=2/3$
for each of the two signs. Taking $\kappa=2/3-\max(L_+,L_-)$, where
$L_{\pm}=L_{\pm1}$, proves the claim.
\end{proof}

\begin{proposition}[Four equally spaced signs on every prefix]\label{prop:ordinary-free-origin}
Let $Y_h(m)=\prod_{i=0}^3\lambda(m+ih)$ for fixed $h\ge1$. For
$q\ge1$ dividing $h$ and every fixed residue $a\bmod q$,
\[
 \limsup_{X\to\infty}
 \left|\frac{\sum_{1\le m\le X,\,m\equiv a\ (q)}Y_h(m)}
                  {\#\{1\le m\le X:m\equiv a\pmod q\}}\right|
 \le\frac12 .
\]
In particular this holds for unrestricted origins ($q=1$).
\end{proposition}

\begin{proof}
The identity $Y_h(m)Y_h(m+h)=\lambda(m)\lambda(m+4h)$ leaves a binary
product. Its ordinary mean on the class tends to zero by
\cite[Theorem~1.1]{openai_two_point} after writing $m=qn+a$.
Translation by $h$ preserves the class and changes only $O_h(1)$ terms
at the endpoints. Thus twice the absolute mean of $Y_h$ is at most
the mean of $|Y_h(m)+Y_h(m+h)|$, up to $o(1)$. For signs $u,v$ one has
$|u+v|=1+uv$, which gives the bound. The quartic $C(n)=Y_1(3n)$
samples a class that translation by $1$ does not preserve.
\end{proof}

\section{Cancellation in additive parallelograms of the M\"obius pair}
\label{sec:mobius-energy}

Put
\[
 A(n)=\lambda(n)\lambda(n+1),\qquad
 F(n)=\mu(n)\mu(n+1),\qquad P(n)=|F(n)|.
\]
Thus $F=AP$.  For a real sequence $f$ with $|f|\le1$, define
\begin{equation}\label{eq:mobius-block-energy}
 \mathcal E_{H,I}(f)
 =\frac1{H^3}
  \sum_{\substack{1\le j_1,j_2,j_3,j_4\le H\\j_1+j_2=j_3+j_4}}
  \mathbb E^{\log}_{x\in I}\prod_{i=1}^4 f(x+j_i).
\end{equation}
The quadruples are ordered.  The logarithmic window limit below always
precedes the limit in the block length.

\begin{theorem}\label{thm:mobius-energy}
Let
\[
 D_0=\frac23\prod_{p\ \mathrm{prime}}
       \left(1-\frac8{p^2}+\frac{24}{p^4}-\frac{26}{p^6}\right)>0.
\]
Then
\begin{align}
 \lim_{H\to\infty}\lim_{\log(V/U)\to\infty}
       \mathcal E_{H,(U,V]}(P)&=D_0,
       \label{eq:mobius-positive-energy}\\
 \limsup_{H\to\infty}\limsup_{\log(V/U)\to\infty}
       \mathcal E_{H,(U,V]}(F)&\le\frac59 D_0.
       \label{eq:mobius-signed-energy}
\end{align}
Consequently the lower limiting proportion of negative products, among
the quadruples in \eqref{eq:mobius-block-energy} with nonzero product,
is at least $2/9$.  The same statement holds after excluding repeated
indices.
\end{theorem}

The argument uses the following fixed-side estimate, proved in
Appendix~\ref{app:fixed-side}.  For each extracted logarithmic law and
each fixed residue class of the origin,
\begin{equation}\label{eq:mobius-fixed-side-import}
 \limsup_{k\to\infty}
 \left|\mathbb E\bigl(A(0)A(k)\mid z\equiv b\pmod Q\bigr)\right|
 \le\frac13.
\end{equation}
The threshold may depend on the law, $Q$, and $b$.  Uniformity in these
parameters is not needed.

\subsection{A conditional second moment on the profinite factor}

The profinite model of the squarefree mask and its Euler-product
correlations are classical.  We use the framework of Cellarosi--Sinai
\cite[Main Theorem and Section~3, equation~(15)]{cellarosi_sinai}, where
the correlation formula is attributed to Mirsky, and spell out its
specialization to the adjacent-pair mask.  The fixed-side estimate and the
factor $5/9$ require the separate analytic argument below.

Record the translates of $\lambda,A,F,P$ in a joint compact shift space,
and adjoin their profinite coordinate $z\in\widehat{\mathbb Z}$, with the
shift acting by $z\mapsto z+1$.
Every logarithmic limit gives this coordinate Haar measure.  Moreover,
\begin{equation}\label{eq:mobius-clock-mask}
 P(z)=\prod_p\mathbf1_{z\not\equiv0,-1\pmod{p^2}},\qquad F=AP(z)
\end{equation}
almost surely.  To justify this identity, truncate the product at $p\le R$.
Counting multiples of $p^2$ up to $X$ gives a tail bound
$2X\sum_{p>R}p^{-2}+O(\sqrt X)$; partial summation therefore bounds the
limiting logarithmic error by $2\sum_{p>R}p^{-2}$.  In particular,
\eqref{eq:mobius-clock-mask} also survives weak limits of logarithmic laws.

Let $\nu=\int\nu_t\,dt$ be the ergodic decomposition of such a stationary
law.  Each $\nu_t$ projects to Haar measure on $\widehat{\mathbb Z}$,
because translation by $1$ on this group is uniquely ergodic.  Set
\[
 m_t(z)=\mathbb E_{\nu_t}(A\mid z),\qquad
 m_{t,Q}(b)=\mathbb E_{\nu_t}(A\mid z\equiv b\pmod Q).
\]
On the class $b\pmod Q$, translation by $Q$ preserves the conditional
measure.  Jensen's inequality, followed by integration in $t$, gives
\[
 \int|m_{t,Q}(b)|^2\,dt
 \le \frac1{J^2}\sum_{i,j=1}^J
   \mathbb E_\nu\bigl(A(iQ)A(jQ)\mid z\equiv b\pmod Q\bigr).
\]
By \eqref{eq:mobius-fixed-side-import}, the terms with $|i-j|$ sufficiently
large are at most $1/3+\varepsilon$.  The remaining terms contribute
$O_{\varepsilon,Q,b,\nu}(J^{-1})$.  First let $J\to\infty$, then let
$\varepsilon\downarrow0$.  Finally take $Q$ through the factorials.
Martingale convergence in $L^2(dt\,dz)$, followed by a subsequence in
$L^1(dz)$ for the squared norms, yields
\begin{equation}\label{eq:mobius-conditional-variance}
                  \int |m_t(z)|^2\,dt\le\frac13
       \quad\text{for Haar-almost every }z.
\end{equation}

\subsection{Fourth moments on connected fibres}

For a compact abelian group $K$ and a real bounded function $v$, write
\[
 \mathcal S_K(v)=\sum_{\chi\in\widehat K}|\widehat v(\chi)|^4
  =\int_{K^3}v(x_1)v(x_2)v(x_3)v(x_1+x_2-x_3)\,dx_1dx_2dx_3.
\]
Adding the zero-frequency term to Lemma~\ref{lem:fourth-fourier} shows
that, on a connected group and for $m=\int v$, $|v|\le1$,
\begin{equation}\label{eq:mobius-fibre-moment}
 \mathcal S_K(v)
 \le\frac{1-6m^2+8|m|^3}{3}
 \le\frac{1+2m^2}{3}.
\end{equation}
For the trivial group the same inequalities follow directly from
$\mathcal S_K(v)=m^4$.

The Kronecker factor $K_t$ of an ergodic component $\nu_t$ is a compact
abelian group rotation and maps onto $\widehat{\mathbb Z}$.  Its kernel
$N_t$ is connected.  Indeed, its character group is
$\Gamma_t/(\mathbb Q/\mathbb Z)$, where
$\Gamma_t\subset\mathbb R/\mathbb Z$ is the eigenvalue group, and this
quotient is torsion-free.  Put $a_t=\mathbb E_{\nu_t}(A\mid K_t)$.
On the fibre above $z$, this is a real function bounded by $1$ with mean
$m_t(z)$.

Fix $z_1,z_2,z_3$ and put $z_4=z_1+z_2-z_3$.  The parallelogram integral
over the corresponding four fibres is, after choosing representatives,
an integral on $N_t^3$, possibly with a translation in its last factor.
Fourier expansion and H\"older bound its absolute value by
\[
 \prod_{i=1}^4 \mathcal S_{N_t}(a_t|_{z_i})^{1/4}
 \le \prod_{i=1}^4
       \left(\frac{1+2m_t(z_i)^2}{3}\right)^{1/4}.
\]
H\"older in $t$ and \eqref{eq:mobius-conditional-variance} bound the
integral of this expression by $5/9$, for almost every triple
$(z_1,z_2,z_3)$.  Multiplication by the nonnegative weight
$\prod_iP(z_i)$ and integration give
\begin{equation}\label{eq:mobius-spectral-comparison}
 \int\mathcal S_{K_t}\bigl(\mathbb E_{\nu_t}(F\mid K_t)\bigr)\,dt
 \le\frac59\mathcal S_{\widehat{\mathbb Z}}(P).
\end{equation}
Only the positivity of the profinite weight was used in this step.

\subsection{A uniform comparison for block energies}

For a stationary law $\eta$, let $\mathcal E_H(\eta;f)$ denote the
expression in \eqref{eq:mobius-block-energy} with expectation under
$\eta$.  Write
$\mathcal A_Lv=L^{-1}\sum_{j=1}^L v\circ T^j$ and
$g_h=f(f\circ T^h)$.  Stationarity gives the exact identity
\[
 \mathcal E_H(\eta;f)
 =H^{-3}\sum_{|h|<H}(H-|h|)^2
                  \|\mathcal A_{H-|h|}g_h\|_{L^2(\eta)}^2.
\]
For $\|v\|_2\le1$, comparison of $\mathcal A_Lv$ with
$\mathcal A_L\mathcal A_Kv$ gives
$\|\mathcal A_Lv\|_2^2\le\|\mathcal A_Kv\|_2^2+O(K/L)$.
Use this inequality once, interchange the two differences in the
parallelogram, and then use it again.  The elementary identity
\[
 (H-s)_+^2=2\sum_{R=1}^{H-1}(R-s)_++(H-s)_+
 \qquad(s\in\mathbb Z_{\ge0})
\]
shows that, after the first comparison, the coefficient of
$(K-|k|)/K^2$ is
\[
 \frac2{H^3}\sum_{R=1}^{H-1}R^2\|\mathcal A_Rg_k\|_2^2
       +\frac1H\|\mathcal A_Hg_k\|_2^2.
\]
The weights in this expression sum to $a_H=(2+H^{-2})/3$.
The second comparison costs $O(M/H)$.  Thus, uniformly in the
stationary law,
\begin{equation}\label{eq:mobius-two-cutoffs}
 \mathcal E_H(\eta;f)
 \le a_H\sum_{|k|<K}\frac{K-|k|}{K^2}
           \|\mathcal A_M g_k\|_{L^2(\eta)}^2
       +O\left(\frac{K+M}{H}\right),
 \qquad a_H=\frac{2+H^{-2}}3.
\end{equation}

For each $H$, choose a logarithmic law $\nu_H$ realizing the inner upper
limit in \eqref{eq:mobius-signed-energy}; an arbitrarily small error would
also suffice.  Along a subsequence realizing the outer upper limit, let
$\nu_H$ converge weakly to $\nu$.  A diagonal selection of windows shows
that $\nu$ is again a logarithmic law.  Keep $K,M$ fixed in
\eqref{eq:mobius-two-cutoffs} and pass to this limit.  The mean ergodic
theorem then allows $M\to\infty$.  Finally the Fej\'er average in $k$
and the spectral theorem give
\begin{equation}\label{eq:mobius-uniform-block-comparison}
 \limsup_{H\to\infty}\mathcal E_H(\nu_H;F)
 \le\frac23\int
       \mathcal S_{K_t}\bigl(\mathbb E_{\nu_t}(F\mid K_t)\bigr)\,dt.
\end{equation}
For completeness, the intermediate integrand is
$|\langle F,F\circ T^k\rangle_{\nu_t}|^2$.  Its Fej\'er average tends
to the sum of the squares of the atomic masses of the spectral measure
of $F$; on an ergodic component these are exactly the fourth powers of
its Kronecker Fourier coefficients.  Bounded convergence justifies the
integration over $t$.  This argument is the reason that a bound for each
fixed law suffices even though the law $\nu_H$ can vary with $H$.

Combining \eqref{eq:mobius-spectral-comparison} and
\eqref{eq:mobius-uniform-block-comparison} proves the signed estimate
once the positive constant is evaluated.

\subsection{The positive constant and the sign proportion}

For a periodic mask, equidistribution of the three free indices in
$1\le j_1,j_2,j_3,j_1+j_2-j_3\le H$ gives
$\lim_H\mathcal E_H(P)=\tfrac23\mathcal S(P)$.
The factor $2/3$ is the volume of this region after scaling by $H$.
Periodic approximation using \eqref{eq:mobius-clock-mask} extends this
identity to $P$.  The Chinese remainder theorem factorizes
$\mathcal S(P)$ into its prime-square factors, in the same way as the
classical squarefree correlations \cite[Section~3]{cellarosi_sinai}.  For $q=p^2$, the
local mask is $u_q=\mathbf1_{\mathbb Z/q\mathbb Z\setminus\{0,-1\}}$.
Its zero Fourier coefficient is $1-2/q$, and its nonzero coefficients
have modulus $|1+e^{2\pi ir/q}|/q$.  Since $q\ge4$,
\[
 \mathcal S(u_q)
 =\left(1-\frac2q\right)^4+\frac{6q-16}{q^4}
 =1-\frac8q+\frac{24}{q^2}-\frac{26}{q^3}.
\]
These factors are positive and are $1+O(p^{-2})$, so their product
converges to a positive number.  This proves
\eqref{eq:mobius-positive-energy} and the expression for $D_0$.

On a nonzero quadruple the signed product equals $1$ or $-1$.
Its negative proportion is therefore exactly
\[
 \frac12\left(1-
       \frac{\mathcal E_{H,I}(F)}{\mathcal E_{H,I}(P)}\right).
\]
Equations \eqref{eq:mobius-positive-energy}--
\eqref{eq:mobius-signed-energy} give the lower bound $2/9$ in the stated
order of limits.  Quadruples with a repeated index number $O(H^2)$,
so deleting them has no effect on the limiting result.

\begin{remark}
The same proof applies to $F=A W(z)$ and its unsigned weight $W(z)$,
where $0\le W\le1$ is approximable by periodic masks in logarithmic
mean.  The positive constant becomes
$\tfrac23\mathcal S_{\widehat{\mathbb Z}}(W)$ and the relative upper
bound remains $5/9$.  In particular it applies to any fixed pair of
square parts with positive support.  This is a statement about averaged
block parallelograms; it does not estimate a fixed multiplicative
dilation correlation such as $\mathbb E^{\log}A(n)A(3n+1)$.
\end{remark}

\section{What the estimate leaves open}

The improvement below one half excludes an endpoint that obstructs the
five-letter count. It does not determine a quartic limit, and the proof does
not supply cancellation tending to zero. A further improvement of the finite
circle certificate would strengthen the numerical bounds derived from it,
but would not by itself establish the conjectural independence of Liouville
signs. The connected horizontal form retains nonzero correlations, even for
centred real profiles; additional arithmetic information is needed to exclude
such structured contributions.

There is also a direct limitation of the particular expression certified in
\eqref{eq:key-assembly}. Taking $f_0=f_1=f_2=f_3=0$ gives $P=0$ and
\[
 \left|\Qform(0,0,0,0)\right|+\frac13(1-\sqrt0)^2=\frac13.
\]
Consequently no universal upper bound for this same expression can be
smaller than $1/3$. Improving only its numerical certificate cannot prove
vanishing of the arithmetic quartic. This is a limitation of the stated
profile estimate; it is not a positive lower bound for a Liouville
correlation. Additional arithmetic information or a more discriminating
vertical estimate would be needed to pass this obstruction.
For a complementary analysis of the sign patterns forced by arithmetic
dynamical axioms, see Sawin \cite{sawin_models}.

The entropy inequality identifies one possible form of that information.
A sufficiently large entropy rate of the same extracted arithmetic law would
force a smaller quartic bias. The estimate proved here places a cost on a
given bias; it does not establish that the arithmetic law has the entropy
needed to rule the bias out. The distinction also explains why a finite
table of word frequencies cannot be substituted for a statement about an
entropy rate.

\section*{Artificial-intelligence assistance and verification}
\addcontentsline{toc}{section}{Artificial-intelligence assistance and verification}

GPT-5.6 Sol (OpenAI) assisted with the exploration, writing, exact
computations and formal development of the dyadic results. GPT-6 Astra
Pro (OpenAI) assisted with the quartic estimate, mathematical reviews,
checks against primary references, English exposition, computational
verification and preparation of the source package. OpenAI Codex assisted
with the exposition and verification of the dyadic arguments and the
all-prefix estimates, and with preparation of the source archive.
The author is responsible for the statements and their presentation.

The finite calculations have the specific scope described in
Appendix~\ref{app:reproducibility}. They check the stated integer and rational
inequalities and the indicated implementations. The arithmetic transfer and
the limiting arguments are proved in the text.

\appendix
\section{Sources and reproducibility}
\label{app:reproducibility}

The accompanying archive \path{quartic-liouville-sources.zip}
contains the manuscript sources, the finite certificates, their checking
programs and the reference outputs used for exact comparison.
The archive is available from the
\href{https://doi.org/10.5281/zenodo.24443184}{Zenodo record}
and is also embedded in the PDF distributed there. The file
\texttt{README.md} gives the build and verification commands. File digests
identify the supplied inputs and outputs.

The package-level driver \path{reproduce_all.py} provides a single entry
point for the active stages. Its \texttt{full} level regenerates the upstream
finite inequalities, runs the final recurrence, and checks the word and
entropy certificates in dependency order. The map \path{ACTIVE_INPUTS_EN.md}
identifies the inputs of each stage and the optional smaller entropy
profile. A \texttt{quick} level checks a smaller set of interfaces and exact
identities. The driver works in a separate copy and records commands, input
digests, exit statuses and comparisons without changing the distributed
certificate tree.

The roles of the computations are distinct. The circle bound uses finite
word enumeration, directed interval certificates for continuous local
inequalities, and the final recurrence over product and pair-norm intervals.
The word counts use rational dual witnesses against every allowed finite
column. The entropy calculation checks scalar inequalities over covering
intervals, using the geometric recurrence profile as an input. The numerical
value returned by one stage is used only after its input contract has been
specified in the corresponding proof.

For the elementary dyadic results, \path{verification/cocycle_models.py}
checks the vertices of the endpoint laws, the modified-character
recurrences and the local factors at the primes up to $43$. The
factorization for an arbitrary finite set of primes is proved in
Appendix~\ref{app:cocycle-models}.

\paragraph{Checking the computations.}
With $N=3072$, $L=1$, $H=256$ and $\gamma=1/32$, the recurrence
returns $393134662/805306368$. The maximum occurs in product cell $3071$.
The driver compares the independent arbitrary-precision Python, vector
C++ and mapped C++ computations on a smaller grid before evaluating the
full recurrence. To regenerate the inputs to that recurrence, it checks
the ten nine-translate maximum tables, the $32340$ energy bounds, the
signed linear majorants and the coverage of all $1187$ continuous
rectangles. It also recomputes the homogeneous $59/100$ matrix estimate,
its directional bounds and the six-step envelope.

For the six-letter conclusion the checker enumerates $110880$ orbit masks.
The stationary and division witnesses cover the $9247$ maximal admissible
recurrent masks except for the two cases handled analytically in
Section~\ref{sec:six-signs}. For the step-five result it tests six
witnesses on every allowed column, including the columns outside each
preferred support. The rational word-threshold checker then compares the
resulting coefficients with the inequalities in the text.

The entropy calculation has two stages. The first regenerates the
$3072$-cell rank profile through rank $2650$. The second takes its $2651$
cumulative bounds and checks the scalar inequalities on $60000$ covering
intervals. Each stage has its own reference output. The sharper homogeneous
coefficient $294643/500000$ used in the entropy calculation is checked by
both a C++ interval program and an exact-rational Python implementation.

\section{Local inequalities and the meaning of the certificate tables}
\label{app:local-certificate}

This appendix supplies the analytic derivations and finite mathematical
specifications needed to check the local input to the recurrence. The data
files are part of the certificate: a row in a file is an integer inequality
with the meaning specified below, and its checker proves that inequality by
exhaustion or by covering a compact parameter domain.

Throughout the appendix,
\[
 Q=\int_{\mathbb T^2}F_1(u)F_2(v)F_e(2u-v)F_o(2v-u)\,du\,dv,
 \qquad F_i:\mathbb T\longrightarrow[-1,1],\quad\int F_i=0.
\]
Write $P_3F=\frac13\sum_{j=0}^2F(\cdot+j/3)$,
$v_i=\|F_i\|_2^2$, $q_i=\|P_3F_i\|_2^2/v_i$, and
$U_i=v_i(3q_i-1)/2$. Zero energies are treated by continuity, or by the
immediate identity $Q=0$. Set
\[
 A=\sqrt{v_1v_2},\quad B=\sqrt{v_ev_o},\quad P=AB,
 \quad t=\sqrt{q_1q_2},\quad x=\sqrt{(1-q_1)(1-q_2)}.
\]
Primes indicate the next half-step. Thus the active and passive pair
norms become $B$ and $At$, respectively. Every pair of distinct site
coordinates has product Haar distribution: its integer matrix has nonzero
determinant and hence defines a surjective homomorphism of tori. This
pairwise independence, including independently randomized values at each
site, will be used repeatedly. Independence of three sites is never used.

\subsection{A real Fourier factor and the channel bounds}
\label{app:real-factor}

For four pairwise independent integer linear forms in two variables, if
one profile is real and centred and the other three are complex, then
\begin{equation}\label{eq:one-real-factor}
 \left|\int\prod_{i=1}^4 G_i(L_i)\right|
       \le 2^{-1/2}\prod_{i=1}^4\|G_i\|_2.
\end{equation}
Here is the frequency argument, including the point where realness enters.
Let $l$ be the frequency of the real profile and choose one of the other
frequencies as $k$. Permutation of the three other indices and integral
dilations of the frequency sequences reduce the resonance equations to
\[
 i=ak+cl,\qquad j=bk+dl,
 \qquad a\text{ even},\quad b,c,d\text{ odd}.
\]
Indeed, Cramer's rule expresses the coefficients as quotients of
determinants. The three products of complementary determinants satisfy
the Pl\"ucker relation. Their nonzero terms have two equal least
2-adic valuations and a strictly larger third valuation. Choose the
permutation with $v_2(ad)>v_2(bc)$; powers of two applied to the four
indices make the valuations of $b,c,d$ zero and that of $a$ positive.
Odd denominators can then be cleared. The transported Fourier sequences
are completed by zero, which preserves their norms and the symmetry at
the real site. Enlarging the resulting resonance lattice only increases
the sum of coefficient moduli.

Write $h_l=|\widehat G_4(l)|$, so $h_0=0$ and $h_l=h_{-l}$.
On the layer $v_2(l)=s$, put $m=2^{s+1}$ and fix $k\equiv r\pmod m$.
Cauchy--Schwarz applied to the groups $(h_l,A_i)$ and $(C_k,B_j)$
gives at most
\[
 2^{-1/2}\|h_{v_2=s}\|_2
       \|A\|_{ar+c2^s,m}\|C\|_{r,m}\|B\|_{br+d2^s,m}.
\]
The subscript denotes the norm on a residue class. The factor
$2^{-1/2}$ follows because the two classes
$l\equiv\pm2^s\pmod{2m}$ carry equal energies and give complementary
classes of $i$ inside $ar+c2^s\pmod m$. Since $b$ is odd, the classes
of $j$ are permuted as $r$ varies. After Cauchy--Schwarz in $r$, each
pair $(i,k)$ occurs only in the layer $v_2(i-ak)=s$. Summing these
disjoint layers and applying Cauchy--Schwarz once more proves
\eqref{eq:one-real-factor}. Approximation proves the assertion in $L^2$.
For the present four forms one may use directly
$i=2k-l$, $j=2l-k$ when the real profile has frequency $l$.

Let $F_{i,r}$ be the projection to frequencies $r\pmod3$.
The difference $Q-Q'$ is twice the real part of the sum with active
residues $1,1$ and passive pairs $(1,0),(0,1),(-1,-1)$. Their passive
products are orthogonal in $L^2(\mathbb T^2)$. If their normalized
inner products with the active product are $z_{10},z_{01},z_{--}$,
then
\[
 z_{10}^2+z_{01}^2+z_{--}^2\le1,
 \qquad z_{10},z_{01}\le1/\sqrt2.
\]
For $a=\min(q_e,q_o)$ and $b=\max(q_e,q_o)$ the three weights are
\[
 \sqrt{(1-a)b/2},\quad\sqrt{a(1-b)/2},\quad
                  \sqrt{(1-a)(1-b)}/2.
\]
Consequently $|Q-Q'|\le PxK(a,b)$, where
\begin{equation}\label{eq:bessel-K}
 R=(1-a)b/2,\quad S=(1-b)(1+a)/4,\qquad
 K(a,b)=\begin{cases}
 \sqrt{R+S},&R\le S,\\
 (\sqrt R+\sqrt S)/\sqrt2,&R>S.
 \end{cases}
\end{equation}
This is the maximum of $\sqrt Rz+\sqrt S\sqrt{1-z^2}$ for
$0\le z\le1/\sqrt2$. In the second case $K^2\le(3-a)/8$.
In the first case $K^2=(1+a+(1-3a)b)/4$: for $a\ge1/3$ use
$b\ge a$, and for $a<1/3$ use $b\le(1+a)/(3-a)$. These give
$K^2\le3/8$ in both cases. Summing the three channels separately also
gives
\begin{equation}\label{eq:separate-channels}
 K\le \frac{x'+\sqrt{1-(t'-x')^2}}2.
\end{equation}
Both are used along with the geometric coefficient
$\sqrt{(1-t'^2-x'^2/2)/2}$ and the finer modulo-nine support bound in
the main text.

For completeness, the directional table has the following exact meaning.
For nonnegative weights $w=(w_0,w_1,w_2)$ put
\[
 S(w)=\sup_{p,r\in\Delta_2}\sum_{d=0,1,-1}w_d C_d(p,r),
\]
with $C_d$ as in Section~\ref{sec:certificate}. Each of the 91 rows
$(i,j,k,h)$ of \path{directionswater.txt} asserts
$S(i,j,k)\le12h/1000$, where $i+j+k=12$; equivalently,
$S(i/12,j/12,k/12)\le h/1000$.
The verifier uses its recorded integer normalization directly.
Convexity and positive homogeneity of $S$ extend the upper values by
barycentric interpolation over each triangle of this simplex. The
symmetry exchanging the last two weights is checked in the data.
The function still majorizes the original geometric coefficient divided
by $\sqrt2$: take the first primitive probability vector to be a point
mass and optimize the second. The resulting support is
$\sqrt{w_0^2+(w_1^2+w_2^2)/2}\ge\|w\|_2/\sqrt2$.
This observation justifies the rarity test below even after the finer
channel bound has replaced the geometric bound.

The six-step table \path{hom59.inc} is also a finite support
calculation. Cover the ordered passive fractions $0\le a\le b\le1$
by the $400$ by $400$ grid. For each box retain an upper channel
coefficient $k$ and an initial upper tail coefficient
\[
 v\le\min\{(59/100)(t+x),\sqrt{t^2+x^2/2}\}.
\]
Given all retained pairs $(k,v)$, one improvement replaces a current
tail coefficient by the maximum of $xk+tv$ over these pairs and over the
current box subject to $t+x\le1$. The upper convex hull of the pairs
suffices. Six repetitions, each taking the minimum with the previous
value, give the table. The final function is the upper envelope of
$(1-t)k+tv$. Its values at $t=i/1000$ are rounded upward, and convexity
permits linear interpolation between these values. The integer verifier
uses scale $10^6$, retains respectively $57,99,98,97,97,97$ hull vertices,
and checks all 1001 recorded entries.

\paragraph{The sharper homogeneous coefficient used for entropy.}
The same channel problem admits the separately certified bound
\begin{equation}\label{eq:homogeneous-589286}
             |Q|\le K_*P,\qquad K_*=\frac{294643}{500000}.
\end{equation}
It does not replace an input to the recurrence producing $B_*$;
it is an additional homogeneous estimate. We specify its certificate
because it is used in the entropy application. Put $w_d=C_d^2$ and
$g=K_*^2$. For $d\ne0$, $h_i=p_ir_{i+d}$, any index $i$, and any
$0<a\le1$, weighted Cauchy--Schwarz gives the global affine majorant
\[
 w_d\le\frac{1+a}{2}h_i
                +\frac{1+1/a}{2}\sum_{j\ne i}h_j.
\]
Indeed, the second Cauchy--Schwarz factor is at most
$2[a+(1-a)z_i^2]/(1+a)\le1$. The index and the slope may be selected
at the centre of a box because the resulting inequality holds on the
entire box. One may also use $w_d\le\sum_i h_i$.

Since $w_1,w_{-1}\le1/2$ and $\sum_d w_d\le1$, the trace of
$MM^*$ is at most $1/2<2g$. Thus the norm bound is equivalent to
\[
               gw_0+2g(w_1+w_{-1})-w_1w_{-1}\le4g^2.
\]
If $j\le w_1$ and $z\le w_{-1}$ are lower bounds on a box, then
$w_1w_{-1}\ge jw_{-1}+zw_1-jz$. It therefore suffices to upper
bound
\[
               gw_0+(2g-z)w_1+(2g-j)w_{-1}+jz.
\]
All three coefficients are positive. Substitute the affine majorants
just proved and parametrize each probability vector by
$(s,(1-s)t,(1-s)(1-t))$. The result is separately affine in the four
parameters and can be bounded at their sixteen exact rational corners.
The same simultaneous permutation symmetry as above permits
$p_0\ge p_1\ge p_2$.

The checker \path{matrice_tangentes.cpp} uses scale $2^{28}$,
rounds upper coordinates outward and the channel lower bounds downward,
and proves the assertion on 46\,220 terminal boxes. The independent
\path{matrice_tangentes_exacte.py} evaluates the sixteen rational
corners exactly, uses scale $2^{29}$ for lower bounds, and terminates
on 50\,213 boxes. Both reach depth 52. They are run with the exact
arguments \texttt{589286 1000000}; their normalized constants agree
with \eqref{eq:homogeneous-589286}. In either case the resulting norm
bound gives $|Q-Q'|\le K_*Px\le K_*(P-P')$. Telescoping the
alternating ternary projections and then using $L^2$ approximation
proves \eqref{eq:homogeneous-589286} for all four real centred profiles.

\subsection{Physical constraints and local projection costs}
\label{app:physical-costs}

For three numbers in $[-1,1]$ the variance is at most $8/9$ and the sum
of pair products is at least $-1$. Both assertions follow by separate
convexity or affinity and examination of the eight vertices. Thus
\begin{equation}\label{eq:physical-domain}
 -\frac13\le U_i\le1,\qquad
 v_i(1-3q_i)\le\frac23,\qquad v_i(1-q_i)\le\frac89.
\end{equation}
In particular $Ax\le8/9$. The two fractions $q_1,q_2$ are the roots of
$X^2-(1+t^2-x^2)X+t^2$, and
\[
 v_i\le m(q_i),\qquad
 m(q)=\begin{cases}2/[3(1-3q)],&q<1/9,\\1,&q\ge1/9.
 \end{cases}
\]
Therefore $A^2\le m(q_1)m(q_2)$. Also
\begin{equation}\label{eq:pair-physical-domain}
 81A^2t^2\ge3A^2-2,\qquad
 t\le1/3\ \Longrightarrow\ A^2(3x^2+6t^2-2)\le4/9.
\end{equation}
For the first inequality only $A^2>2/3$ needs consideration. Then
$v_1,v_2>2/3$ and
$(v_1-2/3)(v_2-2/3)\ge A^2/3-2/9$, because
$v_1+v_2\le1+A^2$. Use $3v_iq_i\ge v_i-2/3$.
For the second, $(1-3q_1)(1-3q_2)=3x^2+6t^2-2$; either this
product is nonpositive or both factors are nonnegative and
\eqref{eq:physical-domain} applies separately.

Put $E=Q-Q'$. Independently round the six active values on two
third-order fibres to signs of their given expectations. The centred
convolution vanishes unless both triples are mixed. If both are mixed,
its three values are, up to sign and permutation, $(8,-4,-4)/9$,
whose mean absolute value is $16/27$. The probability that the triple
at site $i$ is mixed is $a_i=3(1-U_i)/4$. Pairwise independence gives
\begin{equation}\label{eq:physical-jump}
 |E|\le\frac{(1-U_1)(1-U_2)}3.
\end{equation}
The centred convolution of two arbitrary real centred triples is
$kl\cos(\theta+2\pi j/3)$, where $k,l$ are their standard deviations.
The mean absolute value of these three cosines is at most $2/3$.
Hence $|E|\le2Ax/3$. The following additional bounds, all used by the
recurrence, follow from \eqref{eq:physical-jump}:
\begin{align}
 |E|&\le\frac34(1-At)^2,
 &|E|&\le\frac{(5+A^2-6At)^2}{48},\label{eq:two-physical-jumps}\\
 |E|&\le\frac{(1-A)^2}{3}
       +\frac{(1-A^2)(1-t^2+x^2)}2+\frac34A^2x^2,\label{eq:defect-jump}\\
 3t^2\ge1\quad&\Longrightarrow\quad
 |E|\le\frac{(2-A\sqrt{3x^2+6t^2-2})^2}{12}.
 \label{eq:positive-jump}
\end{align}
Indeed $U_1+U_2\ge3At-(1+A^2)/2\ge3At-1$, and the arithmetic--
geometric mean inequality bounds $(1-U_1)(1-U_2)$.
For \eqref{eq:defect-jump}, write
$1-U_i=1-v_i+\frac32v_i(1-q_i)$, expand the product, and use
$(1-v_1)(1-v_2)\le(1-A)^2$,
$v_i\ge A^2$, and
$(1-q_1)+(1-q_2)=1-t^2+x^2$.
If $3t^2\ge1$, both $q_i\ge1/3$ and both $U_i\ge0$; use
$U_1+U_2\ge2\sqrt{U_1U_2}$ and
$4U_1U_2=A^2(3x^2+6t^2-2)$ to obtain
\eqref{eq:positive-jump}.

The loss also requires at least one mixed exterior triple. Consequently
\begin{equation}\label{eq:rare-jump}
 |E|\le\frac{16}{27}\min(a_1,a_2)(a_e+a_o).
\end{equation}
This follows by the union bound and independence between each active
site and each exterior site. If an upper channel coefficient is $k$,
then $U_eU_o\ge B^2(1-6k^2)$, by the final observation in
Section~\ref{app:real-factor}. When this exceeds $1/9$, both exterior
$U$'s are positive and
$a_e+a_o\le\frac32(1-B\sqrt{1-6k^2})$.
Otherwise this refinement is omitted. Also
$\min(a_1,a_2)\le3/4-3(U_1+U_2)/8$. These are precisely the data
needed by the monotone rarity bound.

Two immediate stopping estimates are
\begin{equation}\label{eq:basic-stops}
 |Q|\le P\sqrt{t^2+x^2/2},\qquad
 |Q|\le\frac{1+U_1U_2}{2}-\frac{1-B}{3}.
\end{equation}
The first is Cauchy--Schwarz after projection onto the three-element
kernel. For the second, for three signs $h_0,h_1,h_2$,
$|(h_0+h_1+h_2)/3|=(1+\sum_{i<j}h_ih_j/3)/2$ and this absolute
value is at least $1/3$. Apply this to the paired active products and
then integrate. Discarding the passive weight loses at least
$(1-\mathbb E|F_eF_o|)/3\ge(1-B)/3$. Independent sign rounding and
Jensen give the same inequality for real profiles.

\subsection{Finite words, orbit statistics, and the phase inequalities}
\label{app:word-phase}

All word indices in this subsection lie in $\mathbb Z/9\mathbb Z$.
For four sign words define
\[
 I=\sum_{i,j}A_iB_jE_{2i-j}O_{2j-i},\qquad L=|I|.
\]
Each word has three triples $w_s,w_{s+3},w_{s+6}$; call a triple
constant or mixed according as its signs agree or do not agree.
Let $U,V,W$ be the counts of constant triples at the two active sites
and at exterior site $e$, and $K$ the count of mixed triples at $o$.
For a sign word its label is the least binary code among all cyclic
rotations and global sign changes. Let $G$ be the event that the active
labels form one of $(15,85),(51,15),(85,51)$. Choose the exterior
orientation so the mixity at $e$ is at least that at $o$.
Let $H$ count the nine pairs of active triples whose minority positions
align with that of the corresponding mixed triple at $e$: in the
representatives $i,j,z=(2i-j)\bmod3$ the condition is
\[
 m_e(z)=2m_1(i)-m_2(j)+(2i-j-z)/3\pmod3.
\]
Write $J$ for the event $(3-W,K)\in\{(3,0),(0,3)\}$.
The following finite inequalities are input to the continuous proof:
\begin{align}
 9L&\le729-162(6-U-V)+68(3-U)(3-V),\label{eq:word-1}\\
 L&\le37+4\mathbf1_J+5UV,\label{eq:word-2}\\
 9L&\le9(37+4\mathbf1_G+5UV)+4WK,\label{eq:word-3}\\
 L-27-2H&\le-2K+4K\mathbf1_{G^c}+4UV
       +4(U+V)(W+K)+10WK-6(U+V+W).\label{eq:word-4}
\end{align}
There are also three further integer inequalities, with $S=U+V$:
\begin{align}
 3L&\le135-36S-24W-12K+18UV+14SW+15SK+12WK-12\mathbf1_G,\label{eq:three-word-1}\\
 4L&\le168-42S-20W-10K+24UV+14SW+17SK+10WK-4\mathbf1_G,\label{eq:three-word-2}\\
 9L&\le369-90S-90W-36K+54UV+46SW+36SK+72WK+18K\mathbf1_{G^c}.
 \label{eq:three-word-3}
\end{align}
These statements have a direct exhaustive proof: enumerate the 30
rotation-and-sign representatives for each active word, 256 exterior
words at $e$ modulo global sign, and all 512 words at $o$. Compute the
displayed sums and counts and compare the integers. The independent
active rotations induce exterior rotations and preserve the assertions,
so these $117\,964\,800$ configurations cover all sign words. The
programs \path{verifier_demi.cpp} and
\path{verifier_trois_plans.cpp} implement these tests. In particular,
averaging \eqref{eq:word-1} gives
\begin{equation}\label{eq:nine-stop}
                    36|Q|\le17+U_1+U_2+17U_1U_2.
\end{equation}

To specify the signed comparison, for $s,t\in\{0,1,2\}$ put
$w=(2t-s)\bmod3$ and define $b_{st}$ by the multilinear identity
\[
 -8b_{st}=\sum_{p,q,k=0}^2
   (3\mathbf1_{p+q+k=0\ (3)}-1)
     A_{s+3p}B_{t+3q}E_{2s-t+3k}.
\]
Set $V_9=\sum_{s,t}b_{st}\sum_{n=0}^2O_{w+3n}$.
On three mixed triples this is the product of their majorities times
$3\mathbf1_{\rm alignment}-1$; if a triple is constant it is zero.
The finite signed inequalities are
\begin{align}
 |45I+18V_9|&\le981-180S-180W+132K+204UV+146SW+138SK+246WK,\label{eq:signal-1}\\
 |45I+18V_9|&\le981-162S-54W+132K+204UV+109SW+120SK+120WK,\label{eq:signal-2}\\
 15L&\le615-90S-79W-11K+87UV+33SW+11SK+30WK.\label{eq:signal-3}
\end{align}
The same enumeration, now preserving the joint signs of $I,V_9$,
proves these statements. More generally the files
\path{sig_k.txt}, $0\le k\le5$, record the exact maxima of
$|5I+kV_9|$ for each of the $4^4$ tuples of mixity counts.
Every row $(k,d,c_0,c_1,\ldots,c_7)$ of
\path{signalplanes_petit.txt} asserts
\begin{equation}\label{eq:signal-plane}
 \frac{|I+(k/5)V_9|}{81}
 \le\frac{c_0+c_1\alpha+c_2r+c_3y+c_4pq
                      +c_5\alpha r+c_6\alpha y+c_7ry}{d},
\end{equation}
where $p=U/3$, $q=V/3$, $r=W/3$, $y=K/3$ and
$\alpha=(p+q)/2$. The plane checker verifies these inequalities
against all 256 maxima with rational arithmetic.

Here is the continuous meaning and proof of the phase bound used with
these planes. After independent sign rounding and Haar averaging, now
$p,q,r$ denote the three probabilities of a constant triple and $y$ the
probability that the small exterior triple is mixed. Thus
\[
 p=(1+3U_1)/4,\quad q=(1+3U_2)/4,\quad
 U_e=(4r-1)/3,\quad U_o=(3-4y)/3,\quad r+y\le1.
\]
Put $\alpha=(p+q)/2$ and
\[
 D=(v_e-U_e)(v_o+2U_o)/4.
\]
The exact Fourier identity on a triple, with $\zeta=e^{2\pi i/3}$,
is
$M\mathbf1_{\rm mixed}\zeta^{jk}=-\frac12\sum_ns_n\zeta^{jn}$
for $j=1,2$. After expectation this phase profile has squared norm
$\frac34(v-U)$; the fourth profile is the real centred projection
$P_3F_o$ of squared norm $(v_o+2U_o)/3$. Applying
\eqref{eq:one-real-factor}, and bounding the two active phase norms
by $\sqrt{1-p},\sqrt{1-q}$, proves
\begin{equation}\label{eq:phase-integral}
               |\mathbb EV_9|\le54(1-\alpha)\sqrt{D/2}.
\end{equation}
In particular every checked plane gives a bound for $|Q|$ by its
expected polynomial plus
$(2k/15)(1-\alpha)\sqrt{D/2}$. All polynomial monomials involve
at most two sites, so pairwise independence suffices. Positive
coefficients of $pq$ may use $pq\le\alpha^2$.

We give the remaining inequalities used to enclose the continuous
parameters, so that the local phase certificate is specified independently
of its implementation. For an alleged value $|Q|\ge h$ with
$0\le\alpha\le1/4$, \eqref{eq:word-1}--\eqref{eq:word-3} imply
\begin{align*}
 81h&\le41-28\alpha+68\alpha^2,\\
 81h&\le41-4(r+y-2ry)+45\alpha^2,\\
 g&=\frac{81h-37-45\alpha^2-4ry}{4}\le\mathbb P(G).
\end{align*}
Define
\[
 \sigma=\max\{0,\sqrt{(2g-1)_+},
                    \sqrt{(2g-(1-\alpha)^2)_+}-\alpha\}.
\]
If two independent label distributions have matching probability
$g>1/2$, their dominant labels must match, and their dominant masses
$b,c$ satisfy $g\le bc+(1-b)(1-c)$; hence
$b+c\ge1+\sqrt{2g-1}$. Restricting to the three admissible labels,
whose total masses are at most $1-p,1-q$, gives the stronger alternative
$b+c\ge1-\alpha+\sqrt{2g-(1-\alpha)^2}$ whenever it is useful.
Independence of the exterior mixity count with each individual active
label and the union bound now give
$\mathbb E[K\mathbf1_{G^c}]\le3y(1-\sigma)$.
With $\rho=\mathbb EH/9$, \eqref{eq:word-4} yields
\begin{align*}
 \rho&\ge\max\left\{0,\frac{81h-27+Z}{18}\right\},\\
 Z&=18(2\alpha+r)-36\alpha^2-72\alpha(r+y)-90ry
                                      +(12\sigma-6)y.
\end{align*}
The Riesz--Sobolev inequality also gives
\begin{equation}\label{eq:rho-riesz}
              \rho\le(1-r)(1-\alpha)-(1-r)^2/4.
\end{equation}
To see the normalization, the three minority selector densities have
masses $(1-p)/3,(1-q)/3,(1-r)/3$ and are bounded by one. Rearrangement
replaces them by arcs. Balancing the first two lengths at fixed sum
increases their convolution against the third arc. Integration of the
resulting triangle, and multiplication by the factor nine in the
alignment count, gives \eqref{eq:rho-riesz}. The third length is at
most the sum of the balanced first two because $\alpha\le1/4$.

For the unsigned phase residual one has
\begin{equation}\label{eq:phase-residual}
                 |Q|\le\frac59(1-\alpha)\sqrt{D/2}
                            +\min(R_0,R_1,R_2),
\end{equation}
where
\begin{align*}
 R_0={}&\frac1{18}\bigl[1-\rho+2\alpha+r+3(\alpha^2+2\alpha r)
                   +5\min(\alpha^2,\alpha r)\\
       &\hspace{2.4em}+8\alpha y+8ry+4\min(\alpha^2,\alpha y)\bigr]
                   +\frac{11}{27}(1-\max(\alpha,r))y,\\
 R_1={}&\frac1{54}\bigl[17-11(2\alpha+r)+8y+51\alpha^2+46\alpha r\\
       &\hspace{2.4em}-8\alpha y+16ry+(8/3)(1-r)y-17\rho\bigr],\\
 R_2={}&\frac1{54}\bigl[3+3(2\alpha+r)+20y+37\alpha^2+18\alpha r\\
       &\hspace{2.4em}-8\alpha y+4ry-3\rho\bigr].
\end{align*}
These residual bounds involve only a ternary finite check. For clarity,
if $I_1,I_2,I_e$ are the three indicators of constance, $m$ is exterior
mixity, $L_0$ is authentic minority alignment, $S_0$ is the event of
equal minority positions at two mixed exteriors, $M$ is the product
of the four majorities, and $T$ the average over nine ternary lifts,
form
\[
 R_* = |54T+5M(3-2m)(3L_0-1)(1-I_1)(1-I_2)(1-I_e)|.
\]
With
$Z_*=(1,I_1,I_2,I_e,m,I_1I_2,I_1I_e,I_1m,I_2I_e,I_2m,I_em,S_0,-L_0)$,
the two coefficient vectors
\[
 (17,-11,-11,-11,8,51,23,-4,23,-4,16,8,17),\qquad
 (3,3,3,3,22,37,9,-4,9,-4,2,-6,3)
\]
majorize $R_*$ by their scalar products with $Z_*$.
Check them on the $4^4$ triples with positive majority; changing
majorities does not affect either absolute value. Averaging gives
$R_1,R_2$, since $\mathbb ES_0=(1-r)y/3$.
For $R_0$, when all three large triples are mixed the local residual
after adding the phase is at most
$(1-L_0)/18+11m/27$. Outside that event, with $N$ constant large
triples and $m=0$, the values are $1/9,1/3,1$ for $N=1,2,3$.
For $m=1$ their increase is at most
$2m(I_1+I_2)/9+4mI_e/9+2mI_1I_2/9$.
The resulting expectation is bounded using pairwise products and
$\mathbb P(E_1\cap E_2\cap E_3)\le\min_{i<j}\mathbb P(E_i\cap E_j)$,
which gives exactly $R_0$ above. These small finite assertions are
checked by \path{verifier_fibres.py} and
\path{verifier_phase_ponderee.py}.

Finally the three inequalities \eqref{eq:three-word-1}--
\eqref{eq:three-word-3} and the signed inequalities
\eqref{eq:signal-1}--\eqref{eq:signal-3} are averaged in the same
way. The former use $\mathbb P(G)\ge g$ and
$\mathbb E[K\mathbf1_{G^c}]\le3y(1-\sigma)$; the latter use
\eqref{eq:phase-integral}. The admissible energies obey
\[
 \max(U_e,-2U_e)\le v_e\le1,\quad
 \max(U_o,-2U_o)\le v_o\le1,\quad v_ev_o\le B^2.
\]
Besides direct interval evaluation of $D$, the check uses
\[
 4D\le B^2+2U_ov_e-U_ev_o-2U_eU_o,\qquad
 D\le(1-r)(1-8y/9)(2+B^2)/3.
\]
For the second, relative to sign rounding the two squared phase norms
are reduced by factors at most $(1+3v_e)/4$ and $(2+v_o)/3$.
At fixed $v_ev_o$ their product is maximized at an endpoint, giving
$(2+v_ev_o)/3$.

The programs \path{newphase.py} and \path{phase_locale.py}
bisect the longest side of $[0,\alpha_{\max}]\times[0,1]^2$,
discarding a box only when an outward bound contradicts one of the
inequalities just specified. Square roots in $\sigma$ are rounded
down on $2^{-24}\mathbb Z$; a positive square-root upper test is
squared only after verifying the positivity of the other side.
The certified local values are the following exact rationals:
\[
\begin{array}{c|c|c}
 B\text{ at most}&\alpha\text{ at most}&|Q|\text{ at most}\\\hline
 1&1/4&467/1000\\
 9/10&1/4&465/1000\\
 82/100&1/4&463/1000\\
 4/5&1/4&461/1000\\
 85/100&1/16&462/1000\\
 91/100&1/32&465/1000\\
 86/100&1/32&463/1000\\
 82/100&1/32&462/1000\\
 9/10&1/20&465/1000
\end{array}
\]
In the first four rows the application is to $U_1,U_2\le0$, which
implies $p,q\le1/4$ and hence $\alpha\le1/4$. A bound
$\alpha\le1/8$ also implies $p,q\le1/4$ separately, and permits
the same application. The smaller values of $\alpha$ in the last
five rows are retained explicitly.

The remaining sign branches require no new table. If $u=U_+\ge0$
and $-w=U_-\le0$, then
\begin{equation}\label{eq:opposite-branch}
 w\ge\frac{A^2}{2}\left(1-\frac{9t^2}{1+2u}\right)_+,
 \qquad36|Q|\le17+u-(1+17u)w.
\end{equation}
Indeed $q_+\ge(1+2u)/3$, $q_-\le3t^2/(1+2u)$ and $v_-\ge A^2$.
The code maximizes these inequalities over 16 covering intervals for
$u$. It also uses the resulting bounds $189/400$ for $t\le1/3$
and $471/1000$ for $t\le3/10$. For the first, if $|Q|\ge h=189/400$,
the homogeneous bound $|Q|\le\sqrt{3/8}\prod_i\|F_i\|_2$
gives $v_-\ge\beta=8h^2/3$. With $d=36h-17=1/100$,
\eqref{eq:opposite-branch} would imply
$(17\beta-2)u^2+(\beta+2d-1)u+d\le0$; its leading coefficient
is positive and its discriminant negative. For the second, put
$h=471/1000$ and $d=36h-17=-11/250$. The same inequalities imply
\[
 9t^2\ge(1+2u)\left(1-\frac{3(u-d)}{4h^2(1+17u)}\right).
\]
The right side is increasing for $0\le u\le1$: the derivative of
$(1+2u)(u-d)/(1+17u)$ is decreasing and equals $17/50$ at zero.
Its value at zero is greater than $81/100$.
For the older opposite-sign cuts at $h=487/1000$ or $489/1000$,
put $d=36h-17>0$ and use the same displayed lower bound for $9t^2$.
Now $u\ge d$. Its right side is increasing on $[d,1]$ and has
minimum $1+2d$, respectively $2.064$ or $2.208$. Both exceed
$9(11/25)^2$, proving those cuts whenever $t\le11/25$.
When both active $U$'s are positive, put $z=3t-1$.
If $17A^2\ge2$, \eqref{eq:nine-stop} gives
$36|Q|\le17+z+17A^2z^2/4$; otherwise replace $A^2$ by one.
This follows by eliminating $q_1+q_2\ge2t$, whose coefficient is
nonpositive. Without a sign hypothesis the analogous bound is
$36|Q|\le17+3t-A+17A^2(3t-1)^2/4$ whenever $17A^2\ge2$.
The expression is convex in $t$, so its maximum on an interval is
at an endpoint. These facts also imply the older $489/1000$ cut for
$t\le17/40$; in the opposite-sign branch a value at least $489/1000$
would already force $t>11/25$.

\subsection{Projected weights and cumulative losses}
\label{app:weights-cumulative}

Let $p=(1+3U_1)/4$, $q=(1+3U_2)/4$, and
$\theta=(1+3U_eU_o)/4$. The next-stage stopping estimate is
\begin{equation}\label{eq:projected-weight-stop}
 27|Q'|\le(1+2p)(1+2q)+2\theta
             +4\min(\theta,p+q-pq)+12\min(\theta,pq).
\end{equation}
After independent sign rounding, the modulus of a projected triple is
one when it is constant and $1/3$ otherwise. The product $G$ of two
such moduli has the decomposition
$G=1/9+(2/9)\mathbf1_{N\ge1}+(2/3)\mathbf1_{N=2}$,
where $\mathbb P(N\ge1)=p+q-pq$ and $\mathbb P(N=2)=pq$.
The mean of the three paired active sign products at the next stage has
modulus $H=1/3+(2/3)\mathbf1_S$, with $\mathbb P(S)=\theta$.
The projected weight is constant on the relevant kernel, so
$|Q'|\le\mathbb E GH$. Bounding the intersections by the minima of
their probabilities proves \eqref{eq:projected-weight-stop}, without
assuming independence between $G$ and $S$.

If $\eta=|Q-Q'|/(Px)$ (set $\eta=0$ when $Px=0$), the geometric
loss bound gives
$U_eU_o\le B^2(1-3\eta^2)$.
Partitioning $0\le\eta\le59/100$ into intervals of length $1/64$
therefore bounds simultaneously the jump and $\theta$ in
\eqref{eq:projected-weight-stop}. The lower endpoint bounds $\theta$
and the upper endpoint bounds the jump. The stored eight passive
weight labels are upper roundings of $\theta$ to
$1/4,3/10,1/3,3/8,9/20,11/20,7/10,1$.

We also prove the cumulative estimate used in threshold pruning.
In the original coordinates, the profiles after $j$ steps are
$G_i=E_{d_i}F_i$, where $E_d$ projects to frequencies divisible by
$d$, and the four $d_i$ are all $3^k$, or are $3^{k+1}$ at the
original active pair and $3^k$ at the other pair. Put $R_i=F_i-G_i$.
A resonance has $n_1=-2n_e+n_o$, $n_2=n_e-2n_o$. These equations
show that a term with exactly one residual frequency is impossible,
and a term with exactly two residual frequencies can only use the
current passive pair. For a crossed pair the determinant is prime to
three; inversion first forces divisibility by $3^k$, and the residual
congruence $n_1\equiv n_2\pmod{3^{k+1}}$ excludes the remaining
unequal-level case.

Let $a_i=1-\|G_i\|_2^2$. Conditional convexity gives
$\|R_i\|_1\le a_i$. A double telescoping expansion of the product,
ordered with the active site of largest defect first, has no terms
with one residual and no surviving two-residual term containing that
first site. More explicitly, when $a_1\ge a_2$, the support cancellations
reduce the difference to
\[
 Q_0-Q_j=\int\bigl(F_1R_2R_eF_o+F_1R_2G_eR_o
                                      +F_1G_2R_eR_o\bigr),
\]
with every factor evaluated at its corresponding site. The other
factors have modulus at most one. Pairwise independence thus gives
\[
 |Q_0-Q_j|\le\min(a_1,a_2)(a_e+a_o)+a_ea_o
                 \le(1-B)(3-2A-B).
\]
Here $A,B$ are the products of current active and passive norms.
The left expression is at most $(\sum a_i)^2/4$, while
$\sum a_i\le4(1-\sqrt{AB})$.
For a second estimate, draw independent signs $r_i,s_i$ of conditional
means $F_i,G_i$ at each site and put $d_i=\mathbf1_{r_i\ne s_i}$.
Then $\mathbb Ed_i=a_i/2$ and these indicators are pairwise independent.
With $T=\prod s_i$, the support cancellations give
$\mathbb E[Td_i]=0$ and $\mathbb E[Td_id_l]=0$ for crossed pairs.
Writing $n=d_1+d_2$, $m=d_e+d_o$, we obtain
\[
 Q_0-Q_j=\mathbb E T\{(-1)^{n+m}-1+2(n+m)-4nm\}.
\]
For $n,m\in\{0,1,2\}$ the absolute value of the braces is
$4(\mathbf1_{n=2}+\mathbf1_{m=2})$. Hence
$|Q_0-Q_j|\le a_1a_2+a_ea_o\le(1-A)^2+(1-B)^2$.
Combining the three estimates proves the function $D(A,B,AB)$ used
in Section~\ref{sec:certificate}.

The refinement retaining the previous active norm is equally explicit.
At the previous step the pair norms were $(D,A)$ with $B\le D\le1$,
and its compression ratio was $B/D$. Add the previous cumulative
bound
\[
 \min\{(1-A)(3-2D-A),(1-A)^2+(1-D)^2\}
\]
to the minimum of the four jump bounds
\[
 \frac{59}{100}A(D-B),\quad\frac34(1-B)^2,\quad
 \frac{(5+D^2-6B)^2}{48},\quad
 \frac{(1-D)^2}{3}+(1-D^2)(1-B/D)+\frac34(D-B)^2.
\]
These follow from \eqref{eq:two-physical-jumps},
\eqref{eq:defect-jump} and $x\le1-t$.
The recurrence maximizes this sum over 32 covering intervals for $D$.
The zero case follows by continuity.

\subsection{Three-valued rounding and the coupled continuous tables}
\label{app:coupled-tables}

For each exterior value $f\in[-1,1]$, choose a random
$X\in\{-1,0,1\}$ with
\[
 \mathbb P(X=0\mid f)=\tau(1-|f|),\qquad
 \mathbb P(X=\pm1\mid f)=[1-\tau(1-|f|)\pm f]/2.
\]
Its expectation is $f$. Every integrated zero frequency in
$[0,1-\|F\|_2]$ is realizable, because $\|F\|_1\le\|F\|_2$.
Use independent such roundings at the exterior sites and sign roundings
at the active sites. The polynomial definitions of $I,V_9$ are
multilinear, so their expectations remain $81Q,\mathbb EV_9$.
For an exterior word set
\[
 r(w)=\frac1{12}\sum_{i=0}^2
 (1+w_iw_{i+3}+w_iw_{i+6}+w_{i+3}w_{i+6}),\quad
 s(w)=\#\{i:w_i=0\}/9.
\]
Their expectations are $(1+3U_F)/4$ and the chosen zero frequency.

The 55 rows in \path{twosig_tous_petit.txt} are majorants of
$|I+(k/5)V_9|/81$, $k=0,1,2$, in the monomials
\[
 1,\alpha,r,d,s,z,J,\alpha r,\alpha d,\alpha s,\alpha z,
                               rd,rz,sd,sz,
\]
where $J=pq$ and $\alpha=(p+q)/2$ are active constance statistics,
$(r,s)$ and $(d,z)$ are the two exterior statistics. The attached
integer rows specify all coefficients and denominators. To verify a
row, take the maximum for each of the 36\,864 admissible statistic
tuples and test the row there. The enumerators fix the 30 active
representatives as above, enumerate the 9842 ternary exterior words
modulo global sign, and maximize linearly over the final word. For
each prescribed statistic of one of its triples, take the maximum
over its 27 possible values, and then assemble the three triples.
This is exhaustive because the objective is linear at the fourth site.
The algebraic definition of $V_9$ is used also when zero entries occur.

For a passive norm product at most $B$, choose $z_0\in[B,1]$ with
$\|F_e\|_2\le z_0$ and $\|F_o\|_2\le B/z_0$. Set the two zero
frequencies to $1-z_0,1-B/z_0$. Such a choice always exists; all
choices are covered. The continuous checker imposes
\[
 -v_F/2\le U_F\le v_F,\quad
 v_e\le z_0^2,\quad v_o\le(B/z_0)^2,
 \quad\max(0,2\alpha-1)\le J\le\alpha^2.
\]
It bounds the phase by \eqref{eq:phase-integral}. The remaining
polynomials are separately affine. A positive coefficient of $J$
uses $J\le\alpha^2$, giving a convex quadratic in $\alpha$; a negative
coefficient uses its piecewise affine lower bound, whose only breakpoint
is $1/2$. Thus vertices and this breakpoint suffice. Subdivision in
$z_0,\alpha,r,d$, with outward rational bounds, proves the 200
nontrivial entries of \path{maillage.txt}. They are the table
\path{phys.inc}; uncovered entries use the trivial bound one.

The 32\,340 entries of \path{affines.inc} are bounds for
\[
 A\in[a/100,(a+1)/100],\quad
 t\in[b/100,(b+1)/100],\quad B\le B_i,
 \quad67\le a\le99,\quad0\le b\le69,
\]
with the fourteen passive ceilings $B_i$ listed in \path{phys.inc}.
For each cell, order $q_1\le q_2$, divide $q_2\in[t_-,1]$ into
80 intervals, and use $q_1=t^2/q_2$. Divide the admissible interval of
$v_1$ into twelve intervals and use $v_2=A^2/v_1$.
Impose $v_i\le m(q_i)$ and $U_i=v_i(3q_i-1)/2$ throughout.
On every resulting box take the minimum of:
\eqref{eq:nine-stop}, the second bound in \eqref{eq:basic-stops},
the applicable entries of \path{phys.inc}, the first bound in
\eqref{eq:basic-stops},
$|Q|\le(59/100)Pt+(1-U_1)(1-U_2)/3$, and the applicable
nonpositive phase bound above. The maximum over all boxes is the
recorded cell value. \path{verifier_energies.py} performs these
operations independently with arbitrary precision integers, at scale
$10^6$, and reconstructs every entry.

The final coupled table uses all four $q_i$ simultaneously. For
$k=0,\ldots,9$, let $I'$ be the sum $I$ after projecting its two
active words to their triples. Then $9I'$ is integral. The file
\path{J_0_k.txt} records, at every mixity tuple, the maximum of
$|90I-9kI'|$. Dividing by 7290 gives the maximum of
$|I-(k/10)I'|/81$. Rows in \path{plans_quatre.inc} and
\path{etage_quatre.inc} are integer linear majorants in
\[
 1,\quad U_1+U_2,\quad U_e+U_o,\quad U_1U_2,\quad U_eU_o,
                        \quad(U_1+U_2)(U_e+U_o).
\]
Their denominators and, for the latter file, the coefficient $k$ are
part of each row. At a word with $m$ mixed triples, substitute
$U=1-4m/9$. Testing every row on all $4^4$ tuples proves the finite
inequalities. Independent sign rounding then proves
\[
                |Q|\le G(U_1,U_2,U_e,U_o)+(k/10)|Q'|
\]
for the original real profiles. Only pairwise independence is needed
for these monomials.

Each row $(A_-,A_+,B_-,B_+,t_-,t_+,h)$ of
\path{regions4_vraies.txt}, in units $1/1000$, asserts $|Q|<h$
on that closed rectangle. The verifier starts with all four fractions
$q_i\in[0,1]$, orders the fractions within each pair in the symmetric
bounds, and imposes $q_1q_2\in[t_-^2,t_+^2]$ and
$v_1v_2\in[A_-^2,A_+^2]$, $v_ev_o\in[B_-^2,B_+^2]$.
The constraints $v_i\le m(q_i)$ enclose each $U_i$.
It discards a box if these constraints are incompatible, or if either
a checked signed plane or the following two-step bound is below $h$:
\[
 |Q|\le\min\{PxK(q_e,q_o),(1-U_1)(1-U_2)/3\}
 +Pt\min\{H(t'),\sqrt{t'^2+x'^2/2},(59/100)(t'+x')\}.
\]
Here $K$ is the minimum of the geometric, separate-channel, Bessel,
and modulo-nine support bounds already proved. The longest fraction
interval is bisected until every box has been discarded. Strict
comparisons prove the stated closed-rectangle bound. All 1187 rows
are verified in this way. A $1/40$ grid cell is improved only when
it lies entirely in a certified rectangle; taking the minimum of all
containing rectangles produces \path{table_xyz.inc}, with 451
nontrivial cells. A transition touching several cells uses their
largest upper value.

\subsection{Redundant legacy inequalities and a closed dependency list}

The source keeps earlier upper bounds for continuity of the recorded
calculation. They introduce no additional mathematical dependency.
On $U_1,U_2\le0$, the checked bounds $467/1000$, $465/1000$,
$463/1000$, $461/1000$ dominate the earlier phase bounds and the
earlier $1/2$ bound with a correction of at most $1/1000$.
For opposite signs, the weighted estimate in \eqref{eq:basic-stops}
and \eqref{eq:opposite-branch} supply the older branch cuts directly.
In particular the legacy correction to $1/2$ has size at most
$(1-B^2)/90\le(1-B)/45$, whereas the weighted estimate saves
$(1-B)/3$.
For positive signs the order-nine calculation after
\eqref{eq:opposite-branch} supplies them. The optional historical
$5/8$ stopping bound is dominated everywhere by $(59/100)P$, as
proved in Section~\ref{sec:certificate}.

Thus a self-contained mathematical supplement consists of the main
recurrence specification, this appendix, the exact data files, and
the following finite verifiers: the modulo-nine matrix and directional
checkers with \path{h59.py}; the word enumerators
\path{verifier_demi.cpp}, \path{verifier_trois_plans.cpp},
\path{verifier_signal_neuf.cpp}, \path{signal9.cpp},
\path{tritwo.cpp}, \path{tritwosig.cpp}, and \path{joint9.cpp};
the plane and local phase checkers; \path{boites_creuses.cpp}
with \path{revalide.py}; \path{verifier_energies.py};
\path{accouple_resid.cpp} with \path{valide_49.py}; and
the final integer recurrence with its Python reference implementation.
The verification driver supplies separate stages for exact regeneration
of word maxima, verification of plane coefficients, coverage of continuous
domains, and evaluation of the recurrence.

\section{A fixed-side parallelogram estimate in a residue class}
\label{app:fixed-side}

This appendix supplies the additional input for
Theorem~\ref{thm:mobius-energy}.  Only one side of the parallelogram tends
to infinity.  No assertion about a varying modulus or a varying
logarithmic law is needed.

\begin{lemma}\label{lem:fixed-side}
Let $\nu$ be a logarithmic limit law of Liouville, jointly with its
profinite coordinate $z$, along windows of divergent logarithmic mass.
For every fixed $q\ge1$ and $b\pmod q$,
\[
 \limsup_{k\to\infty}
 \left|\int f\,(f\circ T)\,(f\circ T^k)\,(f\circ T^{k+1})
                \,d\nu(\,\cdot\mid z\equiv b\pmod q)\right|
 \le\frac13,
\]
where $f$ is the Liouville coordinate.  The same conclusion holds as
$k\to-\infty$.
\end{lemma}

\begin{proof}
We retain only the finite coordinate $z\pmod q$.  Denote the integral
in the statement by $R_b(k)$.

\paragraph{Arithmetic transfer with the finite coordinate retained.}
Fix $k\ge2$ and put $(b_0,b_1,b_2,b_3)=(0,1,k,k+1)$.
Choose $d$ with $b+d\equiv1\pmod q$.
After refining the extraction, all the following countably many means
exist.  For a Dirichlet character $\chi\pmod q$, extended by zero on
nonunits, set
\[
 F_\chi(u)=\lim_I\mathbb E^{\log}_{n\in I}
          \chi(n+ud)\prod_{i=0}^3\lambda(n+ub_i).
\]
The pointwise product of the five multiplicative functions here is
$\chi$.  By \cite[Theorem 1.2(i),(iii)]{tt_structure}, $F_\chi$ has
uniform periodic approximants that are $\chi$-isotypic.  Consequently,
\[
 F_\chi(p)-\chi(p)F_\chi(1)\longrightarrow0
       \qquad(p\to\infty,\ p\text{ prime}).
\]
For primes $p\equiv1\pmod q$, character orthogonality and
$n+pd\equiv n+d\pmod q$ identify the corresponding residue-class
moment with $R_b(k)$ in the limit.

Let $\nu_{\mathcal P}$ be the arithmetic-progression measure with prime
steps associated with the joint base $(X,\nu,T)$:
\[
 \int\prod_j f_j(x_j)\,d\nu_{\mathcal P}
 =\lim_{N\to\infty}\frac1{\pi(N)}\sum_{p\le N}
                  \int\prod_j f_j(T^{pj}x)\,d\nu(x).
\]
Existence and the required factor properties are given in
\cite[Theorem 4.3 and Section 4.5]{frantz_host_log}.  If $z_j$ is the
finite coordinate of $x_j$, the probability measure
\begin{equation}\label{eq:fixed-side-conditioned-prime-law}
 d\eta=q\varphi(q)\,
   \mathbf1_{z_0=b,\ z_1-z_0=1\pmod q}\,d\nu_{\mathcal P}
\end{equation}
satisfies
\begin{equation}\label{eq:fixed-side-prime-representation}
 R_b(k)=\int f(x_0)f(x_1)f(x_k)f(x_{k+1})\,d\eta.
\end{equation}
The normalization follows from the uniform origin coordinate and the
equidistribution of primes over the invertible residue classes.
This step uses a fixed $k$ only.  Having obtained
\eqref{eq:fixed-side-prime-representation} for every $k$, all subsequent
approximations take place in one fixed progression system.

\paragraph{Centring and finite nilpotent factors.}
The logarithmic two-point theorem \cite[Theorem 1.3]{tao_two} gives
$\int f(f\circ T^h)\,d\nu=0$ for every $h\ne0$.  Hence, for every
$e\ge1$,
\[
 \left\|\frac1J\sum_{j=1}^J f\circ T^{ej}\right\|_2^2=\frac1J,
 \qquad \mathbb E(f\mid\mathcal I_{T^e})=0.
\]
By the mean ergodic theorem on the ergodic components and bounded
convergence, these centring identities hold on almost every component
of the base, simultaneously for all $e$.

The progression construction commutes with this decomposition.
On each ergodic component the density in
\eqref{eq:fixed-side-conditioned-prime-law} still has integral $1$.
The characteristic-factor assertion in
\cite[Theorem 4.3 and equation (29)]{frantz_host_log} allows each copy of $f$ to be
replaced exactly by $h=\mathbb E(f\mid Z_\infty)$ on this component.
For the two finite-coordinate
indicators, expand the density into products of indicators at ranks
$0$ and $1$ and use that this finite factor is contained in $Z_\infty$.
At the rank $0$, the same projection follows by integration, after the
other observables have been projected.  All gaps can be filled with the
constant observable $1$ when applying the theorem.

Approximate $h$ in $L^1$ by its conditional expectation
$g$ on a finite nilsystem factor containing the finite coordinate.
The observable remains real and bounded by $1$.  On every connected
component of this nilsystem it has mean zero: the components form a
finite cycle, and the corresponding power of the transformation
preserves each component.  Replacing all four observables costs at most
$4q\varphi(q)\|h-g\|_1$, independently of $k$, since every coordinate
of the unconditioned progression law has the original marginal.

\paragraph{Removal of the central frequencies.}
Consider such an ergodic nilsystem $G/\Gamma$.  We use the standard
presentation in which $G$ is generated by its identity component and
the translating element.  Then the lower central groups $G_j$ are
connected for $j\ge2$.  The integer-step progression law is Haar on
the Hall--Petresco nilmanifold
\cite[Section 4.2.1 and Proposition 4.7]{frantz_host_log}.
If the nilsystem has $D$ connected components, its prime-step law is
the integer-step law restricted to invertible increments of the
component label, with density $D/\varphi(D)$; this is
\cite[Theorem 4.4, equations (24)--(26)]{frantz_host_log}.
We have $q\mid D$.  The additional restriction in
\eqref{eq:fixed-side-conditioned-prime-law} concerns only these finite
labels.

If the nilpotency class is $s\ge2$, the last central group defines a
connected torus $V=G_s/(G_s\cap\Gamma)$.  In the progression law the
three transformations
\[
 x_j\longmapsto v_0v_1^jv_2^{\binom j2}x_j,
                  \qquad v_0,v_1,v_2\in V,
\]
preserve Haar measure.  This follows directly from the
Hall--Petresco formula
\cite[Appendix B.1, equation (45)]{frantz_host_log}.  They also preserve
all finite labels, and therefore preserve the conditioned law.

Convolve $g$ with a positive Fej\'er kernel on $V$.  This produces a
finite vertical Fourier expansion, remains real and bounded by $1$,
and changes the four-observable cylinder by an arbitrarily small error
uniformly in $k$.  For a contribution with vertical frequencies
$m_0,m_1,m_2,m_3\in\widehat V$, the three invariances force
\begin{align*}
 m_0+m_1+m_2+m_3&=0,\\
 m_1+km_2+(k+1)m_3&=0,\\
 \binom k2m_2+\binom{k+1}2m_3&=0.
\end{align*}
The frequencies range over one fixed finite set.  For all sufficiently
large $k$, the second equation forces
$m_2+m_3=0$ and $m_1+m_3=0$.  The first then gives $m_0=m_3$, and the
third becomes $km_3=0$.  Since $\widehat V$ is torsion-free, all four
frequencies are zero.  Thus the truncated cylinder equals the cylinder
of the vertical average of $g$, evaluated on the quotient nilsystem.
Iterating this argument reduces the desired large-$k$ bound to the
abelian factor.  The number of reductions is finite after the
nilsystem factor has been fixed, and each approximation error is
uniform in $k$.

\paragraph{The abelian calculation.}
The abelian factor is a rotation on a compact abelian Lie group
$K\simeq B\times\mathbb Z/D\mathbb Z$, with $B$ a torus.
The conditioned progression law chooses an origin label
$j\equiv b\pmod q$ and an increment label
$r\in(\mathbb Z/D\mathbb Z)^\times$ with
$r\equiv1\pmod q$.  Conditional on these labels, its connected
coordinates are $x+iy$, where $x,y$ are independent Haar points of
$B$.  This follows from \cite[Proposition 4.7 and Theorem 4.4,
especially equation (25)]{frantz_host_log}.

Let $g_j$ denote the observable on component $j$ and let
$c_j(\alpha)$ be its Fourier coefficients on $B$.  A positive Fej\'er
approximation gives one finite Fourier support for all $g_j$, while
preserving their zero means.  When $k$ is sufficiently large, integration
over $x,y$ forces the four horizontal frequencies to have the form
$(\alpha,-\alpha,-\alpha,\alpha)$.  The resulting expression is
\[
 \sum_\alpha c_j(\alpha)
     \overline{c_{j+r}(\alpha)c_{j+kr}(\alpha)}
     c_{j+(k+1)r}(\alpha).
\]
Its absolute value is, by H\"older, at most
\[
 \prod_{i\in\{0,1,k,k+1\}}
      \left(\sum_\alpha|c_{j+ir}(\alpha)|^4\right)^{1/4}
 \le\frac13.
\]
The last inequality is the centred case of
Lemma~\ref{lem:fourth-fourier}, whose input is the connected-group
rearrangement inequality of Christ--Iliopoulou
\cite[Theorem 1.1]{christ_iliopoulou}.
Averaging over the permitted labels preserves the bound.  Letting all
approximation errors tend to zero proves the upper limit $1/3$ on
each base ergodic component.  Reverse Fatou, applied to the bounded
absolute values in \eqref{eq:fixed-side-prime-representation}, gives
the same upper limit on the original base.  The identical finite-mode
argument applies as $k\to-\infty$ (or one can translate the origin and
use the finitely many residue classes).  This proves the lemma.
\end{proof}

\section{The three-copy affine classification}
\label{app:aff3}

Which triples of nonconstant affine copies of
$Q(t)=t(t+1)(3t+1)(3t+2)$ have a product whose squarefree part has
degree two?  There are seven rational classes.  Among integral affine
arguments, only the dyadic identity
\eqref{eq:dyadic-polynomial} occurs, up to the symmetries specified below.
The classification follows from a finite enumeration of overlaps among
the root sets and is independent of the analytic estimates in the main text.

There is earlier work on the underlying polynomial-block problem.
Y\i ld\i z and G\"urel \cite{yildiz_gurel} study products of blocks of
consecutive integers, and Y\i ld\i z's thesis
\cite[Sections~3.1.1--3.1.3; Table~B.1]{yildiz_thesis} gives polynomial
search procedures and relevant examples.  For
$b_4(x)=x(x+1)(x+2)(x+3)$, the relation
\begin{equation}\label{eq:aff3-block-relation}
 b_4(3t)=9Q(t)
\end{equation}
puts those examples in the same rational affine setting.  We identify
their two classes explicitly after the proof of Theorem~\ref{thm:aff3}.

The earlier block problem requires disjoint blocks.  Overlaps contribute
to the affine classification here.
For example, the dyadic triple includes the two blocks beginning at $6M$
and $6M+3$, which share the entry $6M+3$.
For pure dilations of $\{1,\ldots,n\}$, Pilz
\cite[Corollary~2]{pilz_codes} proved that the symmetric difference of
any nonempty finite family of distinct positive integer dilates has at
least $n$ elements when $n\le6$, which includes $n=4$.
See also \citet[Lemma~3.3]{holdridge_pach}.
Ke and Meyer \cite{ke_meyer} proved the same lower bound for every $n$
when there are at most three dilates.  The affine arguments below also
allow independent translations.

For a nonzero polynomial $P=c\prod_\pi\pi^{e_\pi}\in\mathbb Q[T]$, where
the $\pi$ are distinct monic irreducible polynomials, write
\[
 \operatorname{sqk}(P)=\prod_\pi\pi^{e_\pi\bmod2}.
\]
Thus nonzero constants are discarded.  The relevant intrinsic symmetry is
\begin{equation}\label{eq:aff3-reflection}
 Q(-t-1)=Q(t).
\end{equation}
Two triples of nonconstant rational affine forms are called equivalent
if one is obtained from the other by a common invertible rational affine
change of the variable, a permutation of the three forms, and independent
reflections $L_i\mapsto-L_i-1$.

\begin{theorem}[Three-copy affine classification]\label{thm:aff3}
Let $L_1,L_2,L_3\in\mathbb Q[T]$ be nonconstant affine forms.  The condition
\begin{equation}\label{eq:aff3-degree-two}
 \deg\operatorname{sqk}\bigl(Q(L_1)Q(L_2)Q(L_3)\bigr)=2
\end{equation}
defines exactly seven equivalence classes.  Representatives are listed in
Table~\ref{tab:aff3}.

If $L_1,L_2,L_3\in\mathbb Z[T]$, condition
\eqref{eq:aff3-degree-two} holds if and only if, after permutation and
independent reflections, there is a nonconstant $M\in\mathbb Z[T]$ such
that
\begin{equation}\label{eq:aff3-integral}
 (L_1,L_2,L_3)=(M,2M,2M+1).
\end{equation}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{The seven rational affine classes.  The last column counts
unordered triples of root sets containing the fixed set
$\{0,1,2,3\}$ in the finite enumeration used in the proof.}
\label{tab:aff3}
\begin{tabular}{clc}
\toprule
Class & Representative & Normalized triples \\
\midrule
$R_1$ & $(t/4,\ t,\ t+1/3)$ & $4$ \\
$R_2$ & $(t/3-1/9,\ t/2-1/6,\ t)$ & $6$ \\
$R_3$ & $(t/4-1/3,\ t,\ t+1/3)$ & $2$ \\
$R_4$ & $(t/3-2/9,\ t/2-1/3,\ t)$ & $6$ \\
$R_5$ & $(t/2,\ t,\ t+1)$ & $3$ \\
$R_6$ & $(t/2,\ t,\ t+1/3)$ & $6$ \\
$R_7$ & $(3t/4,\ t,\ t+1/3)$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The four roots of $Q$ form a rational affine copy of
$S=\{0,1,2,3\}$.  Let $S_i$ be the root set of $Q(L_i)$.  All roots of
each individual factor are simple, so
\eqref{eq:aff3-degree-two} is equivalent to
\begin{equation}\label{eq:aff3-symmetric-difference}
 |S_1\mathbin\triangle S_2\mathbin\triangle S_3|=2.
\end{equation}
The sets $S_i$ are pairwise distinct: if two were equal, the symmetric
difference would be the remaining four-point set.  Moreover, each root
set determines its affine argument up to
\eqref{eq:aff3-reflection}.  It therefore suffices to classify triples of
four-term rational arithmetic progressions, up to a common affine map
and permutation.

We first reduce exhaustiveness to a finite computation.  Let $u_j$ be
the number of points lying in exactly $j$ of the three sets.  Then
\[
 u_1+u_3=2,\qquad u_1+2u_2+3u_3=12,
 \qquad \sum_{i<j}|S_i\cap S_j|=5+2u_3\ge5.
\]
Some pair thus meets in at least two points.  Normalize one member of
that pair to $S$.  Every possible second set $B=u+vS$ is obtained by
choosing distinct $i,j\in S$ and distinct $p,q\in S$ and setting
\begin{equation}\label{eq:aff3-two-point-map}
 v=\frac{p-q}{i-j},\qquad u=p-vi.
\end{equation}
The $144$ choices give $54$ distinct affine maps and $27$ distinct
second sets.  The candidate $B=S$ cannot lead to
\eqref{eq:aff3-symmetric-difference}.

For $B\ne S$ put $D=S\mathbin\triangle B$.  Since $B$ meets $S$ in two
or three points, $|D|$ is four or two.  A third four-point progression
$C$ satisfies $|D\mathbin\triangle C|=2$ precisely when
\[
 |D\cap C|=\frac{|D|+2}{2}.
\]
In particular, $C$ contains at least two points of $D$.  Consequently,
all candidates for $C$ are obtained from
\eqref{eq:aff3-two-point-map}, now with distinct $p,q\in D$ and distinct
$i,j\in S$.  Filtering these candidates by the symmetric-difference
condition gives $40$ ordered occurrences $(B,C)$.  Sorting the three
root sets and removing duplicates gives $29$ unordered triples.  These
steps impose no bound on the coefficients of the original affine forms.

For completeness, the orbit comparison has a similarly finite
description.  For each triple, map each of its three root sets to $S$
in each of the two possible orientations.  Sort the points in each
image and then sort the three image sets; take the lexicographically
smallest result among these six normalizations.  This is a complete
orbit invariant, since the only affine automorphisms of $S$ are
$x\mapsto x$ and $x\mapsto3-x$.  Exact rational evaluation gives seven
distinct invariants, with multiplicities shown in Table~\ref{tab:aff3}.
The representatives in that table satisfy
\eqref{eq:aff3-symmetric-difference} and give these seven distinct
invariants.  The accompanying program \texttt{aff3\_verify.py} performs
the stated finite operations using rational arithmetic and checks an
explicit affine map and permutation from each of the $29$ triples to
its representative; these witnesses are recorded in
\texttt{aff3\_certificate.json}.  This proves the rational
classification by an exhaustive finite computation.

Suppose now that the original arguments are integral.  After the
permitted reflections and permutation, the rational classification
writes them as one of the displayed representatives with $t=AT+B$ a
nonconstant rational affine form.  Each representative contains the
argument $t$ itself, so $A,B\in\mathbb Z$.  Classes $R_1,R_3,R_6,R_7$
would require both $t$ and $t+1/3$ to be integral.  Class $R_2$ would
require $(3B-1)/9\in\mathbb Z$, and class $R_4$ would require
$(3B-2)/9\in\mathbb Z$; both are impossible modulo three.  Only $R_5$
remains.  Its first argument $t/2$ is integral, so $t=2M$ for a
nonconstant $M\in\mathbb Z[T]$, giving
\eqref{eq:aff3-integral}.

Conversely, direct polynomial multiplication gives
\begin{align}\label{eq:aff3-dyadic-identity}
 Q(M)Q(2M)Q(2M+1)
 &=16\bigl[M(M+1)(2M+1)(3M+1)(3M+2)\bigr]^2\notag\\[-2pt]
 &\hspace{20mm}\times(6M+1)(6M+5).
\end{align}
For nonconstant affine $M$, the two residual linear factors are
distinct, proving \eqref{eq:aff3-degree-two}.
\end{proof}

\begin{remark}[Earlier examples and the integral restriction]
The six entries with $(k,r)=(4,3)$ in
\citet[Table~B.1]{yildiz_thesis}, after division of each block argument
by three as in \eqref{eq:aff3-block-relation}, belong respectively to
\[
 R_2,\quad R_4,\quad R_2,\quad R_2,\quad R_4,\quad R_2.
\]
Their explicit affine equivalences are included in
\texttt{aff3\_yildiz\_comparison.json}.  Those block arguments do not
become three integral arguments of $Q$ under this division.  They are
therefore consistent with the unique integral class $R_5$.  The thesis
searches depend on coefficient bounds and serve to produce examples;
the overlap reduction above is what makes the present seven-class
enumeration exhaustive without such bounds.  The integral conclusion
concerns exactly three nonconstant affine copies and a residual degree
of exactly two.  It makes no classification claim for more copies or
for nonlinear substitutions.
\end{remark}

\begin{remark}[Exact verification]
The accompanying program uses Python's standard library and rational
arithmetic.  It checks the finite enumeration, the seven-class
partition, all $29$ affine witnesses, the integral obstructions, and
identity~\eqref{eq:aff3-dyadic-identity}.
\end{remark}

\section{Multiplicative examples for the dyadic identity}
\label{app:cocycle-models}

For a completely multiplicative sign function $f$, write
\[
 C_f(n)=f(n)f(n+1)f(3n+1)f(3n+2),\qquad
 R_f(n)=f(6n+1)f(6n+5).
\]
Identity~\eqref{eq:dyadic-polynomial} gives
$C_f(n)C_f(2n)C_f(2n+1)=R_f(n)$. In the proof of the elementary
bound, the arithmetic input was the vanishing mean of this residual pair.
Two examples show how the source of that cancellation matters.

\subsection{A mixture of modified characters}

Fix $\varepsilon\in\{-1,1\}$ and define $\psi_\varepsilon$ on primes by
\[
 \psi_\varepsilon(3)=\varepsilon,\qquad
 \psi_\varepsilon(p)=\left(\frac{p}{3}\right)\quad(p\ne3),
\]
extending completely multiplicatively. These are the classical modified
Legendre symbols $f_3^\pm$; see \citet{lehmer_runs} and
\citet[\S2.2]{kmt_elliott}. The choice $\psi_+$ is the function
$\lambda_3$ of \citet{borwein_choi_coons}.

\begin{proposition}[A centred residual after mixing]
\label{prop:dyadic-character-mixture}
For every $n\ge1$, $R_{\psi_\varepsilon}(n)=-1$.
For every finite interval $J$ of positive integers,
\[
 \sum_{n\in J}\bigl(C_{\psi_\varepsilon}(n)-1/3\bigr)=O(1)
\]
with an absolute constant. Choose a single function $F$ for all $n$,
with equal probabilities on the constant function $1$ and on
$\psi_\varepsilon$. Then $\E_F R_F(n)=0$ at every $n$, and for
$I=(U,V]$ of positive harmonic mass $H_I=\sum_{n\in I}1/n$,
\[
 \E_F \E^{\log}_I C_F=\frac23+O\bigl((U H_I)^{-1}\bigr).
\]
\end{proposition}

\begin{proof}
On the two unit classes modulo three, $\psi=\psi_\varepsilon$ has
values $1,-1$. Hence $R_\psi(n)=-1$ and
$C_\psi(n)=-\psi(n)\psi(n+1)$. For $m\ge1$ the recurrence
$\psi(3m)=\varepsilon\psi(m)$ gives the three values
\[
 C_\psi(3m)=-\varepsilon\psi(m),\qquad
 C_\psi(3m+1)=1,\qquad C_\psi(3m+2)=\varepsilon\psi(m+1).
\]
The sum over a complete block differs from $1$ by
$\varepsilon(\psi(m+1)-\psi(m))$. These differences telescope.
The incomplete blocks at the ends of $J$, including possible terms
at $n=1,2$, have bounded total contribution. Partial summation against
$1/n$ now gives $\E^{\log}_I C_\psi=1/3+O((U H_I)^{-1})$.
The other source has $C_1=R_1=1$, which gives the result.
\end{proof}

The support constraint of Proposition~\ref{prop:dyadic-faces} is
already visible at each $n$. One of $n,2n,2n+1$ is $1\bmod 3$, where
$C_\psi$ equals $1$. Since the triple product is $-1$, exactly one of
the three signs is negative. The constant source contributes $+++$.
Conditional on the global choice of source the residual is identically
$1$ or identically $-1$; its mean is zero after averaging over the
choice. The upper endpoint is attained under this averaging.

The resulting three-coordinate law is the symmetric point
$\theta=1/6$. Indeed, $\psi(m)$ is determined by $m\bmod 3^k$ when
$3^k\nmid m$, since this residue gives $v_3(m)$ and the unit part
modulo three. Hence $C_\psi(m)=-\psi(m)\psi(m+1)$ agrees with a
periodic function of modulus $3^k$ off the two classes $0,-1$.
Each map $n\mapsto 2n+j$ permutes all residue classes modulo $3^k$.
Equidistribution on fixed classes gives the same
harmonic mean for the periodic function at $n$ and at $2n+j$; choosing
it sign-valued on the exceptional classes incurs an error $O(3^{-k})$
in the limiting means. Letting $k\to\infty$ shows that both child
means, like the root mean, are $1/3$ for $\psi$ and $2/3$ after
mixing. Thus each single-minus state has limiting mass $1/6$.
This identifies the local triple law; it uses no independence between
subtrees.

\subsection{Signs changed at finitely many primes}

For a finite set of primes $S$, let
$f_S(m)=(-1)^{\sum_{p\in S}v_p(m)}$, the function $\lambda_S$ in
the notation of \citet{krishnamoorthy_variants}. These signs admit
products of local means. For general results on such products see
\citet{klurman_correlations}; the local factor for distinct shifts
also appears in \citet[Theorem~1]{krishnamoorthy_variants}.

\begin{proposition}[Comparison for a fixed set of primes]
\label{prop:dyadic-finite-primes}
Let $c_S,r_S$ denote the natural means of $C_{f_S},R_{f_S}$,
respectively. They exist and agree with the limits of the unrestricted
harmonic averages on every sequence of windows of diverging harmonic
mass. They are given by $c_S=\prod_{p\in S}c_p$ and
$r_S=\prod_{p\in S}r_p$, with
\[
\begin{array}{c|ccc}
 & p=2 & p=3 & p\ge5\\ \hline
c_p &-1/3&0&(p-7)/(p+1)\\
r_p &1&1&(p-3)/(p+1).
\end{array}
\]
Moreover $|c_S|\le 3r_S^2$, with equality precisely for $S=\{5\}$.
\end{proposition}

\begin{proof}
First truncate the valuations of the individual affine factors at
$K$. For each $p$ the truncated product is periodic modulo $p^K$, so
the Chinese remainder theorem factors the mean over $S$. Truncation
can change a value only when $p^K$ divides one of the factors. Its
solution set has density $O(p^{-K})$ for each form here: a unit slope
gives one class, and a prime dividing the slope does not divide the
constant term. For fixed $S$ the error therefore tends to zero as
$K\to\infty$. This proves factorization for natural means. The same
proof applies on the stated harmonic windows, since each fixed
residue class has its usual limiting weight there.

For $p\ge5$, the four roots of the factors defining $C_f$ are distinct
modulo $p$, as are the two roots for $R_f$. For an affine form of unit
slope the density of odd valuation is
$\sum_{j\ge0}(p^{-(2j+1)}-p^{-(2j+2)})=1/(p+1)$.
With distinct roots these events are disjoint. The mean sign for $d$
such forms is $1-2d/(p+1)$, giving the last column.

For $p=2$, both residual factors are odd. Among the four quartic
factors exactly two are even. On each class $n=4k+s$, one has
valuation one and the other is four times a linear form whose slope
is odd. For $s=0,1,2,3$, the latter form is respectively
$k,3k+1,3k+2,k+1$. Its sign has mean $1-2/(2+1)=1/3$, which gives
$c_2=-1/3$. For $p=3$ the residual factors and the last two quartic
factors are units. The conditional quartic means on $n=0,1,2\bmod 3$
are $-1/2,1,-1/2$: in either nonconstant case the divisible factor
is three times a form of unit slope. Thus $c_3=0$.

All $r_p$ are positive. If $3$ or $7$ belongs to $S$ then $c_S=0$.
Otherwise the factors above give
\[
 \frac{|c_S|}{r_S^2}
 =3^{\one_{\{5\in S\}}-\one_{\{2\in S\}}}
   \prod_{\substack{p\in S\\p\ge11}}
   \left(1-\frac{16}{(p-3)^2}\right).
\]
Every factor in the product lies strictly between zero and one.
The ratio equals three exactly for $S=\{5\}$.
\end{proof}

Each fixed finite set has $r_S>0$. Along any sequence of finite sets
for which these limiting residual means tend to zero, the associated
limiting quartic means also tend to zero. The estimate concerns means
already taken with $S$ fixed. The truncation argument gives no uniform
estimate when $S$ varies with the observation window.


\clearpage
\begin{thebibliography}{37}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Borwein et~al.(2010)Borwein, Choi, and Coons]{borwein_choi_coons}
Peter Borwein, Stephen K.~K. Choi, and Michael Coons.
\newblock Completely multiplicative functions taking values in {$\{-1,1\}$}.
\newblock \emph{Transactions of the American Mathematical Society},
  362\penalty0 (12):\penalty0 6279--6291, 2010.
\newblock \doi{10.1090/S0002-9947-2010-05235-3}.

\bibitem[Cellarosi and Sinai(2013)]{cellarosi_sinai}
Francesco Cellarosi and Yakov~G. Sinai.
\newblock Ergodic properties of square-free numbers.
\newblock \emph{Journal of the European Mathematical Society}, 15\penalty0
  (4):\penalty0 1343--1374, 2013.
\newblock \doi{10.4171/JEMS/394}.

\bibitem[Christ and Iliopoulou(2022)]{christ_iliopoulou}
Michael Christ and Marina Iliopoulou.
\newblock Inequalities of {Riesz--Sobolev} type for compact connected {Abelian}
  groups.
\newblock \emph{American Journal of Mathematics}, 144\penalty0 (5):\penalty0
  1367--1435, 2022.
\newblock \doi{10.1353/ajm.2022.0032}.
\newblock Theorem numbers refer to arXiv version 2, 17 August 2019.

\bibitem[Frantzikinakis(2004)]{frantz_stationary}
Nikos Frantzikinakis.
\newblock The structure of strongly stationary systems.
\newblock \emph{Journal d'Analyse Math{\'e}matique}, 93:\penalty0 359--388,
  2004.
\newblock \doi{10.1007/BF02789313}.

\bibitem[Frantzikinakis and Host(2018)]{frantz_host_log}
Nikos Frantzikinakis and Bernard Host.
\newblock The logarithmic {Sarnak} conjecture for ergodic weights.
\newblock \emph{Annals of Mathematics}, 187\penalty0 (3):\penalty0 869--931,
  2018.
\newblock \doi{10.4007/annals.2018.187.3.6}.

\bibitem[Frantzikinakis and Kuca(2023)]{frantz_kuca_seminorms}
Nikos Frantzikinakis and Borys Kuca.
\newblock Seminorm control for ergodic averages with commuting transformations
  along pairwise dependent polynomials.
\newblock \emph{Ergodic Theory and Dynamical Systems}, 43\penalty0
  (12):\penalty0 4074--4137, 2023.
\newblock \doi{10.1017/etds.2022.117}.

\bibitem[Guyon(2007)]{guyon_bifurcating}
Julien Guyon.
\newblock Limit theorems for bifurcating {Markov} chains. {Application} to the
  detection of cellular aging.
\newblock \emph{The Annals of Applied Probability}, 17\penalty0
  (5--6):\penalty0 1538--1569, 2007.
\newblock \doi{10.1214/105051607000000195}.

\bibitem[Holdridge and Pach(2026)]{holdridge_pach}
Philippa Holdridge and P{\'e}ter~P{\'a}l Pach.
\newblock On the extended 1-2-3 conjecture of {Pilz}.
\newblock \href{https://arxiv.org/abs/2607.00934v1}{arXiv:2607.00934v1}, 2026.

\bibitem[Host and Kra(2005)]{host_kra}
Bernard Host and Bryna Kra.
\newblock Nonconventional ergodic averages and nilmanifolds.
\newblock \emph{Annals of Mathematics}, 161\penalty0 (1):\penalty0 397--488,
  2005.
\newblock \doi{10.4007/annals.2005.161.397}.

\bibitem[Jeroslow(1975)]{jeroslow_parity}
R.~G. Jeroslow.
\newblock On defining sets of vertices of the hypercube by linear inequalities.
\newblock \emph{Discrete Mathematics}, 11\penalty0 (2):\penalty0 119--124,
  1975.
\newblock \doi{10.1016/0012-365X(75)90003-5}.

\bibitem[Ke and Meyer(2025)]{ke_meyer}
W.-F. Ke and J.~H. Meyer.
\newblock On a conjecture regarding the symmetric difference of certain sets.
\newblock \emph{Bulletin of the Australian Mathematical Society}, 111\penalty0
  (3):\penalty0 397--404, 2025.
\newblock \doi{10.1017/S0004972724000807}.

\bibitem[Klurman(2017)]{klurman_correlations}
Oleksiy Klurman.
\newblock Correlations of multiplicative functions and applications.
\newblock \emph{Compositio Mathematica}, 153\penalty0 (8):\penalty0 1622--1657,
  2017.
\newblock \doi{10.1112/S0010437X17007163}.

\bibitem[Klurman and Mangerel(2017)]{klurman_mangerel_multilinear}
Oleksiy Klurman and Alexander~P. Mangerel.
\newblock Effective asymptotic formulae for multilinear averages of
  multiplicative functions, 2017.
\newblock URL \url{https://arxiv.org/abs/1708.03176}.
\newblock Preprint.

\bibitem[Klurman et~al.(2026)Klurman, Mangerel, and
  Ter{\"a}v{\"a}inen]{kmt_elliott}
Oleksiy Klurman, Alexander~P. Mangerel, and Joni Ter{\"a}v{\"a}inen.
\newblock On {Elliott}'s conjecture and applications.
\newblock \emph{Proceedings of the London Mathematical Society}, 133\penalty0
  (3):\penalty0 e70205, 2026.
\newblock \doi{10.1112/plms.70205}.

\bibitem[Krishnamoorthy(2026)]{krishnamoorthy_variants}
Krishnarjun Krishnamoorthy.
\newblock On variants of {Chowla}'s conjecture.
\newblock \emph{Proceedings of the American Mathematical Society}, 154\penalty0
  (5):\penalty0 1897--1910, 2026.
\newblock \doi{10.1090/proc/17544}.

\bibitem[Lehmer and Lehmer(1962)]{lehmer_runs}
D.~H. Lehmer and Emma Lehmer.
\newblock On runs of residues.
\newblock \emph{Proceedings of the American Mathematical Society}, 13\penalty0
  (1):\penalty0 102--106, 1962.
\newblock \doi{10.1090/S0002-9939-1962-0138582-6}.

\bibitem[Matom{\"a}ki et~al.(2016)Matom{\"a}ki, Radziwi{\l}{\l}, and
  Tao]{mrt_sign_patterns}
Kaisa Matom{\"a}ki, Maksym Radziwi{\l}{\l}, and Terence Tao.
\newblock Sign patterns of the {Liouville} and {M{\"o}bius} functions.
\newblock \emph{Forum of Mathematics, Sigma}, 4:\penalty0 e14, 2016.
\newblock \doi{10.1017/fms.2016.6}.

\bibitem[Matom{\"a}ki et~al.(2023)Matom{\"a}ki, Radziwi{\l}{\l}, Tao,
  Ter{\"a}v{\"a}inen, and Ziegler]{mrttz_higher_uniformity}
Kaisa Matom{\"a}ki, Maksym Radziwi{\l}{\l}, Terence Tao, Joni
  Ter{\"a}v{\"a}inen, and Tamar Ziegler.
\newblock Higher uniformity of bounded multiplicative functions in short
  intervals on average.
\newblock \emph{Annals of Mathematics}, 197\penalty0 (2):\penalty0 739--857,
  2023.
\newblock \doi{10.4007/annals.2023.197.2.3}.

\bibitem[McNamara(2021)]{mcnamara_word_growth}
Redmond McNamara.
\newblock {Sarnak}'s conjecture for sequences of almost quadratic word growth.
\newblock \emph{Ergodic Theory and Dynamical Systems}, 41\penalty0
  (10):\penalty0 3060--3115, 2021.
\newblock \doi{10.1017/etds.2020.94}.

\bibitem[{OpenAI}(2026)]{openai_two_point}
{OpenAI}.
\newblock Ordinary two-point correlations of multiplicative functions.
\newblock OpenAI Math Release preprint, September 2026.
\newblock Manuscript dated 24 September 2026.
  \href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/Ordinary-two-point-correlations-of-multiplicative-functions-September-24-2026/final.pdf}{Repository
  edition of 6 October 2026, commit \texttt{adc7f12}}.

\bibitem[Pilatte(2023)]{pilatte_two_point}
C{\'e}dric Pilatte.
\newblock Improved bounds for the two-point logarithmic {Chowla} conjecture,
  2023.
\newblock URL \url{https://arxiv.org/abs/2310.19357v3}.
\newblock Preprint, version 3, 25 August 2026.

\bibitem[Pilz(1992)]{pilz_codes}
G{\"u}nter Pilz.
\newblock On polynomial near-ring codes.
\newblock In \emph{Contributions to General Algebra 8 (Linz, 1991)}, pages
  233--238. H{\"o}lder-Pichler-Tempsky, Vienna, 1992.

\bibitem[Pouly(2026{\natexlab{a}})]{pouly_clusters}
Brice Pouly.
\newblock {Poisson} laws and arithmetic clusters for rare multiplicative
  patterns, 2026{\natexlab{a}}.
\newblock URL \url{https://hexagonmath.org/2610.00334v1}.
\newblock Hexagon, 2610.00334v1.
  \href{https://doi.org/10.5281/zenodo.22877400}{doi:10.5281/zenodo.22877400}.

\bibitem[Pouly(2026{\natexlab{b}})]{pouly_profiles}
Brice Pouly.
\newblock Sharp inequalities and stability for real profiles on arithmetic
  progressions.
\newblock Zenodo.
  \href{https://doi.org/10.5281/zenodo.24443242}{doi:10.5281/zenodo.24443242},
  2026{\natexlab{b}}.

\bibitem[Sawin(2020)]{sawin_models}
Will Sawin.
\newblock Dynamical models for {Liouville} and obstructions to further progress
  on sign patterns.
\newblock \emph{Journal of Number Theory}, 213:\penalty0 1--15, 2020.
\newblock \doi{10.1016/j.jnt.2020.01.012}.

\bibitem[Tao(2016)]{tao_two}
Terence Tao.
\newblock The logarithmically averaged {Chowla} and {Elliott} conjectures for
  two-point correlations.
\newblock \emph{Forum of Mathematics, Pi}, 4:\penalty0 e8, 2016.
\newblock \doi{10.1017/fmp.2016.6}.

\bibitem[Tao(2017)]{tao_furstenberg}
Terence Tao.
\newblock {Furstenberg} limits of the {Liouville} function, March 2017.
\newblock URL
  \url{https://terrytao.wordpress.com/2017/03/05/furstenberg-limits-of-the-liouville-function/}.
\newblock Author's note, 5 March 2017.

\bibitem[Tao and Ter{\"a}v{\"a}inen(2019{\natexlab{a}})]{tt_patterns}
Terence Tao and Joni Ter{\"a}v{\"a}inen.
\newblock Value patterns of multiplicative functions and related sequences.
\newblock \emph{Forum of Mathematics, Sigma}, 7:\penalty0 e33,
  2019{\natexlab{a}}.
\newblock \doi{10.1017/fms.2019.28}.

\bibitem[Tao and Ter{\"a}v{\"a}inen(2019{\natexlab{b}})]{tt_scales}
Terence Tao and Joni Ter{\"a}v{\"a}inen.
\newblock The structure of correlations of multiplicative functions at almost
  all scales, with applications to the {Chowla} and {Elliott} conjectures.
\newblock \emph{Algebra \& Number Theory}, 13\penalty0 (9):\penalty0
  2103--2150, 2019{\natexlab{b}}.
\newblock \doi{10.2140/ant.2019.13.2103}.

\bibitem[Tao and Ter{\"a}v{\"a}inen(2019{\natexlab{c}})]{tt_structure}
Terence Tao and Joni Ter{\"a}v{\"a}inen.
\newblock The structure of logarithmically averaged correlations of
  multiplicative functions, with applications to the {Chowla} and {Elliott}
  conjectures.
\newblock \emph{Duke Mathematical Journal}, 168\penalty0 (11):\penalty0
  1977--2027, 2019{\natexlab{c}}.
\newblock \doi{10.1215/00127094-2019-0002}.

\bibitem[Tao and Ter{\"a}v{\"a}inen(2025)]{tt_quantitative}
Terence Tao and Joni Ter{\"a}v{\"a}inen.
\newblock Quantitative correlations and some problems on prime factors of
  consecutive integers, 2025.
\newblock URL \url{https://arxiv.org/abs/2512.01739v2}.
\newblock Preprint, version 2, 25 April 2026.

\bibitem[Ter{\"a}v{\"a}inen(2024)]{teravainen_polynomial}
Joni Ter{\"a}v{\"a}inen.
\newblock On the {Liouville} function at polynomial arguments.
\newblock \emph{American Journal of Mathematics}, 146\penalty0 (4):\penalty0
  1115--1167, 2024.
\newblock \doi{10.1353/ajm.2024.a932436}.

\bibitem[Ter{\"a}v{\"a}inen and Walker(2025)]{teravainen_walker_bohr}
Joni Ter{\"a}v{\"a}inen and Aled Walker.
\newblock On a {Bohr} set analogue of {Chowla}'s conjecture.
\newblock \emph{Mathematische Zeitschrift}, 310:\penalty0 75, 2025.
\newblock \doi{10.1007/s00209-025-03770-2}.
\newblock Article 75.

\bibitem[Y{\i}ld{\i}z(2016)]{yildiz_thesis}
Burak Y{\i}ld{\i}z.
\newblock \emph{On products of blocks of consecutive integers}.
\newblock PhD thesis, Middle East Technical University, Ankara, July 2016.
\newblock URL \url{https://open.metu.edu.tr/handle/11511/25799}.

\bibitem[Y{\i}ld{\i}z and G{\"u}rel(2020)]{yildiz_gurel}
Burak Y{\i}ld{\i}z and Erhan G{\"u}rel.
\newblock On a problem of {Erd{\H{o}}s} and {Graham}.
\newblock \emph{Bulletin of the Brazilian Mathematical Society, New Series},
  51\penalty0 (2):\penalty0 397--415, 2020.
\newblock \doi{10.1007/s00574-019-00158-9}.
\newblock URL \url{https://doi.org/10.1007/s00574-019-00158-9}.

\bibitem[Ziegler(2005)]{ziegler_nilsystem}
Tamar Ziegler.
\newblock A non-conventional ergodic theorem for a nilsystem.
\newblock \emph{Ergodic Theory and Dynamical Systems}, 25\penalty0
  (4):\penalty0 1357--1370, 2005.
\newblock \doi{10.1017/S0143385703000518}.

\bibitem[Ziegler(2007)]{ziegler}
Tamar Ziegler.
\newblock Universal characteristic factors and {Furstenberg} averages.
\newblock \emph{Journal of the American Mathematical Society}, 20\penalty0
  (1):\penalty0 53--97, 2007.
\newblock \doi{10.1090/S0894-0347-06-00532-7}.

\end{thebibliography}
\end{document}